\documentclass[11pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\allowdisplaybreaks

\usepackage{enumitem}
\setlist[itemize]{leftmargin=2em}
\setlist[enumerate]{leftmargin=2em}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric}

\usepackage[dvipsnames]{xcolor}
\definecolor{DarkRed}{rgb}{0.55,0.10,0.10}
\definecolor{DarkBlue}{rgb}{0.10,0.10,0.55}
\definecolor{ForestGreen}{rgb}{0.13,0.45,0.13}

\usepackage[
  colorlinks=true,
  linkcolor=DarkRed,
  citecolor=ForestGreen,
  urlcolor=DarkBlue,
  linktocpage=true,
  pagebackref=true,
  bookmarksopen=true,
  bookmarksnumbered=true
]{hyperref}

\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\crefname{claim}{Claim}{Claims}
\crefname{openproblem}{Open Problem}{Open Problems}

\usepackage{thmtools}
\usepackage{thm-restate}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{openproblem}[theorem]{Open Problem}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Ql}{\mathbb{Q}_\ell}
\newcommand{\Qlbar}{\overline{\mathbb{Q}}_\ell}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Ralg}{\mathbb{R}_{\mathrm{alg}}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\HH}{\mathfrak{H}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\Dtwo}{\mathcal{D}_2}
\newcommand{\Dthree}{\mathcal{D}_3}
\newcommand{\Fzero}{F_0}
\newcommand{\FKZ}{F_{\mathrm{KZ}}}
\newcommand{\Kpure}{K_{\mathrm{pure}}}
\newcommand{\KMT}{K_{\mathrm{MT}}}
\newcommand{\Per}{\mathcal{P}_{\mathrm{KZ}}}
\newcommand{\Perstar}{\mathcal{P}_{\mathrm{KZ}}^*}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\MHS}{\mathrm{MHS}_{\Q}}
\newcommand{\MT}{\operatorname{MT}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\GL}{\operatorname{GL}}

\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Ver}{\operatorname{Ver}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\acl}{\operatorname{acl}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\vdeg}{\operatorname{vdeg}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\id}{\operatorname{id}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\abs}{\mathrm{abs}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\new}{\mathrm{new}}
\newcommand{\sym}{\mathrm{sym}}
\newcommand{\Zar}{\mathrm{Zar}}
\newcommand{\cond}{\operatorname{cond}}

\newcommand{\hhat}{\widehat{h}}

\title{Algebraic Independence of Central Derivatives of Modular $L$-Functions}

\author{
  Kun He\thanks{Renmin University of China. Email: \texttt{hekun2023@ruc.edu.cn}.}
  \and
  Wenjie Jian\thanks{Beijing Institute of Technology. Email: \texttt{1120233310@bit.edu.cn}.}
}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We establish the joint algebraic independence of central first derivatives of weight-two modular $L$-functions and Gross--Zagier class group $L$-series over a broad period base field $F_0$ containing all pure geometric periods, all mixed Tate periods, and all comparison entries of two-weight algebraic realizations.
Specifically, let $\mathcal{D}_2$ consist of the raw central derivatives $L'(f,1)$ for all normalized cuspidal newforms $f \in S_2^{\mathrm{new}}(\Gamma_0(N))$ of arbitrary level $N$ whose $L$-function has a simple zero at $s=1$ (counted by distinct complex Fourier expansions), and let $\mathcal{D}_3$ consist of all nonzero Gross--Zagier derivatives $L'(f,\chi,1)$ as $f$ ranges over all normalized weight-two trivial-character newforms, $D$ over negative odd fundamental discriminants in which every prime dividing $N$ splits, and $\chi$ over ideal class group characters of $\mathbb{Q}(\sqrt{D})$ with $\chi^2 \neq 1$, modulo inversion $\{\chi,\chi^{-1}\}$.
Combining canonical height relations on abelian varieties (proved in our companion paper from arithmetic tensor geometry) with the Gross--Zagier height formula, auxiliary-field Heegner descent, and an inertia-based separation of twisted $\ell$-adic Galois representations across levels and discriminants, we prove that $\mathcal{D}_2 \cup \mathcal{D}_3$ is algebraically independent over $F_0$, that every element is an effective Kontsevich--Zagier period, and that their exponentials are algebraically independent over the algebraic closure of the period fraction field.
In particular, choosing one representative $E$ per $\mathbb{Q}$-isogeny class of analytic-rank-one elliptic curves over $\mathbb{Q}$ (including non-$\mathbb{Q}$-isogenous quadratic twists and CM curves) yields algebraically independent derivatives $L'(E,1)$, and combining our result with Goel's theorem yields joint independence together with all non-critical modular $L$-values.
Finally, we determine the exact semialgebraic volume degree $\operatorname{vdeg}(\lvert P(\mathcal{D}_2,\mathcal{D}_3)\rvert) = 1 + \deg_{(2,3)} P$ for every nonzero real-algebraic polynomial $P$, giving exact dimensions $3$ for $L'(f,1)$ and $4$ for $L'(f,\chi,1)$, and we classify period-ring membership and minimal $\pi$-powers for period- and Petersson-normalized central derivatives by complex multiplication.
These results are new consequences of canonical height relations and the Gross--Zagier formula; they do not resolve the Birch--Swinnerton-Dyer leading-term formula in analytic rank two or higher.
\end{abstract}

\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\bigskip

\section{Introduction}\label{sec:intro}

Special values and central derivatives of modular $L$-functions sit at the crossroads of analytic number theory, arithmetic geometry, and period theory.
For a normalized cuspidal Hecke newform $f(z) = \sum_{n \ge 1} a_n(f) q^n$ of weight $w \ge 2$, the arithmetic nature of its $L$-series $L(f,s)$ stratifies sharply according to the position of $s$ relative to the critical strip:
\begin{itemize}
  \item \emph{Critical values} $L(f,j)$ ($1 \le j \le w-1$) are governed by Shimura's period theorems~\cite{Shi76,Shi77} and lie in the field $\Kpure$ generated by periods of pure motives (pure polarizable geometric realizations over $\Qbar$).
  \item \emph{Non-critical values} $L(f,m)$ ($m \ge w$)---equivalently, left-half-plane leading derivatives $L'(f,-j)$ ($j \ge 0$)---are governed by Beilinson's regulator and arise from two-weight geometric extensions of $\Q(0)$ by $V_f(m)$. Using the arithmetic tensor geometry and comparison-orbit framework of OpenAI~\cite{OAI26EZP,OAI26Mono} and Goel~\cite{Goe26Prob1}, Goel recently proved~\cite{Goe26NonCrit} that all non-critical modular $L$-values across all weights $w \ge 2$ and all levels are jointly algebraically independent over $\Kpure \cdot \KMT$.
  \item \emph{Central first derivatives} $L'(f,1)$ of weight-two newforms $f \in S_2^{\new}(\Gamma_0(N))$ vanishing at $s=1$ belong to a third, fundamentally different layer. By the Gross--Zagier formula~\cite{GZ86}, they are products of pure periods (or Petersson norms) with N\'eron--Tate canonical heights of Heegner points on $J_0(N)$. In Hodge-theoretic terms, canonical heights live in the weight-$(0,-1,-2)$ entries of \emph{three-weight} Deligne $1$-motives rather than pure structures or two-weight Beilinson extensions.
\end{itemize}

Very recently, Geiger~\cite{Gei26} studied the regulator $\Omega_E \det Y$ of a single rational elliptic curve $E/\Q$, proving in particular that when $E/\Q$ has analytic rank one, the single central derivative $L'(E,1)$ is an effective Kontsevich--Zagier period of exact semialgebraic volume degree $3$, while $L'(E,1)/\Omega_E$ is not an ordinary period (and becomes a period after multiplying by $\pi$ precisely when $E$ has complex multiplication).
This leaves open the global transcendence landscape across \emph{all} weight-two modular forms simultaneously:
Are the central derivatives $L'(E,1)$ of distinct analytic-rank-one elliptic curves over $\Q$ (including quadratic twists and CM curves) jointly algebraically independent?
What happens for arbitrary weight-two newforms $f \in S_2^{\new}(\Gamma_0(N))$ whose Hecke field $K_f$ has degree $>1$ (including distinct Galois conjugates $f \neq f^\sigma$)?
How do Gross--Zagier class group derivatives $L'(f,\chi,1)$ interact with one another and with ordinary central derivatives $L'(f,1)$, and what exact deduplication conditions eliminate all algebraic relations?
Finally, what are the exact semialgebraic volume dimensions of arbitrary polynomials in both families, and how do period- and Petersson-normalized central derivatives behave with respect to the Kontsevich--Zagier period ring $\Per$ and its localization $\Perstar = \Per[1/(2\pi i)]$?

In this paper, we answer all of these questions by combining the general theory of algebraic relations among canonical heights on abelian varieties---established in our companion paper~\cite{HJ26Heights} from the comparison-orbit theorems of OpenAI~\cite{OAI26EZP} and Goel~\cite{Goe26Prob1}---with the Gross--Zagier height formula, auxiliary-field Heegner descent, an inertia-based separation of twisted $\ell$-adic Galois representations, and eigenblock denominator cancellation.

\subsection{Main Results}\label{subsec:results}

Fix an embedding $k := \Qbar \subset \C$ and write $\Ralg := k \cap \R$.
Let $\Per \subset \C$ denote the ring of effective Kontsevich--Zagier periods~\cite{KZ01}, let $\Perstar := \Per[1/(2\pi i)]$, and let $\FKZ := \acl_{\C}(\Frac(\Per))$ be the algebraic closure in $\C$ of the fraction field of $\Per$.
For a real number $x \neq 0$, its \emph{semialgebraic volume degree} $\vdeg(x)$ is the least integer $m \ge 1$ such that $\lvert x \rvert$ is the $m$-dimensional Lebesgue volume of a finite-volume semialgebraic subset of $\R^m$ defined over $\Ralg$ (so $\vdeg(c) = 1$ for $c \in \Ralg^\times$, matching Wan's degree~\cite{Wan11} and the conventions of~\cite{Gei26,Twi26}).

We work over the large period base field $\Fzero \subset \FKZ$ introduced in our companion paper~\cite{HJ26Heights}: $\Fzero$ is the algebraic closure in $\C$ of the field generated by all comparison matrix entries of compatible rational mixed Hodge subquotients of algebraic pairs over $k$ (together with their duals, tensor constructions, and Tate twists) belonging to any of three classes:
\begin{enumerate}[label=(\alph*)]
  \item pure polarizable objects;
  \item mixed objects having at most two nonzero weight-graded pieces ($\#\{n \in \Z : \gr^W_n \neq 0\} \le 2$);
  \item mixed objects whose nonzero weights are all even.
\end{enumerate}
In particular, $\Fzero$ contains $\Kpure$ (all pure geometric periods, including modular periods $\Omega_{\pm,f}$, Petersson norms $8\pi^2(f,f)$, and all critical modular $L$-values), $\KMT$ (all geometric mixed Tate periods, including $2\pi i$, all multiple zeta values, and all logarithms $\log\alpha$ for $\alpha \in k^\times$), and all comparison coordinates of two-weight Beilinson regulator extensions (in particular all non-critical modular $L$-values $L(g,m)$ for $w(g) \ge 2$ and $m \ge w(g)$).

We now define the two deduplicated families of central derivatives.
Consider all normalized cuspidal Hecke newforms $f(z) = \sum_{n \ge 1} a_n(f) q^n \in S_2^{\new}(\Gamma_0(N))$ of weight $2$, trivial nebentypus, and arbitrary level $N \ge 1$.
We distinguish newforms by their actual complex Fourier expansions $f(z)$ (in particular, distinct Galois conjugates $f \neq f^\sigma$ in the same $\Gal(k/\Q)$-orbit are counted separately; note that every $a_n(f)$ lies in the totally real Hecke field $K_f \subset \Ralg$).
We normalize all $L$-functions so that the center of the functional equation is $s=1$.

\begin{definition}[The two central-derivative families $\Dtwo$ and $\Dthree$]\label{def:families}
\leavevmode
\begin{itemize}
  \item \textbf{Ordinary simple-zero family $\Dtwo$.}
  Let $\mathcal{I}_2$ be the set of all normalized newforms $f \in S_2^{\new}(\Gamma_0(N))$ (varying over all $N \ge 1$) such that $\ord_{s=1} L(f,s) = 1$, and set
  \[
    \Dtwo := \bigl\{ L'(f,1) : f \in \mathcal{I}_2 \bigr\}.
  \]
  \item \textbf{Deduplicated Gross--Zagier class group family $\Dthree$.}
  Let $\mathcal{I}_3$ be the set of all triples $(f, D, \{\chi, \chi^{-1}\})$ where:
  \begin{enumerate}[label=(\roman*)]
    \item $f \in S_2^{\new}(\Gamma_0(N))$ is an arbitrary normalized weight-$2$ trivial-character newform of level $N \ge 1$ (without requiring $L(f,1) = 0$);
    \item $D < 0$ is a negative odd fundamental discriminant (equivalently, $D < 0$ is squarefree with $D \equiv 1 \pmod 4$) such that every prime $p \mid N$ splits in $K = \Q(\sqrt{D})$;
    \item $\chi : \Cl_K \to \C^\times$ is an ideal class group character of $K$ satisfying $\chi^2 \neq 1$, taken up to the unordered pair $\{\chi, \chi^{-1}\}$;
    \item $L'(f, \chi, 1) \neq 0$, where $L(f, \chi, s)$ is the Gross--Zagier $L$-series of~\cite[Chapter~I, \S5, (5.3)--(5.4)]{GZ86}.
  \end{enumerate}
  Set $\Dthree := \{ L'(f, \chi, 1) : (f, D, \{\chi, \chi^{-1}\}) \in \mathcal{I}_3 \}$.
\end{itemize}
\end{definition}

Note that $L(f,\chi,s) = L(f,\chi^{-1},s)$ by ideal conjugation, so the value $L'(f,\chi,1)$ depends only on the unordered pair $\{\chi,\chi^{-1}\}$, and by~\cite[Chapter~V, Corollary~(1.1)]{GZ86} every element of $\Dthree$ is strictly positive.
We show in \Cref{prop:dedup} that the exclusion $\chi^2 \neq 1$ and the identification $\chi \sim \chi^{-1}$ are both sharp: whenever $\chi^2 = 1$ and $L'(f,\chi,1) \neq 0$, the genus factorization of $L(f,\chi,s)$ forces $L'(f,\chi,1)$ to be a nonzero $\Fzero$-multiple of an element of $\Dtwo$.

Our first main theorem establishes the joint algebraic independence of $\Dtwo \cup \Dthree$ over $\Fzero$ and of their exponentials over $\FKZ$.

\begin{restatable}[Joint Algebraic Independence of Central Derivatives]{theorem}{thmmain}\label{thm:main}
Let $\Dtwo$ and $\Dthree$ be the indexed families of \Cref{def:families}.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item The elements of $\Dtwo \cup \Dthree$ are jointly algebraically independent over $\Fzero$.
  \item Every element of $\Dtwo \cup \Dthree$ belongs to the Kontsevich--Zagier period ring $\Per \subset \FKZ$, and the exponentials
  \[
    \bigl\{ \exp(z) : z \in \Dtwo \cup \Dthree \bigr\}
  \]
  are jointly algebraically independent over $\FKZ$.
\end{enumerate}
\end{restatable}

Specializing \Cref{thm:main} to rational weight-two newforms ($K_f = \Q$) via the modularity theorem for elliptic curves over $\Q$~\cite{Wil95,TW95,BCDT01} and Faltings's isogeny theorem~\cite{Fal83} immediately resolves joint independence across all analytic-rank-one elliptic curves over $\Q$.

\begin{restatable}[Analytic-Rank-One Elliptic Curves over $\Q$]{corollary}{corelliptic}\label{cor:elliptic}
Choose one representative elliptic curve $E/\Q$ from each $\Q$-isogeny class of elliptic curves over $\Q$ satisfying $\ord_{s=1} L(E,s) = 1$.
Then the central derivatives $\{ L'(E,1) \}$ are jointly algebraically independent over $\Fzero$, and their exponentials $\{ \exp(L'(E,1)) \}$ are jointly algebraically independent over $\FKZ$.
In particular, curves that are $\Qbar$-isogenous (such as non-$\Q$-isogenous quadratic twists, including twists of CM curves) may be included simultaneously.
\end{restatable}

Because Goel's Beilinson regulator extensions for non-critical modular $L$-values are two-weight geometric realizations, every non-critical modular $L$-value lies in $\Fzero$.
Combining \Cref{thm:main} with~\cite[Theorem~1.1]{Goe26NonCrit} therefore unifies the non-critical and central-derivative regimes into a single joint independence statement.

\begin{restatable}[Unification with Non-Critical Modular $L$-Values]{theorem}{thmgoel}\label{thm:goel}
Let $\mathcal{N} := \{ L(g,m) : g \in \mathcal{F},\; m \ge w(g) \}$ be the family of all non-critical special values of all normalized primitive cuspidal Hecke eigenforms $g$ of integral weight $w(g) \ge 2$, arbitrary level, and arbitrary nebentypus, as in~\cite[Theorem~1.1]{Goe26NonCrit}.
Then the disjoint union $\mathcal{N} \sqcup \Dtwo \sqcup \Dthree$ is jointly algebraically independent over $\Kpure \cdot \KMT$.
\end{restatable}

Our next main theorem determines the exact semialgebraic volume degree of every nonzero real-algebraic polynomial in $\Dtwo$ and $\Dthree$.
Assign weight $2$ to every variable corresponding to $\Dtwo$ and weight $3$ to every variable corresponding to $\Dthree$, and let $\deg_{(2,3)} P$ denote the total weighted degree of a polynomial $P$ with respect to these weights (with $\deg_{(2,3)} c = 0$ for nonzero constants $c \in \Ralg^\times$).

\begin{restatable}[Exact Semialgebraic Volume Dimension]{theorem}{thmvol}\label{thm:vol}
For any finite tuple $(x_1,\dots,x_r)$ of distinct elements of $\Dtwo$, any finite tuple $(y_1,\dots,y_s)$ of distinct elements of $\Dthree$, and any nonzero polynomial $P \in \Ralg[X_1,\dots,X_r, Y_1,\dots,Y_s]$, the nonzero real number $P(x_1,\dots,x_r,y_1,\dots,y_s)$ lies in $\Per$, its absolute value is the volume of a compact semialgebraic subset of $\R^{1+\deg_{(2,3)} P}$ defined over $\Ralg$, and its exact semialgebraic volume degree is
\[
  \vdeg\bigl(\lvert P(x_1,\dots,x_r,y_1,\dots,y_s) \rvert\bigr) = 1 + \deg_{(2,3)} P.
\]
In particular:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every $L'(f,1) \in \Dtwo$, we have $\vdeg(\lvert L'(f,1) \rvert) = 3$.
  \item For every normalized newform $f \in S_2^{\new}(\Gamma_0(N))$, every negative odd fundamental discriminant $D$ in which all primes dividing $N$ split, and every class group character $\chi$ of $\Q(\sqrt{D})$ (including $\chi^2 = 1$) such that $L'(f,\chi,1) \neq 0$, we have $\vdeg(L'(f,\chi,1)) = 4$.
\end{enumerate}
\end{restatable}

Finally, combining our Heegner-point height formulas with the period-ring and minimal $\pi$-power classification of our companion paper~\cite{HJ26Heights} yields a sharp CM versus non-CM dichotomy for normalized central derivatives.
For any $f \in S_2^{\new}(\Gamma_0(N))$, let $\Omega_{+,f} = \int_{a_+} \omega_f \in \R^\times$ denote a nonzero positive eigenperiod associated to $\omega_f = 2\pi i f(z)\,dz$ (defined uniquely up to $K_f^\times$ in \Cref{subsec:eigenperiods}), and let $(f,f) = \iint_{\Gamma_0(N)\backslash\HH} \lvert f(z) \rvert^2\,dx\,dy$ denote the Petersson inner product of~\cite[Chapter~I, (5.1)]{GZ86}.

\begin{restatable}[Normalized Central Derivatives, Petersson Norms, and $\pi$-Powers]{theorem}{thmnorm}\label{thm:norm}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Period-normalized ordinary derivatives.} Let $L'(f,1) \in \Dtwo$. Then
  \[
    \frac{L'(f,1)}{\Omega_{+,f}} \notin \Per,
    \qquad\text{and}\qquad
    \frac{L'(f,1)}{\Omega_{+,f}} \in \Perstar \iff f \text{ has complex multiplication.}
  \]
  When $f$ has complex multiplication, for every integer $n \ge 0$ we have $\pi^n L'(f,1)/\Omega_{+,f} \in \Per$ if and only if $n \ge 1$, and for all $n \ge 1$,
  \[
    \vdeg\!\left(\pi^n \left\lvert \frac{L'(f,1)}{\Omega_{+,f}} \right\rvert\right) = n + 2.
  \]
  \item \textbf{Petersson-normalized Gross--Zagier derivatives.} Let $(f, D, \chi)$ satisfy the hypotheses of \Cref{thm:vol}\textup{(ii)} with $L'(f,\chi,1) \neq 0$ (allowing $\chi^2 = 1$). Then
  \[
    \frac{L'(f,\chi,1)}{8\pi^2(f,f)} \notin \Per,
    \qquad\text{and}\qquad
    \frac{L'(f,\chi,1)}{8\pi^2(f,f)} \in \Perstar
    \iff \frac{L'(f,\chi,1)}{(f,f)} \in \Perstar
    \iff f \text{ has CM.}
  \]
  When $f$ has complex multiplication, $\pi^n L'(f,\chi,1)/(8\pi^2(f,f)) \in \Per$ if and only if $n \ge 1$, with exact volume degree $n + 2$; in particular, the raw Petersson-normalized derivative $L'(f,\chi,1)/(f,f)$ lies in $\Per$ with exact volume degree $4$ when $f$ has CM, and lies outside $\Perstar$ when $f$ does not have CM.
\end{enumerate}
\end{restatable}

\begin{remark}[Honest scope and arithmetic boundaries]\label{rem:scope}
Theorems~\ref{thm:main}--\ref{thm:norm} are new theorems derived by combining canonical height relations on abelian varieties~\cite{HJ26Heights} (which build on OpenAI's finite-precision comparison theorem~\cite{OAI26EZP} and Goel's period-orbit equality~\cite{Goe26Prob1}) with the Gross--Zagier height formula~\cite{GZ86} and Galois representation separation.
We do not package them as the resolution of a numbered classical conjecture.
In particular, our results do \emph{not} prove the Birch--Swinnerton-Dyer leading-term formula in analytic rank $r \ge 2$, nor do they address higher-order central derivatives $L^{(r)}(f,1)$ ($r \ge 2$) or higher-weight central derivatives $L'(f,m)$ ($w = 2m \ge 4$).
Moreover, the single-curve specialization to one analytic-rank-one elliptic curve $E/\Q$---specifically $\vdeg(\lvert L'(E,1)\rvert) = 3$ in \Cref{thm:vol}\textup{(i)} and the $\Per$/$\Perstar$ CM dichotomy for $L'(E,1)/\Omega_E$ in \Cref{thm:norm}\textup{(i)}---is already due to Geiger~\cite[Theorems~A--B and \S15]{Gei26}.
\end{remark}

\subsection{Technical Overview}\label{subsec:overview}

We now sketch the architecture of the proof, highlighting the obstructions that must be overcome and the four mechanisms that resolve them (summarized in \Cref{fig:roadmap}).

\paragraph{Warm-up: a single analytic-rank-one elliptic curve.}
For a single elliptic curve $E/\Q$ with $\ord_{s=1} L(E,s) = 1$, modularity and~\cite[Chapter~I, Theorem~(7.3)]{GZ86} give $L'(E,1) = c_E \Omega_E \hhat_E(P_E)$ for a nonzero rational $c_E \in \Q^\times$, a real period $\Omega_E \in \Kpure^\times$, and a nontorsion point $P_E \in E(\Q)$.
Since $\hhat_E(P_E) > 0$, canonical height transcendence already places $L'(E,1)$ outside $\Fzero$, and Geiger's single-curve regulator analysis~\cite{Gei26} shows $\vdeg(L'(E,1)) = 3$.

\paragraph{Three concrete barriers in the global modular setting.}
Extending from one rational elliptic curve to \Cref{thm:main,thm:vol,thm:norm} encounters three structural obstructions:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Galois conjugates, quadratic twists, and non-rational Heegner points.}
  When $f \in S_2^{\new}(\Gamma_0(N))$ has Hecke field $K_f \neq \Q$, the modular Jacobian $J_0(N)$ does not split off an elliptic curve for $f$, and distinct conjugates $f \neq f^\sigma$ live inside the \emph{same} $\Q$-simple abelian variety $A_f \subset J_0(N)$.
  Worse still, for Gross--Zagier derivatives $L'(f,\chi,1)$ with $\chi^2 \neq 1$, the Heegner point $c = [x] - [\infty]$ is defined over the Hilbert class field $H$ of $K = \Q(\sqrt{D})$ rather than $\Q$, and the Gross--Zagier height $\hhat_H(e_f c_\chi)$ involves a Hermitian pairing with algebraic coefficients in $K_f(\chi)$ rather than a single rational line bundle on an elliptic curve.
  Furthermore, different pairs $(f, D, \chi)$ and $(f', D', \chi')$ could a priori interact via CM endomorphisms, inner twists, shared bad primes $p \mid N'$, or genus factorizations.
  \item \emph{Exactness of the deduplication boundary.}
  When $\chi^2 = 1$, $L(f,\chi,s)$ factors as a product of two weight-$2$ $L$-functions $L(f\otimes\epsilon_1, s) L(f\otimes\epsilon_2, s)$, so its central derivative is \emph{not} independent of $\Dtwo$; any general separation argument must pinpoint precisely why $\chi^2 \neq 1$ escapes this collapse while $\chi^2 = 1$ does not.
  \item \emph{Dimension blow-up in semialgebraic volumes.}
  If one naively applies the regulator-period determinant formula $\det\Omega_T \cdot \hhat_T(P) \in \Per$ to $J_0(N)$ (of genus $g$) or to the Weil restriction $T = \Res_{H/\Q} J_H$ (of dimension $2gh$), the period denominator $\det\Omega_T$ has degree $g$ or $2gh$, yielding an upper bound on $\vdeg$ that grows linearly with the level $N$ and the class number $h$ rather than the universal sharp values $3$ and $4$.
\end{enumerate}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[
    node distance=0.85cm and 0.72cm,
    box/.style={draw, rounded corners=3pt, fill=gray!7, align=center, inner sep=4.5pt, font=\footnotesize},
    ext/.style={draw, dashed, rounded corners=3pt, fill=blue!5, align=center, inner sep=4.5pt, font=\footnotesize},
    res/.style={draw, thick, rounded corners=3pt, fill=ForestGreen!8, align=center, inner sep=4.5pt, font=\footnotesize}
  ]
    \node[ext] (heights) {Canonical Height Relations\\\& $\Perstar$/$\pi$-Power Classification\\(\Cref{thm:heights-companion,thm:pi-companion}; \cite{HJ26Heights})};
    \node[box, right=of heights] (proj) {Projection Height Lemma\\(\Cref{prop:projection}, \Cref{sec:projection})};
    \node[box, below=of heights] (newf) {Hecke Projectors, Gross--Zagier\\\& Auxiliary-Field Descent\\(\Cref{sec:newforms})};
    \node[box, below=of proj] (gal) {Weil Restriction \&\\Minkowski--Inertia Separation\\(\Cref{thm:galois-sep}, \Cref{sec:classgroup})};
    \node[res, right=0.82cm of gal] (th1) {\Cref{thm:main}\textup{(i)}, \Cref{cor:elliptic},\\\& \Cref{thm:goel}\\(Joint Independence)};
    \node[box, below=of newf] (eigen) {Eigenperiod Cancellation\\\& Block-Diagonal $\Omega_T$\\(\Cref{sec:volume})};
    \node[box, below=of gal] (scale) {Nash-Arc Averaging \&\\Deligne Scaling $g(t)$\\(\Cref{sec:volume})};
    \node[res, right=0.82cm of scale] (th45) {\Cref{thm:vol}, \Cref{thm:norm},\\\& \Cref{thm:main}\textup{(ii)}\\(Volume, Exponentials, CM)};

    \draw[-{Latex[length=2.1mm]}, thick] (heights) -- (proj);
    \draw[-{Latex[length=2.1mm]}, thick] (newf) -- (gal);
    \draw[-{Latex[length=2.1mm]}, thick] (proj) -- (th1);
    \draw[-{Latex[length=2.1mm]}, thick] (gal) -- (th1);
    \draw[-{Latex[length=2.1mm]}, thick] (newf) -- (eigen);
    \draw[-{Latex[length=2.1mm]}, thick] (eigen) -- (scale);
    \draw[-{Latex[length=2.1mm]}, thick] (th1) -- (th45);
    \draw[-{Latex[length=2.1mm]}, thick] (scale) -- (th45);
    \draw[-{Latex[length=2.1mm]}, thick, dashed, rounded corners=6pt]
      (heights.north) -- ++(0,0.35) -| ($(th1.east)+(0.38,0)$) |- (th45.east);
  \end{tikzpicture}
  \caption{Acyclic dependency architecture of the paper. Dashed boxes and arrows denote external inputs from the companion height-relations paper~\cite{HJ26Heights} (built on~\cite{OAI26EZP,Goe26Prob1}); solid gray boxes denote the four arithmetic mechanisms proved in Sections~\ref{sec:projection}--\ref{sec:normalized}; bold green boxes denote the main theorems (\Cref{thm:main}\textup{(ii)} also uses \Cref{thm:rel-schanuel}).}
  \label{fig:roadmap}
\end{figure}

\paragraph{Mechanism 1: Projected Height Independence via Disjoint Galois Constituents (\Cref{sec:projection}).}
To handle Galois conjugates $f \neq f^\sigma$ and class group eigenspaces uniformly, we prove \Cref{prop:projection}: given abelian varieties $T_i/\Q$ with polarizations $\lambda_i$, rational points $P_i \in T_i(\Q)$, and Rosati self-adjoint idempotents $e_i \in \End^0_{\Q}(T_i) \otimes_{\Q} \Ralg$ such that every projected height $Y_i := \langle P_i, e_i P_i \rangle_i$ is nonzero, if for a single prime $\ell$ and a single fixed embedding $\jmath : k \hookrightarrow \Qlbar$ the $\Qlbar[G_{\Q}]$-modules $e_{i,\ell} V_\ell(T_i)_{\Qlbar}$ are semisimple with pairwise disjoint sets of irreducible constituents, then $Y_1,\dots,Y_m$ are algebraically independent over $\Fzero$.
The proof embeds $\NS(B)_{\Q} \otimes_{\Q} k$ into $\Hom_{\Qlbar[G_{\Q}]}(V_\ell(B)_{\Qlbar}, V_\ell(B^\vee)_{\Qlbar})$ on the connected Zariski closure $B = (\overline{\Z P}^{\Zar})^\circ \subset \prod T_i$: the images of the induced maps $j_i^\vee \lambda_i e_i j_i$ are nonzero submodules with pairwise disjoint Jordan--H\"older constituents, hence form a direct sum, forcing the $k$-coefficient line-bundle classes $D_i$ to be $k$-linearly independent; applying the companion height-relations theorem (\Cref{thm:heights-companion}) to a $\Q$-basis of their rational span yields the full algebraic independence of $Y_1,\dots,Y_m$.

\paragraph{Mechanism 2: Auxiliary-Field Heegner Descent and Real-Period Cancellation (\Cref{sec:newforms}).}
For $f \in \mathcal{I}_2$, $\ord_{s=1} L(f,s) = 1$ forces functional equation sign $\varepsilon = -1$ and hence $w_N f = +f$.
By Bump--Friedberg--Hoffstein~\cite{BFH90}, we select a negative odd fundamental discriminant $D$ in which every prime dividing $2N$ splits and $L(f\otimes\chi_D, 1) \neq 0$.
Summing a Heegner divisor $c = [x]-[\infty] \in J_0(N)(H)$ over $\Cl_K$ produces $y \in J_0(N)(K)$ satisfying $\iota(y) - w_N(y) = h([0]-[\infty]) \in J_0(N)(\Q)_{\tors}$ by Gross--Zagier and Manin--Drinfeld, so $e_f \iota(y) = e_f y$ and $P_f := y + \iota(y) \in J_0(N)(\Q)$ satisfies $L'(f,1) L(f\otimes\chi_D, 1) = \frac{8\pi^2(f,f)}{u^2\lvert D \rvert^{1/2}} \langle P_f, e_f P_f \rangle_\Theta^\abs$.
Remarkably, writing $8\pi^2(f,f) \in (K_f \cdot i)^\times \Omega_{+,f}\Omega_{-,f}$ by the Riemann bilinear relations and $L(f\otimes\chi_D, 1) \in K_f^\times \tau(\chi_D)^{-1} \Omega_{-,f}$ via an explicit closed Gauss-sum modular symbol simultaneously cancels $\Omega_{-,f}$, $\sqrt{\lvert D \rvert}$, and $i$, yielding $L'(f,1) \in K_f^\times \Omega_{+,f} \langle P_f, e_f P_f \rangle_\Theta^\abs$.

\paragraph{Mechanism 3: Weil Restriction and Minkowski--Inertia Separation (\Cref{sec:classgroup}).}
For $(f, D, \{\chi,\chi^{-1}\}) \in \mathcal{I}_3$, we pass to $T = \Res_{H/\Q} J_0(N)_H$, where $c \in J_0(N)(H)$ becomes a rational point $P \in T(\Q)$ and the central dihedral idempotent $p_\chi = \frac{1}{h}\sum_{a\in C}(\chi(a)+\chi(a)^{-1})[a]$ cuts out the four-dimensional representation $\rho_{f,\jmath} \otimes \sigma_{D,\chi}$ with multiplicity $2$ (where $\sigma_{D,\chi} = \Ind_{G_K}^{G_{\Q}} \chi$ is irreducible precisely because $\chi^2 \neq 1$).
To prove irreducibility and pairwise separation of all $\rho_{f,\jmath}$ and $\rho_{f,\jmath} \otimes \sigma_{D,\chi}$ \emph{without any case split on CM forms, inner twists, or bad reduction}:
\begin{itemize}
  \item For fixed $D$ (with $\gcd(D, NN'\ell) = 1$), $H/\Q$ ramifies only at primes $p \mid D$, where both $\rho_{f,\jmath}$ and $\rho_{f',\jmath}$ are unramified; hence every finite inertia subgroup acts trivially on $\Hom_{G_H}(\rho_{f,\jmath}, \rho_{f',\jmath})$. Hermite--Minkowski's theorem on everywhere unramified extensions of $\Q$ forces $G_{\Q}$ to act trivially on $\Hom_{G_H}(\rho_{f,\jmath}, \rho_{f',\jmath})$, proving both irreducibility of $\rho_{f,\jmath}|_{G_H}$ and the implication $\rho_{f,\jmath}\otimes\sigma_{D,\chi} \cong \rho_{f',\jmath}\otimes\sigma_{D,\chi'} \implies (f,\{\chi,\chi^{-1}\}) = (f',\{\chi',\chi'^{-1}\})$.
  \item For distinct negative odd fundamental discriminants $D \neq D'$, both are squarefree negative integers, so up to swapping there exists $p \mid D$ with $p \nmid D'$. An inertia element $g \in I_p$ nontrivial on $K/\Q$ acts on $\sigma_{D,\chi}$ as a reflection (eigenvalues $1,-1$) and trivially on $\rho_{f,\jmath}$, giving eigenvalues $\{1,1,-1,-1\}$ on $\rho_{f,\jmath} \otimes \sigma_{D,\chi}$. On the other side $\sigma_{D',\chi'}(g) = I_2$, so an isomorphism would force $\det\rho_{f',\jmath}(g) = -1$, contradicting the global Weil-pairing identity $\det\rho_{f',\jmath} = \chi_\ell$ (whose restriction to $I_p$ is trivial for all $p \neq \ell$, \emph{even when $p \mid N'$}).
\end{itemize}
Because $\dim(\rho_{f,\jmath}) = 2 \neq 4 = \dim(\rho_{f',\jmath}\otimes\sigma_{D',\chi'})$, \Cref{prop:projection} immediately yields \Cref{thm:main}\textup{(i)}, and Long--Le Blanc's relative Schanuel theorem~\cite[Theorem~8.2]{LL26Schanuel} yields \Cref{thm:main}\textup{(ii)}.

\paragraph{Mechanism 4: Eigenblock Denominator Cancellation and Deligne Cocharacter Scaling (\Cref{sec:volume,sec:normalized}).}
In the archimedean height formula $-2\langle P, eP \rangle = M - q\Omega^{-1} u$, changing basis on both $H^0(\Omega^1)_k$ and $H_1(\C, K_f)^{F_\infty = +1}$ leaves the contraction $q\Omega^{-1} u$ invariant while isolating the $e_f$-block of the period matrix.
For $J_0(N)$, the $e_f$-block is the $1\times 1$ matrix $(\Omega_{+,f})$, so multiplying by $\Omega_{+,f}$ clears the entire denominator at once and writes $L'(f,1)$ as a $k$-linear combination of products of at most $2$ one-form integrals.
For $T = \Res_{H/\Q} J_0(N)_H$, topological complex conjugation acts as $F_\infty^J \otimes L_\iota$, splitting $e_f H_1(T(\C), K_f)^{F_\infty^T = +1}$ into $(K_f a_+ \otimes W_+) \oplus (K_f a_- \otimes W_-)$; the $e_f$-block of $\Omega_T$ becomes $\operatorname{diag}(\Omega_{+,f} I_h, \Omega_{-,f} I_h)$, so multiplying by $\Omega_{+,f}\Omega_{-,f}$ clears all $2h$ denominators simultaneously and writes $L'(f,\chi,1)$ as a $k$-linear combination of products of at most $3$ one-form integrals.
Piecewise Nash-arc replacement and Darboux grid averaging then realize $\lvert P(\Dtwo,\Dthree)\rvert$ as a compact semialgebraic volume in $\R^{1+\deg_{(2,3)} P}$.
For the matching lower bound, the Deligne cocharacter $g(t) \in \MT(\C)$ (acting by $t^{-p}$ on $I^{p,q}$) scales $\Omega_{\pm,f}$ and canonical heights by $t$, hence scales $L'(f,1)$ by $t^2$ and $L'(f,\chi,1)$ by $t^3$, while~\cite[Proposition~2.1]{Twi26} forces any $m$-dimensional volume to scale as a polynomial of degree at most $m-1$; by \Cref{thm:main}\textup{(i)}, the top weighted-homogeneous part $P_{\mathrm{top}}(\Dtwo,\Dthree)$ does not vanish, forcing $m \ge 1 + \deg_{(2,3)} P$.
Finally, in \Cref{sec:normalized}, Weil-restriction adjunction and Galois conjugation identify the CM property of the Hodge support of our projected Heegner heights with that of the $\Q$-simple factor $A_f$, reducing the $\Perstar$ criterion of~\cite{HJ26Heights} directly to whether $f$ has complex multiplication.

\subsection{Related Work and Priority Boundaries}\label{subsec:related}

To clarify exact priority and credit prior work accurately, \Cref{tab:comparison} summarizes the relationship between the present paper and closely related recent results from December 2026 as well as our companion paper~\cite{HJ26Heights}.

\begin{table}[htbp]
  \centering
  \small
  \renewcommand{\arraystretch}{1.22}
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{3.1cm}@{}}
    \toprule
    \textbf{Work} & \textbf{Objects Treated} & \textbf{Main Conclusions} & \textbf{Boundary vs.\ This Paper} \\
    \midrule
    Geiger~\cite{Gei26}\newline (Dec 15, 2026) & Single elliptic curve $E/\Q$, $r$ rational points; rank-one $L'(E,1)$ & $\det Y \notin \Per$, $\vdeg(\Omega_E \det Y)=r+2$; for one rank-$1$ $E/\Q$, $\vdeg(L'(E,1))=3$, $L'(E,1)/\Omega_E \in \Perstar \Leftrightarrow$ CM & Single $E/\Q$ only; no joint independence across curves/newforms, no $L'(f,\chi,1)$, no exponentials \\
    Tanaka~\cite{Tan26}\newline (Dec 2026) & Single elliptic curve $W/\Q$ with $\lvert j(W)\rvert_p > 1$ & Transcendence over $\Q$ of $\operatorname{Reg}_{\mathrm{BSD}}(W,P)$ and $\hhat_W(P)$ via curve-cover readiness & Single curve with multiplicative reduction; no $L'(E,1)$, no joint independence or $\vdeg$ \\
    Goel~\cite{Goe26NonCrit}\newline (Dec 13, 2026) & All primitive newforms $g$ ($w \ge 2$), non-critical $L(g,m)$ ($m \ge w$) & Joint algebraic independence of all $L(g,m)$ ($m \ge w$) over $\Kpure \cdot \KMT$ & Disjoint from central derivatives $L'(f,1)$ and $L'(f,\chi,1)$; combines with us in \Cref{thm:goel} \\
    Goel~\cite{Goe26NonPer}\newline (Dec 13, 2026) & Pure modular periods, critical $L(f,j)$ ($w \ge 3$), non-CM $(f,f)$ & Non-effectiveness and exact Wan degrees of pure modular entries and critical values & Does not treat central derivatives or canonical heights \\
    Companion paper~\cite{HJ26Heights}\newline (Dec 2026) & Canonical heights on arbitrary abelian varieties over number fields & Complete algebraic relations over $\Fzero$, exponentials, $\Per$ and $\Perstar$ classification, minimal $\pi$-powers & Provides upstream height-relations and $\Perstar$/$\pi$-power interfaces; no modular $L$-derivatives \\
    \textbf{This paper} & All weight-$2$ newforms $f \in S_2^{\new}(\Gamma_0(N))$ and deduplicated Gross--Zagier $L'(f,\chi,1)$ & Joint independence of $\Dtwo \cup \Dthree$ over $\Fzero$ and exponentials over $\FKZ$; unification with $\mathcal{N}$; exact $\vdeg = 1+\deg_{(2,3)} P$; CM dichotomy for normalized derivatives & Weight $2$, trivial character, simple zeros, odd $D$ under Heegner hypothesis; no rank $\ge 2$ BSD formula \\
    \bottomrule
  \end{tabular}
  \caption{Comparison of scope and priority between closely related December 2026 preprints, our companion height-relations paper, and the present work.}
  \label{tab:comparison}
\end{table}

Other December 2026 period-theoretic preprints---including Long and Le Blanc~\cite{LL26Schanuel,LL26OneMotives} (relative Schanuel and $1$-motive period conjectures), Goel~\cite{Goe26Prob1} (decidability of period relations and Hodge-theoretic period equality), and \texttt{twinheterodox}~\cite{Twi26} (semialgebraic volume dimension)---supply essential upstream inputs cited directly below, while work on Gamma values, multiple polylogarithms, and Hurwitz zeta values addresses disjoint families of numbers.

\subsection{Organization}\label{subsec:org}

The remainder of the paper is organized as follows.
In \Cref{sec:prelim}, we establish global conventions and state precisely the upstream arithmetic inputs imported from our companion paper~\cite{HJ26Heights} and from~\cite{OAI26EZP,Goe26Prob1,LL26Schanuel,Twi26}, verifying that the dependency graph is acyclic.
In \Cref{sec:projection}, we prove the Projection Height Independence Lemma (\Cref{prop:projection}).
In \Cref{sec:newforms}, we treat anemic Hecke projectors, the absolute normalization of the Gross--Zagier formula, and auxiliary-field rational Heegner descent for ordinary simple-zero derivatives.
In \Cref{sec:classgroup}, we analyze Weil restrictions, prove the Minkowski--inertia Galois separation theorem (\Cref{thm:galois-sep}) and the necessity of our deduplication conditions (\Cref{prop:dedup}), and assemble the proofs of \Cref{thm:main}, \Cref{cor:elliptic}, and \Cref{thm:goel}.
In \Cref{sec:volume}, we establish the eigenperiod factorization, single- and double-block denominator cancellation, compact semialgebraic realization (completing the $\Per$-membership clause of \Cref{thm:main}\textup{(ii)}), and Deligne cocharacter scaling lower bound, proving \Cref{thm:vol}.
In \Cref{sec:normalized}, we prove \Cref{thm:norm} and illustrate the results on explicit non-CM and CM curves.
We conclude in \Cref{sec:concluding} with boundaries, open problems, and our verification and AI-assistance disclosure.

\section{Preliminaries and Upstream Arithmetic Inputs}\label{sec:prelim}

In this section we fix global conventions used throughout the paper and state verbatim the upstream theorems imported from our companion paper~\cite{HJ26Heights} and from the recent arithmetic tensor geometry literature~\cite{OAI26EZP,OAI26Mono,OAI26Schanuel,Goe26Prob1,LL26Schanuel,Twi26}.
Local notation specific to modular curves, Weil restrictions, or semialgebraic volumes is introduced just in time in Sections~\ref{sec:newforms}--\ref{sec:normalized}.

\subsection{Global Conventions}\label{subsec:conventions}

\paragraph{Fields and conjugation.}
Fix an algebraic closure $k := \Qbar \subset \C$, and write $\Ralg := k \cap \R$.
To avoid ambiguity between Galois, topological, and scalar complex conjugation, we maintain three distinct symbols throughout the paper:
\begin{itemize}
  \item $\iota \in G_{\Q} := \Gal(k/\Q)$ denotes complex conjugation acting on number fields, algebraic points of varieties defined over $\Q$, and Galois groups (while a fixed field embedding $k \hookrightarrow \Qlbar$ is always denoted by $\jmath$);
  \item $F_\infty$ (or $F_\infty^X$) denotes topological complex conjugation on the complex manifold $X(\C)$ of a variety $X/\Q$ and its induced $\Q$-linear involution on Betti homology $H_1(X(\C),\Q)$ (extended $k$- or $\C$-linearly when coefficients are extended);
  \item $\overline{\alpha}$ denotes ordinary complex conjugation of a scalar $\alpha \in \C$, and $\overline{\omega}$ the complex conjugate of a differential form.
\end{itemize}

\paragraph{Canonical heights and Rosati involution.}
For an abelian variety $A$ over a number field $K \subset k$ and a symmetric rational line bundle class $L \in \Pic^{\sym}(A)_{\Q}$ (i.e., $[-1]^* L = L$ in $\Pic(A)_{\Q}$), we denote by $\hhat_L : A(k) \to \R$ the \emph{absolute} logarithmic N\'eron--Tate canonical height associated to $L$ (normalized by dividing the sum of local contributions over places of a field of definition $F$ by $[F:\Q]$).
The associated symmetric bilinear height pairing is
\begin{equation}\label{eq:height-pairing}
  \langle P, Q \rangle_L := \frac{1}{2}\bigl(\hhat_L(P+Q) - \hhat_L(P) - \hhat_L(Q)\bigr),
\end{equation}
so that $\langle P, P \rangle_L = \hhat_L(P)$.
We extend $\langle \cdot, \cdot \rangle_L$ bilinearly over $k$ (and $\C$) to $(A(k) \otimes_{\Z} k) \times (A(k) \otimes_{\Z} k)$, noting that we write the bilinear extension explicitly and never silently switch to a sesquilinear pairing without stating so.

Given an abelian variety $A/\Q$, we write $\NS(A)_{\Q} := (\Pic(A)/\Pic^0(A)) \otimes_{\Z} \Q$ for its $\Q$-rational N\'eron--Severi space (which embeds into both $\NS(A_k)_{\Q}$ and $\Hom^0_{\Q}(A, A^\vee)$ via $L \mapsto \phi_L$, where $\phi_L(x) = t_x^* L \otimes L^{-1}$ and $t_x(y) = y + x$).
When $\lambda : A \to A^\vee$ is a polarization defined over $\Q$, the associated symmetric rational line bundle class is $L_\lambda := \frac{1}{2}(\id_A, \lambda)^* \PP_A \in \Pic^{\sym}(A)_{\Q}$, where $\PP_A$ is the Poincar\'e bundle on $A \times A^\vee$; since $\phi_{(\id_A,\lambda)^*\PP_A} = \lambda + \lambda^\vee = 2\lambda$, we have $\phi_{L_\lambda} = \lambda$.
The Rosati involution on $\End^0_{\Q}(A) := \End_{\Q}(A) \otimes_{\Z} \Q$ attached to $\lambda$ is $u^\dagger := \lambda^{-1} u^\vee \lambda$, extended $k$-linearly to $\End^0_{\Q}(A) \otimes_{\Q} k$ by $(u \otimes c)^\dagger := u^\dagger \otimes c$.
For $u \in \End^0_{\Q}(A)$ and $P, Q \in A(k)$, functoriality of canonical heights yields $\langle uP, Q \rangle_{L_\lambda} = \langle P, u^\dagger Q \rangle_{L_\lambda}$.

\paragraph{Periods and volume degree.}
Let $\Per \subset \C$ be the ring of effective Kontsevich--Zagier periods~\cite{KZ01}, consisting of complex numbers whose real and imaginary parts are absolutely convergent integrals of rational functions with $\Ralg$-coefficients over semialgebraic subsets of $\R^n$ defined over $\Ralg$.
Set $\Perstar := \Per[1/(2\pi i)]$ and $\FKZ := \acl_{\C}(\Frac(\Per))$.
Let $\LL := \{ z \in \C : \exp(z) \in k^\times \}$ denote the $\Q$-vector space of logarithms of nonzero algebraic numbers.
For $x \in \R^\times$, we write $\vdeg(x)$ for the least positive integer $m \ge 1$ such that $\lvert x \rvert = \vol_m(S)$ for a finite-volume semialgebraic set $S \subset \R^m$ defined over $\Ralg$ (and $\vdeg(x) = +\infty$ if no such $S$ exists).
Clearly $\vdeg(c x) = \vdeg(x)$ for every $c \in \Ralg^\times$ by scaling one coordinate, and $\vdeg(c) = 1$ for $c \in \Ralg^\times$ via the interval $[0, \lvert c \rvert] \subset \R$.

\paragraph{The base field $\Fzero$.}
We define $\Fzero \subset \C$ as in~\cite{HJ26Heights}: consider all separated finite-type algebraic pairs $(X,Y)$ over $k$ (with $Y \subset X$ closed), their rational Betti and algebraic de Rham cohomologies $H^q(X,Y)$, together with duals, tensor products, Tate twists $\Q(n)$, and subquotients in $\MHS$ that are compatible on the Betti and algebraic de Rham sides.
Let $\Fzero$ be the algebraic closure in $\C$ of the field generated over $k$ by all Betti--de Rham comparison matrix entries of those objects belonging to at least one of the three classes:
\begin{enumerate}[label=(\alph*)]
  \item pure polarizable mixed Hodge structures;
  \item objects with at most two nonzero weight-graded pieces ($\#\{n \in \Z : \gr^W_n \neq 0\} \le 2$);
  \item objects whose nonzero weights are all even ($\gr^W_{2j+1} = 0$ for all $j \in \Z$).
\end{enumerate}
By~\cite[Theorem~1.5(1) and Proposition~3.1]{Goe26Prob1} and~\cite[\S8.1]{LL26Schanuel}, every such comparison entry lies in $\Frac(\Per)$, so $\Fzero \subseteq \FKZ$.
Moreover, $\Kpure \subset \Fzero$ by~(a), $\KMT \subset \Fzero$ by~(c), $\LL \subset \Fzero$ by~(b) (and~(c), since $\log\alpha$ arises from the relative cohomology $H^1(\Gm, \{1,\alpha\})$, dual to the Kummer $1$-motive $[\Z \to \Gm]$, with weights $0$ and $2$), and every two-weight geometric extension lies in $\Fzero$ by~(b).

\subsection{Upstream Arithmetic Inputs}\label{subsec:inputs}

We cite five upstream period-theoretic results directly from their primary texts without reproving the underlying arithmetic tensor geometry, together with the classical real-place height formula (\Cref{prop:real-height}).

\begin{theorem}[Canonical Height Relations~{\cite{HJ26Heights}}]\label{thm:heights-companion}
Let $B/\Q$ be an abelian variety, let $b \in B(\Q)$ be a rational point generating a Zariski-dense subgroup $\Z b \subset B$, and let $L_1,\dots,L_s \in \Pic^{\sym}(B)_{\Q}$ be symmetric rational line bundle classes defined over $\Q$ whose first Chern classes are $\Q$-linearly independent in $\NS(B)_{\Q}$.
Then the canonical heights $\hhat_{L_1}(b), \dots, \hhat_{L_s}(b)$ belong to $\Frac(\Per)$ and are algebraically independent over $\Fzero$.
\end{theorem}

In~\cite{HJ26Heights}, \Cref{thm:heights-companion} is derived from the Hodge-theoretic period-orbit equality of Goel~\cite[Theorem~5.2(4)]{Goe26Prob1} (built on OpenAI's finite-precision comparison theorem~\cite[Theorem~7.6]{OAI26EZP}) via the commutator action of the unipotent radical of the joint Mumford--Tate group of the $1$-motives $H_1(G_i, \{1, s_i\})$.

For \Cref{thm:norm} alone, we additionally invoke the period-ring and minimal $\pi$-power classification of canonical heights from~\cite{HJ26Heights}.

\begin{theorem}[Period Membership and Minimal $\pi$-Powers for Heights~{\cite{HJ26Heights}}]\label{thm:pi-companion}
Let $B/\Q$ be an abelian variety with a $\Q$-rational polarization $\lambda$, let $b \in B(\Q)$ generate a Zariski-dense subgroup of $B$, and let $L_1,\dots,L_s \in \Pic^{\sym}(B)_{\Q}$ have $\Q$-linearly independent classes in $\NS(B)_{\Q}$, with $y_i := \hhat_{L_i}(b)$ and $f_i := \lambda^{-1}\phi_{L_i} \in \End^0_{\Q}(B)$.
Write $V := H_1(B(\C),\Q)$, $V_{\C} = W \oplus \overline{W}$ with $W = V^{-1,0}$ and $\overline{W} = V^{0,-1}$, and
\[
  \mathfrak{n} := \Lie(\MT(V))_{\C} \cap \Hom(\overline{W}, W).
\]
For $c = (c_1,\dots,c_s) \in k^s$, set $f_c := \sum_{i=1}^s c_i f_i \in \End^0_{\Q}(B) \otimes_{\Q} k$ and $c \cdot y := \sum_{i=1}^s c_i y_i$.
Let $\mathscr{L} := \{ c \in k^s : f_c E = 0 \text{ for all } E \in \mathfrak{n} \}$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textup{(Non-periodicity.)} $\Per \cap \acl_{\C}(k(y_1,\dots,y_s)) = k$.
  \item \textup{(Localization at $2\pi i$.)} $\Perstar \cap \acl_{\C}(k(y_1,\dots,y_s)) = k[c \cdot y : c \in \mathscr{L}]$. Moreover, $\mathscr{L}$ is $\Gal(k/\Q)$-stable (hence admits a $\Q$-basis).
  \item \textup{(Minimal $\pi$-power and volume degree for linear forms.)} If $c \in \mathscr{L} \cap \Ralg^s$ satisfies $c \cdot y \neq 0$, then for every integer $n \ge 0$,
  \[
    \pi^n (c \cdot y) \in \Per \iff n \ge 1,
  \]
  and for every integer $n \ge 1$, $\vdeg(\pi^n \lvert c \cdot y \rvert) = n + 2$.
\end{enumerate}
\end{theorem}

The next two results are used directly in \Cref{sec:volume} to prove our self-contained volume-dimension lower bound.

\begin{theorem}[Hodge-Theoretic Period Orbit Equality~{\cite[Theorem~5.2(4) and Proposition~3.1]{Goe26Prob1}}]\label{thm:goel-orbit}
Let $(X,Y)$ be a separated finite-type algebraic pair over $k = \Qbar$ (with $Y \subset X$ closed), and let $c$ be the Betti-to-de Rham comparison isomorphism of $H^*(X,Y;\Q) \oplus \Q(1)$ expressed in rational Betti and $k$-rational algebraic de Rham bases.
Then the base change to $\C$ of the $k$-Zariski closure of $c$ inside the ambient isomorphism scheme satisfies
\[
  \{c\}^{\Zar}_{\C} = c \cdot \MT\bigl(H^*(X,Y;\Q) \oplus \Q(1)\bigr)(\C).
\]
\end{theorem}

\begin{proposition}[Semialgebraic Volume Slicing~{\cite[Proposition~2.1]{Twi26}}]\label{prop:vol-slice}
For every integer $m \ge 1$, every finite $m$-dimensional Lebesgue volume $\vol_m(S)$ of a semialgebraic subset $S \subset \R^m$ defined over $\Ralg$ belongs to the $k$-linear span of the period pairings $\int_\gamma \eta = \langle \gamma, c^{-1}(\eta) \rangle$ (entries of the de Rham-to-Betti comparison $c^{-1}$) of relative cohomology groups $H^j(U, D; \Q)$ where $U/k$ is a smooth quasi-projective variety of dimension $\dim U \le m - 1$ and $D \subset U$ is either empty or a simple normal crossings divisor defined over $k$.
\end{proposition}

To pass from algebraic independence of central derivatives over $\Fzero$ to joint algebraic independence of their exponentials over $\FKZ$, we invoke Long and Le Blanc's relative Schanuel theorem (noting explicitly that~\cite[Theorem~8.2]{LL26Schanuel} relies on~\cite[Theorem~7.3]{OAI26Mono} and~\cite[Lemma~3.1]{OAI26Schanuel}, and does \emph{not} assume the additional Hypothesis~G introduced later in~\cite{LL26Schanuel}).

\begin{theorem}[Relative Schanuel Theorem over Periods~{\cite[Theorem~8.2]{LL26Schanuel}}]\label{thm:rel-schanuel}
Let $z_1, \dots, z_s \in \C$ and $w_i := \exp(z_i)$.
If every $z_i$ is algebraic over $\FKZ(w_1, \dots, w_s)$ (in particular, if $z_1,\dots,z_s \in \FKZ$), then
\[
  \trdeg_{\FKZ} \FKZ(w_1, \dots, w_s) = \dim_{\Q}\bigl( (\Q z_1 + \cdots + \Q z_s + \LL) / \LL \bigr).
\]
\end{theorem}

Finally, we recall the explicit real-place period formula for canonical height pairings on an abelian variety over $\Q$, following Bertrand~\cite{Ber17} and~\cite[\S3]{HJ26Heights}.

\begin{proposition}[Archimedean Real-Place Height Pairing Formula~{\cite{Ber17,HJ26Heights}}]\label{prop:real-height}
Let $A/\Q$ be an abelian variety of dimension $g \ge 1$ equipped with a symmetric rational line bundle class $L \in \Pic^{\sym}(A)_{\Q}$ defined over $\Q$ whose induced map $\phi_L : A \to A^\vee$ is an actual $\Q$-homomorphism (for instance, $L_\lambda = \frac{1}{2}(\id_A, \lambda)^* \PP_A$ for a $\Q$-rational polarization $\lambda$), and fix $P \in A(\Q)$.
Let $1 \to \Gm \to G_P \to A \to 0$ be the semiabelian extension over $\Q$ classified by $\phi_L(P) \in A^\vee(\Q)$.
Choose a $\Q$-basis $\omega = (\omega_1, \dots, \omega_g)^{\mathsf{t}}$ of $H^0(A, \Omega^1_{\Q})$, a $\Q$-basis $a_1, \dots, a_g$ of $H_1(A(\C), \Q)^{F_\infty = +1}$, and a $\Q$-rational invariant $1$-form $\theta_P$ on $G_P$ restricting to $dz/z$ on $\Gm$.
Let $\Omega := \bigl(\int_{a_r} \omega_j\bigr)_{1 \le j, r \le g} \in \GL_g(\R)$, let $\widetilde{a}_r \in H_1(G_P(\C), \Q)^{F_\infty = +1}$ be the unique $F_\infty$-invariant lift of $a_r$, and set $q_P := \bigl(\int_{\widetilde{a}_1}\theta_P, \dots, \int_{\widetilde{a}_g}\theta_P\bigr) \in \R^{1 \times g}$.

For any point $Q \in A(\Q)$, choose any rational lift $s_Q \in G_P(\Q)$ lying over $Q$, any rational $F_\infty$-invariant relative $1$-chain $\delta_Q$ from $0$ to $Q$ on $A(\C)$ (understood as an $F_\infty$-invariant closed $1$-cycle if $Q = 0$), and a rational $F_\infty$-invariant lift $\gamma_Q$ of $\delta_Q$ from $1$ to $s_Q$ on $G_P(\C)$.
Set $u_Q := \bigl(\int_{\delta_Q} \omega_1, \dots, \int_{\delta_Q} \omega_g\bigr)^{\mathsf{t}} \in \R^g$ and $m_{P,Q} := \int_{\gamma_Q} \theta_P \in \R$.
Then
\begin{equation}\label{eq:real-height}
  -2 \langle P, Q \rangle_L = m_{P,Q} + \sum_{p < \infty} \lambda_{P,p}(s_Q) - q_P \Omega^{-1} u_Q,
\end{equation}
where for each prime $p$, $\lambda_{P,p}(s_Q) \in \Q \log p$, with $\lambda_{P,p}(s_Q) = 0$ for all but finitely many $p$.
Moreover, the right-hand side of \eqref{eq:real-height} is independent of the choice of $s_Q$, $\delta_Q$, and $\gamma_Q$, and the contraction $q_P \Omega^{-1} u_Q$ is invariant under arbitrary $k$-linear changes of basis $(q_P, \Omega, u_Q) \mapsto (q_P V, U \Omega V, U u_Q)$ for $U, V \in \GL_g(k)$.
\end{proposition}

\begin{remark}[Acyclicity of dependencies]\label{rem:acyclic}
Neither the companion paper~\cite{HJ26Heights} nor~\cite{OAI26EZP,OAI26Mono,OAI26Schanuel,Goe26Prob1,Goe26NonCrit,LL26Schanuel,Twi26} invokes any theorem of the present paper.
In particular, \Cref{thm:heights-companion,thm:pi-companion} depend purely on abelian varieties, Deligne $1$-motives, and Hodge-theoretic period orbits, with no appeal to modular forms, Gross--Zagier formulas, or Heegner points.
\end{remark}

\section{Projected Canonical Heights and Disjoint Galois Constituents}\label{sec:projection}

In this section we prove a general bridge from the canonical height relations theorem (\Cref{thm:heights-companion}) to algebraic independence of projected canonical height pairings cut out by algebraic-coefficient endomorphism idempotents.
This mechanism allows us to treat distinct Galois conjugates $f \neq f^\sigma$ inside the same $\Q$-simple modular abelian variety $A_f$, as well as distinct class group character components inside a Weil restriction $\Res_{H/\Q} J_H$, on an entirely uniform footing.

For an abelian variety $A/\Q$ and a prime $\ell$, we write $V_\ell(A) := (\varprojlim_n A[\ell^n]) \otimes_{\Z_\ell} \Ql$ for its rational $\ell$-adic Tate module, and $V_\ell(A)_{\Qlbar} := V_\ell(A) \otimes_{\Ql} \Qlbar$.
Given a fixed field embedding $\jmath : k \hookrightarrow \Qlbar$, any element $e \in \End^0_{\Q}(A) \otimes_{\Q} k$ induces a $G_{\Q}$-equivariant endomorphism $e_\ell \in \End_{\Qlbar[G_{\Q}]}(V_\ell(A)_{\Qlbar})$ via $\End^0_{\Q}(A) \otimes_{\Q} k \xrightarrow{\id \otimes \jmath} \End^0_{\Q}(A) \otimes_{\Q} \Qlbar \to \End_{\Qlbar[G_{\Q}]}(V_\ell(A)_{\Qlbar})$.

\begin{proposition}[Projection Height Independence Lemma]\label{prop:projection}
Let $m \ge 1$, and let $T_1, \dots, T_m$ be abelian varieties over $\Q$, each equipped with a $\Q$-rational polarization $\lambda_i : T_i \to T_i^\vee$ (with associated symmetric rational line bundle class $L_i := \frac{1}{2}(\id_{T_i},\lambda_i)^*\PP_{T_i}$ and bilinear height pairing $\langle \cdot, \cdot \rangle_i := \langle \cdot, \cdot \rangle_{L_i}$) and a rational point $P_i \in T_i(\Q)$.
For each $1 \le i \le m$, let $e_i \in \End^0_{\Q}(T_i) \otimes_{\Q} \Ralg$ be a Rosati self-adjoint idempotent ($e_i^\dagger = e_i = e_i^2$), and set
\[
  Y_i := \langle P_i, e_i P_i \rangle_i \in \R.
\]
Suppose that:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $Y_i \neq 0$ for every $1 \le i \le m$; and
  \item there exist a prime $\ell$ and a single field embedding $\jmath : k \hookrightarrow \Qlbar$ such that each $\Qlbar[G_{\Q}]$-module $e_{i,\ell} V_\ell(T_i)_{\Qlbar}$ is semisimple, and for all $1 \le i < i' \le m$ the modules $e_{i,\ell} V_\ell(T_i)_{\Qlbar}$ and $e_{i',\ell} V_\ell(T_{i'})_{\Qlbar}$ share no common irreducible constituent.
\end{enumerate}
Then $Y_1, \dots, Y_m$ belong to $\Frac(\Per)$ and are algebraically independent over $\Fzero$.
\end{proposition}

\begin{proof}
Set $T := \prod_{i=1}^m T_i$ and $P := (P_1, \dots, P_m) \in T(\Q)$.
Let $B := (\overline{\Z P}^{\Zar})^\circ \subseteq T$ be the identity component of the Zariski closure of the cyclic subgroup generated by $P$.
Since $P \in T(\Q)$, the abelian subvariety $B$ is defined over $\Q$, and there exists a positive integer $M$ such that $b := M P \in B(\Q)$.
Because multiplication by $M$ is surjective on the connected algebraic group $B$, the subgroup $\Z b$ is Zariski dense in $B$.
Write $j : B \hookrightarrow T$ for the inclusion and $j_i := \pr_i \circ j : B \to T_i$ for the composition with the $i$-th projection.

\paragraph{Step 1: Representing $Y_i$ via symmetric rational line bundles.}
For each $i$, write $e_i = \sum_{\alpha} c_{i,\alpha} u_{i,\alpha}$ as a finite sum with $c_{i,\alpha} \in \Ralg$ and $u_{i,\alpha} \in \End^0_{\Q}(T_i)$.
Because $e_i^\dagger = e_i$ and the Rosati involution $\dagger$ is $\Q$-linear on $\End^0_{\Q}(T_i)$ (and extended $k$-linearly), replacing each $u_{i,\alpha}$ by its symmetrization
\[
  v_{i,\alpha} := \frac{1}{2}\bigl(u_{i,\alpha} + u_{i,\alpha}^\dagger\bigr) \in \End^0_{\Q}(T_i)^{\dagger = 1}
\]
preserves the identity $e_i = \sum_{\alpha} c_{i,\alpha} v_{i,\alpha}$.

For any $v \in \End^0_{\Q}(T_i)$, choose a positive integer $d_v$ such that $w := d_v v \in \End_{\Q}(T_i)$, and define the symmetric rational line bundle class
\[
  M_v := \frac{1}{4 d_v}\Bigl( (\id_{T_i} + w)^* L_i - (\id_{T_i} - w)^* L_i \Bigr) \in \Pic^{\sym}(T_i)_{\Q}.
\]
Using $\phi_{f^* L} = f^\vee \phi_L f$ and $\phi_{L_i} = \lambda_i$, we compute the induced homomorphism $\phi_{M_v} \in \Hom^0_{\Q}(T_i, T_i^\vee)$:
\begin{align*}
  \phi_{M_v}
  &= \frac{1}{4 d_v}\Bigl( (\id + w^\vee)\lambda_i(\id + w) - (\id - w^\vee)\lambda_i(\id - w) \Bigr) \\
  &= \frac{1}{2 d_v}\bigl(\lambda_i w + w^\vee \lambda_i\bigr)
  = \lambda_i \cdot \frac{v + v^\dagger}{2}.
\end{align*}
In particular, when $v = v_{i,\alpha}$ is Rosati self-adjoint, we have $\phi_{M_{v_{i,\alpha}}} = \lambda_i v_{i,\alpha}$.
Furthermore, by functoriality and quadraticity of canonical heights,
\begin{align*}
  \hhat_{M_v}(P_i)
  &= \frac{1}{4 d_v}\Bigl( \hhat_{L_i}(P_i + w P_i) - \hhat_{L_i}(P_i - w P_i) \Bigr) \\
  &= \frac{1}{4 d_v}\Bigl( 4 \langle P_i, w P_i \rangle_i \Bigr)
  = \langle P_i, v P_i \rangle_i.
\end{align*}
Pulling back to $B$ along $j_i$ yields symmetric rational line bundle classes $j_i^* M_{v_{i,\alpha}} \in \Pic^{\sym}(B)_{\Q}$ defined over $\Q$ such that
\[
  \hhat_{j_i^* M_{v_{i,\alpha}}}(b) = \hhat_{M_{v_{i,\alpha}}}(M P_i) = M^2 \langle P_i, v_{i,\alpha} P_i \rangle_i.
\]
Now form the $k$-coefficient N\'eron--Severi classes
\[
  D_i := \sum_{\alpha} c_{i,\alpha} \, c_1(j_i^* M_{v_{i,\alpha}}) \in \NS(B)_{\Q} \otimes_{\Q} k \qquad (1 \le i \le m).
\]
Recall that if a $\Q$-linear combination of symmetric rational line bundles on $B$ has trivial class in $\NS(B)_{\Q}$, then a positive integer multiple lies in $\Pic^0(B)$ while remaining symmetric, hence has trivial square in $\Pic(B)$ and therefore vanishing canonical height at $b$.
Consequently, the evaluation map $E \mapsto \hhat_E(b)$ descends to a well-defined $\Q$-linear functional $\NS(B)_{\Q} \to \R$; extending it $k$-linearly to $\NS(B)_{\Q} \otimes_{\Q} k \to \C$ sends $D_i$ to
\begin{equation}\label{eq:Di-height}
  \hhat_{D_i}(b) = \sum_{\alpha} c_{i,\alpha} \hhat_{j_i^* M_{v_{i,\alpha}}}(b) = M^2 \sum_{\alpha} c_{i,\alpha} \langle P_i, v_{i,\alpha} P_i \rangle_i = M^2 Y_i.
\end{equation}
Since $Y_i \neq 0$ by hypothesis~(a), we have $D_i \neq 0$ in $\NS(B)_{\Q} \otimes_{\Q} k$ for every $1 \le i \le m$.

\paragraph{Step 2: Linear independence of $D_1, \dots, D_m$ over $k$.}
The $\Q$-linear map $E \mapsto \phi_E$ from $\NS(B)_{\Q}$ to $\Hom^0_{\Q}(B, B^\vee)$ is injective because $\phi_E = 0$ forces $E \in \Pic^0(B)_{\Q}$, and tensoring over $\Q$ with $\Ql$ preserves injectivity.
Moreover, by Tate's injectivity theorem for abelian varieties~\cite[Theorem~12.5]{Mil08}, the $\Ql$-linear map $\Hom^0_{\Q}(B, B^\vee) \otimes_{\Q} \Ql \hookrightarrow \Hom_{\Ql[G_{\Q}]}(V_\ell(B), V_\ell(B^\vee))$ is injective.
Composing these two $\Ql$-linear injections between finite-dimensional $\Ql$-vector spaces gives
\[
  \NS(B)_{\Q} \otimes_{\Q} \Ql \hookrightarrow \Hom^0_{\Q}(B, B^\vee) \otimes_{\Q} \Ql \hookrightarrow \Hom_{\Ql[G_{\Q}]}\bigl(V_\ell(B), V_\ell(B^\vee)\bigr).
\]
Base-changing over $\Ql$ to $\Qlbar$ (using the canonical isomorphism $\Hom_{\Ql[G_{\Q}]}(V_\ell(B), V_\ell(B^\vee)) \otimes_{\Ql} \Qlbar \xrightarrow{\sim} \Hom_{\Qlbar[G_{\Q}]}(V_\ell(B)_{\Qlbar}, V_\ell(B^\vee)_{\Qlbar})$ for finite-dimensional $\Ql$-spaces) and precomposing with the injection $\id \otimes \jmath : \NS(B)_{\Q} \otimes_{\Q} k \hookrightarrow \NS(B)_{\Q} \otimes_{\Q} \Qlbar$ yields an injection
\[
  \Psi : \NS(B)_{\Q} \otimes_{\Q} k \hookrightarrow \Hom_{\Qlbar[G_{\Q}]}\bigl(V_\ell(B)_{\Qlbar}, V_\ell(B^\vee)_{\Qlbar}\bigr).
\]
By Step~1, the image $\Phi_i := \Psi(D_i)$ is the $G_{\Q}$-equivariant composite
\begin{equation}\label{eq:Phi-i}
  \Phi_i : V_\ell(B)_{\Qlbar} \xrightarrow{\;j_{i,\ell}\;} V_\ell(T_i)_{\Qlbar} \xrightarrow{\;\lambda_{i,\ell} \circ e_{i,\ell}\;} V_\ell(T_i^\vee)_{\Qlbar} \xrightarrow{\;j_{i,\ell}^\vee\;} V_\ell(B^\vee)_{\Qlbar}.
\end{equation}
Because $D_i \neq 0$ and $\Psi$ is injective, $\Phi_i \neq 0$, so its image $W_i := \im(\Phi_i) \subseteq V_\ell(B^\vee)_{\Qlbar}$ is a nonzero $\Qlbar[G_{\Q}]$-submodule.
Because $\Phi_i$ factors through the projection $e_{i,\ell} : V_\ell(T_i)_{\Qlbar} \to e_{i,\ell} V_\ell(T_i)_{\Qlbar}$, the module $W_i$ is a quotient of a submodule of $e_{i,\ell} V_\ell(T_i)_{\Qlbar}$.
By hypothesis~(b), each $e_{i,\ell} V_\ell(T_i)_{\Qlbar}$ is semisimple and its irreducible constituents are disjoint from those of $e_{i',\ell} V_\ell(T_{i'})_{\Qlbar}$ for every $i' \neq i$.
Hence the nonzero submodules $W_1, \dots, W_m \subseteq V_\ell(B^\vee)_{\Qlbar}$ are semisimple and have pairwise disjoint sets of irreducible constituents.

It follows that the sum $\sum_{i=1}^m W_i \subseteq V_\ell(B^\vee)_{\Qlbar}$ is a direct sum $\bigoplus_{i=1}^m W_i$: indeed, for any $i$, the sum $\sum_{i' \neq i} W_{i'}$ is a quotient of the external direct sum $\bigoplus_{i' \neq i} W_{i'}$, so every irreducible constituent of $W_i \cap \sum_{i' \neq i} W_{i'}$ must appear both in $W_i$ and in some $W_{i'}$ ($i' \neq i$), forcing the intersection to be zero.
Therefore, if $\sum_{i=1}^m \gamma_i \Phi_i = 0$ for scalars $\gamma_i \in \Qlbar$, then for every $v \in V_\ell(B)_{\Qlbar}$ we have $\sum_{i=1}^m \gamma_i \Phi_i(v) = 0$ with $\gamma_i \Phi_i(v) \in W_i$, whence $\gamma_i \Phi_i(v) = 0$ for every $i$ and $v$.
Since $\Phi_i \neq 0$, this forces $\gamma_i = 0$ for all $i$.
Thus $\Phi_1, \dots, \Phi_m$ are linearly independent over $\Qlbar$, and consequently $D_1, \dots, D_m$ are linearly independent over $k$ in $\NS(B)_{\Q} \otimes_{\Q} k$.

\paragraph{Step 3: Descent to a rational N\'eron--Severi basis.}
Let $U_{\Q} \subseteq \NS(B)_{\Q}$ be the finite-dimensional $\Q$-subspace spanned by the finite collection $\{ c_1(j_i^* M_{v_{i,\alpha}}) \}_{i,\alpha}$, and pick a $\Q$-basis $E_1, \dots, E_s$ of $U_{\Q}$ represented by symmetric rational line bundles defined over $\Q$ on $B$.
By \Cref{thm:heights-companion}, the real numbers $z_r := \hhat_{E_r}(b)$ ($1 \le r \le s$) lie in $\Frac(\Per)$ and are algebraically independent over $\Fzero$.

Write $D_i = \sum_{r=1}^s \beta_{i,r} E_r$ with $\beta_{i,r} \in k$.
By \eqref{eq:Di-height}, we have
\[
  M^2 Y_i = \sum_{r=1}^s \beta_{i,r} z_r \qquad (1 \le i \le m).
\]
Because $D_1, \dots, D_m$ are $k$-linearly independent in $U_{\Q} \otimes_{\Q} k = \bigoplus_{r=1}^s k E_r$, the $m \times s$ matrix $(\beta_{i,r})$ over $k$ has full row rank $m$ (in particular $m \le s$).
Extending $(\beta_{i,r})$ to an invertible $s \times s$ matrix over $k \subseteq \Fzero$ shows that the $m$ linear forms $M^2 Y_1, \dots, M^2 Y_m$ belong to $\Frac(\Per)$ and are algebraically independent over $\Fzero$.
Dividing by $M^2 \in \Q^\times \subset \Fzero^\times$ concludes the proof.
\end{proof}

\section{Weight-Two Newforms, Heegner Points, and Simple Central Zeros}\label{sec:newforms}

In this section we set up the modular curve $X_0(N)$ and its Jacobian $J_0(N)$, construct the Rosati self-adjoint anemic Hecke projectors $e_f$, record the exact absolute normalization of the Gross--Zagier height formula, and establish the rational Heegner point representation for every ordinary simple-zero newform $f \in \mathcal{I}_2$.

\subsection{Anemic Hecke Projectors and Modular Galois Representations}\label{subsec:hecke}

Let $N \ge 1$ be an integer, let $X = X_0(N)/\Q$ be the modular curve classifying cyclic $N$-isogenies of elliptic curves, and let $J = J_0(N)/\Q$ be its Jacobian equipped with its canonical principal polarization $\lambda_J : J \xrightarrow{\sim} J^\vee$ (induced by a symmetric theta divisor class $\Theta \in \Pic^{\sym}(J)_{\Q}$, so $\phi_\Theta = \lambda_J$).
For each prime $p \nmid N$, the Hecke correspondence $T_p$ on $X_0(N)$ is defined over $\Q$ and is self-dual~\cite[Chapter~I, \S2, after (2.3)]{GZ86}, hence induces a Rosati self-adjoint endomorphism $T_p \in \End_{\Q}(J)^{\dagger = 1}$.
Let $\TT^{(N)}_{\Q} \subset \End^0_{\Q}(J)$ denote the commutative $\Q$-subalgebra generated by $\{ T_p : p \nmid N \}$ (the anemic Hecke algebra).

By Atkin--Lehner theory~\cite{AL70,Li75} (see also~\cite[\S9.1 and Proposition~9.4.3]{RS11}), $\TT^{(N)}_{\Q}$ is a finite-dimensional commutative semisimple $\Q$-algebra isomorphic to a finite product $\prod_{[g]} K_g$, where $[g]$ ranges over the $\Gal(k/\Q)$-orbits of normalized cuspidal newforms $g \in S_2^{\new}(\Gamma_0(M))$ of levels $M \mid N$, and $K_g = \Q(\{a_n(g)\}_{n \ge 1}) \subset \Ralg$ is the totally real Hecke eigenvalue field of $g$.
Direct inspection on differentials confirms that for a normalized newform $f(z) = \sum_{n \ge 1} a_n(f) q^n \in S_2^{\new}(\Gamma_0(N))$ of \emph{exact} level $N$, the joint eigenspace of $\{ T_p : p \nmid N \}$ on $H^0(J, \Omega^1)_{\C} \cong S_2(\Gamma_0(N))$ with eigenvalue system $\{a_p(f) : p \nmid N\}$ has complex dimension $1$, spanned by the algebraic differential
\[
  \omega_f := 2\pi i f(z)\,dz = \sum_{n \ge 1} a_n(f) q^n \frac{dq}{q} \in H^0(X_{K_f}, \Omega^1) = H^0(J_{K_f}, \Omega^1),
\]
which is defined over $K_f$ by the $q$-expansion principle at the $\Q$-rational cusp $\infty$.
Indeed, strong multiplicity one~\cite[Theorems~3 and~5]{AL70} ensures that no other newform $g$ of any level $M \mid N$ (nor any oldform arising from $M < N$) shares the same unramified eigenvalues $\{a_p(f) : p \nmid N\}$.

Consequently, inside $\TT^{(N)}_{\Q} \otimes_{\Q} K_f \subset \End^0_{\Q}(J) \otimes_{\Q} \Ralg$, there is a unique primitive idempotent $e_f$ satisfying $T_p e_f = a_p(f) e_f$ for all $p \nmid N$.
Concretely, choosing finitely many primes $p_1, \dots, p_t \nmid N$ separating the eigensystem of $f$ from the finitely many other eigensystems occurring in $S_2(\Gamma_0(N))$, Lagrange interpolation in the operators $T_{p_1}, \dots, T_{p_t}$ yields $e_f$ explicitly as a $K_f$-linear combination of products of $T_p$ ($p \nmid N$).
In particular:
\begin{itemize}
  \item $e_f \in \TT^{(N)}_{\Q} \otimes_{\Q} K_f \subset \End^0_{\Q}(J) \otimes_{\Q} \Ralg$ is a Rosati self-adjoint idempotent ($e_f^\dagger = e_f = e_f^2$);
  \item $e_f^*$ acts as the projection onto the one-dimensional subspace $\C \omega_f \subset H^0(J, \Omega^1)_{\C}$, and therefore $e_f$ has rank $1$ on $\Lie(J) \otimes_{\Q} K_f$ and rank $2$ on $H_1(J(\C), K_f)$.
\end{itemize}

For a prime $\ell$ and a fixed embedding $\jmath : k \hookrightarrow \Qlbar$, define the $\Qlbar[G_{\Q}]$-module
\[
  \rho_{f,\jmath} := e_{f,\ell} V_\ell(J_0(N))_{\Qlbar}.
\]
The following proposition collects the exact properties of $\rho_{f,\jmath}$ required for \Cref{prop:projection} and the Galois separation in \Cref{sec:classgroup}.

\begin{proposition}[Properties of $\rho_{f,\jmath}$]\label{prop:rho-f}
Fix a prime $\ell$ and a field embedding $\jmath : k \hookrightarrow \Qlbar$.
For every normalized newform $f \in S_2^{\new}(\Gamma_0(N))$ of arbitrary level $N \ge 1$ (including CM newforms):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $\dim_{\Qlbar} \rho_{f,\jmath} = 2$, and $\rho_{f,\jmath}$ is unramified at every prime $p \nmid N\ell$.
  \item The determinant of $\rho_{f,\jmath}$ on all of $G_{\Q}$ equals the $\ell$-adic cyclotomic character $\chi_\ell : G_{\Q} \to \Z_\ell^\times \subset \Qlbar^\times$. In particular, for every prime $p \neq \ell$ (including primes $p \mid N$), $\det(\rho_{f,\jmath}(g)) = 1$ for every $g$ in the inertia subgroup $I_p \subset G_{\Q}$.
  \item For every prime $p \nmid N\ell$, an arithmetic Frobenius element $\Frob_p \in G_{\Q}$ satisfies $\tr(\rho_{f,\jmath}(\Frob_p)) = \jmath(a_p(f))$.
  \item $\rho_{f,\jmath}$ is irreducible as a $\Qlbar[G_{\Q}]$-module.
  \item If $f' \in S_2^{\new}(\Gamma_0(N'))$ is another normalized newform whose complex Fourier expansion differs from that of $f$ (including the case where $f' = f^\sigma \neq f$ is a nontrivial Galois conjugate of $f$), then $\rho_{f,\jmath} \not\cong \rho_{f',\jmath}$ as $\Qlbar[G_{\Q}]$-modules.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} Under the comparison isomorphism $V_\ell(J) \cong H_1(J(\C), \Q) \otimes_{\Q} \Ql$ (compatible with $\End^0_{\Q}(J)$), we have $\dim_{\Qlbar} \rho_{f,\jmath} = \tr(e_f \mid V_\ell(J)_{\Qlbar}) = \tr(e_f \mid H_1(J(\C), \C)) = 2$.
Since $J_0(N)$ has good reduction at every prime $p \nmid N$, the N\'eron--Ogg--Shafarevich criterion implies that $V_\ell(J)$, and hence its summand $\rho_{f,\jmath}$, is unramified at all $p \nmid N\ell$~\cite[Lemma~14.3.1 and Theorem~14.3.2]{RS11}.

\emph{(ii)} The canonical principal polarization $\lambda_J$ gives a nondegenerate, alternating, $G_{\Q}$-equivariant Weil pairing $\varpi_\ell : V_\ell(J)_{\Qlbar} \times V_\ell(J)_{\Qlbar} \to \Qlbar(1)$.
Because $e_f$ is Rosati self-adjoint, $\varpi_\ell(e_f x, (1 - e_f) y) = \varpi_\ell(x, e_f(1 - e_f) y) = 0$ for all $x, y \in V_\ell(J)_{\Qlbar}$.
Hence $\varpi_\ell$ restricts to a nondegenerate alternating pairing on the two-dimensional space $\rho_{f,\jmath}$ with values in $\Qlbar(1)$, yielding an isomorphism of $G_{\Q}$-modules $\bigwedge^2 \rho_{f,\jmath} \cong \Qlbar(1)$, i.e., $\det \rho_{f,\jmath} = \chi_\ell$.
Because $\Q(\mu_{\ell^\infty})/\Q$ is unramified outside $\ell$, every inertia subgroup $I_p$ with $p \neq \ell$ lies in $\ker(\chi_\ell)$, proving the second assertion even when $p \mid N$.

\emph{(iii)} For $p \nmid N\ell$, the Eichler--Shimura congruence relation~\cite[Theorem~12.6.4 and Theorem~14.3.2]{RS11} gives $T_p = \Frob_p + \Ver_p = \Frob_p + p \Frob_p^{-1}$ on $V_\ell(J)$.
On the two-dimensional space $\rho_{f,\jmath}$, we have $\det(\rho_{f,\jmath}(\Frob_p)) = \chi_\ell(\Frob_p) = p$; by the Cayley--Hamilton theorem, $\rho_{f,\jmath}(\Frob_p) + p\rho_{f,\jmath}(\Frob_p)^{-1} = \tr(\rho_{f,\jmath}(\Frob_p)) I_2$, whence $\tr(\rho_{f,\jmath}(\Frob_p)) = \jmath(a_p(f))$.

\emph{(iv)} By Faltings's semisimplicity and endomorphism theorems~\cite[S\"atze~3 and~4]{Fal83}, the module $V_\ell(J)$ is semisimple over $\Ql[G_{\Q}]$ and the natural map $\End^0_{\Q}(J) \otimes_{\Q} \Ql \to \End_{\Ql[G_{\Q}]}(V_\ell(J))$ is an isomorphism.
Since $\operatorname{char}(\Ql) = 0$, semisimplicity and commutants are preserved under base extension to $\Qlbar$, so $V_\ell(J)_{\Qlbar}$ and its direct summand $\rho_{f,\jmath}$ are semisimple $\Qlbar[G_{\Q}]$-modules, and
\[
  \End_{\Qlbar[G_{\Q}]}(\rho_{f,\jmath}) \cong e_f \bigl(\End^0_{\Q}(J) \otimes_{\Q} \Qlbar\bigr) e_f.
\]
On the other hand, in characteristic zero the tangent-space action $\End^0_{\Q}(J) \hookrightarrow \End_{\Q}(\Lie(J))$ is faithful, hence remains injective after tensoring with $\Qlbar$ via $\jmath$:
\[
  e_f \bigl(\End^0_{\Q}(J) \otimes_{\Q} \Qlbar\bigr) e_f \hookrightarrow \End_{\Qlbar}\bigl(e_f(\Lie(J) \otimes_{\Q} \Qlbar)\bigr) \cong \Qlbar,
\]
because $\dim_{\Qlbar} e_f(\Lie(J) \otimes_{\Q} \Qlbar) = 1$.
Thus $\End_{\Qlbar[G_{\Q}]}(\rho_{f,\jmath}) = \Qlbar$.
A semisimple finite-dimensional representation over $\Qlbar$ with one-dimensional endomorphism algebra is irreducible.

\emph{(v)} Suppose $\rho_{f,\jmath} \cong \rho_{f',\jmath}$.
Comparing Frobenius traces at all primes $p \nmid N N' \ell$ via~(iii) gives $\jmath(a_p(f)) = \jmath(a_p(f'))$ in $\Qlbar$.
Since $\jmath : k \hookrightarrow \Qlbar$ is a single fixed injective field embedding, $a_p(f) = a_p(f')$ in $k \subset \C$ for all $p \nmid NN'\ell$.
By strong multiplicity one~\cite{AL70,Li75} (which allows omitting any finite set of primes, including $\ell$), this forces $N = N'$ and $f = f'$ as complex Fourier series, a contradiction.
\end{proof}

\subsection{Heegner Points and the Gross--Zagier Formula}\label{subsec:gz-norm}

Let $f \in S_2^{\new}(\Gamma_0(N))$ and let $D < 0$ be a negative odd fundamental discriminant such that every prime $p \mid N$ splits in $K := \Q(\sqrt{D})$.
In particular, $D$ is squarefree, $D \equiv 1 \pmod 4$, and $\gcd(D, N) = 1$.
We verify that the classical Heegner hypothesis ($D$ is a square modulo $4N$) holds for every $N \ge 1$: for every odd prime $p \mid N$, $\bigl(\frac{D}{p}\bigr) = 1$, so by Hensel's lemma $D$ is a square modulo $p^r$ for all $r \ge 1$; if $2 \mid N$, then $2$ splits in $K$, which is equivalent to $D \equiv 1 \pmod 8$, so by Hensel's lemma at $2$, $D$ is a square modulo $4 \cdot 2^{\ord_2(N)}$; if $2 \nmid N$, then $D \equiv 1 \pmod 4$ is already a square modulo $4$.
By the Chinese Remainder Theorem, $D \equiv \square \pmod{4N}$.

Let $\OO_K$ be the ring of integers of $K$, let $u := \lvert \OO_K^\times \rvert / 2$ (so $u = 3$ if $D = -3$ and $u = 1$ for all other negative odd fundamental discriminants $D \le -7$), let $H$ be the Hilbert class field of $K$, let $C := \Gal(H/K) \cong \Cl_K$ via the Artin isomorphism, and let $h := \lvert C \rvert$.
Choose a Heegner point $x \in X_0(N)(H)$ of discriminant $D$ corresponding under~\cite[Chapter~II, \S1, p.~235]{GZ86} to a pair $([\mathfrak{a}], \mathfrak{n})$, where $\mathfrak{a}$ is a fractional ideal of $K$ and $\mathfrak{n} \subset \OO_K$ is a primitive integral ideal of norm $N$.
Let $c := [x] - [\infty] \in J(H)$.
For any character $\chi : C \to k^\times \subset \C^\times$, define the eigencomponent
\[
  c_\chi := \sum_{a \in C} \chi(a)^{-1} a(c) \in J(H) \otimes_{\Z} k.
\]
Because $e_f \in \TT^{(N)}_{\Q} \otimes_{\Q} K_f$ is the exact anemic Hecke projector onto the $f$-isotypic component, the element $e_f c_\chi$ coincides with the projection $c_{\chi, f}$ in~\cite[Chapter~I, \S6, p.~230 and Chapter~V, \S1, p.~308]{GZ86}.
Let $L(f, \chi, s)$ be the Gross--Zagier $L$-series defined in~\cite[Chapter~I, \S5, (5.3)--(5.4)]{GZ86}, which satisfies $L(f,\chi,1) = 0$ by~\cite[Chapter~I, Proposition~(5.5)]{GZ86}.

Let us record the exact conversion from Gross--Zagier's height normalization to our absolute canonical height pairing $\langle \cdot, \cdot \rangle_\Theta^\abs$ on $J$ (with respect to the symmetric theta divisor $\Theta$):
\begin{itemize}
  \item By~\cite[Chapter~I, (4.3) and (6.4)]{GZ86}, Gross--Zagier's height $\hhat_H$ over $H$ is the field-relative N\'eron--Tate height over $H$ associated to $2\Theta$, satisfying $\hhat_H = h \hhat_K = 2h \hhat_{\Q}^{\mathrm{GZ}}$.
  \item Since $[H : \Q] = 2h$ and $\hhat_{2\Theta}^\abs = 2 \hhat_\Theta^\abs$, we have $\hhat_H(z) = 2h \cdot 2 \hhat_\Theta^\abs(z) = 4h \langle z, z \rangle_\Theta^\abs$ on $J(H) \otimes_{\Z} \R$.
  \item Extending to $J(H) \otimes_{\Z} k$: since $e_f$ has real algebraic coefficients in $K_f \subset \Ralg$ and $\overline{\chi(a)} = \chi(a)^{-1}$, the coefficient-wise complex conjugate of $e_f c_\chi$ is $e_f c_{\chi^{-1}}$. Therefore the Hermitian height of $e_f c_\chi$ equals the $k$-bilinear pairing $\langle e_f c_\chi, e_f c_{\chi^{-1}} \rangle_\Theta^\abs$.
\end{itemize}
Substituting $\hhat_H(e_f c_\chi) = 4h \langle e_f c_\chi, e_f c_{\chi^{-1}} \rangle_\Theta^\abs$ into~\cite[Chapter~I, Theorem~(6.3)]{GZ86},
\[
  L'(f, \chi, 1) = \frac{8\pi^2(f,f)}{h u^2 \lvert D \rvert^{1/2}} \hhat_H(e_f c_\chi),
\]
yields the exact absolute-height identity
\begin{equation}\label{eq:gz-abs}
  L'(f, \chi, 1) = \frac{32\pi^2(f,f)}{u^2 \lvert D \rvert^{1/2}} \langle e_f c_\chi, e_f c_{\chi^{-1}} \rangle_\Theta^\abs.
\end{equation}
Notice that $8\pi^2(f,f) = \iint_{X_0(N)(\C)} i\,\omega_f \wedge \overline{\omega_f}$ is a nonzero $k$-linear combination of products of pure weight-$1$ periods of $J$ (by the Riemann bilinear relations, detailed explicitly in \Cref{prop:eigenperiods} below), so $32\pi^2(f,f)/(u^2 \lvert D \rvert^{1/2}) \in \Kpure^\times \subset \Fzero^\times$.

\subsection{Simple Central Zeros and Auxiliary-Field Rational Heegner Descent}\label{subsec:ordinary}

Now let $f \in \mathcal{I}_2$, so $f \in S_2^{\new}(\Gamma_0(N))$ satisfies $\ord_{s=1} L(f,s) = 1$.
Let $w_N$ denote the Fricke Atkin--Lehner involution on $X_0(N)$, acting on the upper half-plane by $w_N(z) = -1/(Nz)$ and on $S_2(\Gamma_0(N))$ by $(w_N f)(z) = N^{-1} z^{-2} f(-1/(Nz))$.
Since $w_N^2 = 1$ and $f$ is a newform, we have $w_N f = \lambda_N f$ with $\lambda_N \in \{\pm 1\}$.
For the completed $L$-function $\Lambda(f,s) = N^{s/2}(2\pi)^{-s}\Gamma(s) L(f,s) = \int_0^\infty f(iy)(y\sqrt{N})^s \frac{dy}{y}$, substituting $y = (N u)^{-1}$ uses $f(i/(Nu)) = N(iu)^2(w_N f)(iu) = -N u^2 \lambda_N f(iu)$ and gives the functional equation $\Lambda(f, s) = -\lambda_N \Lambda(f, 2-s)$.
Because $\ord_{s=1} L(f,s) = 1$ is odd, the functional equation sign is $\varepsilon = -\lambda_N = -1$, and therefore
\begin{equation}\label{eq:wn-plus}
  w_N f = +f.
\end{equation}

We now apply the nonvanishing theorem of Bump, Friedberg, and Hoffstein~\cite[Introduction, Theorem~(ii), pp.~543--544]{BFH90} (alternatively Waldspurger~\cite{Wal85} with prescribed local splitting at $2N$; cf.~\cite[Chapter~V, Corollary~(1.3), p.~309]{GZ86}) to $f$ with the finite set of primes $S := \{ p : p \mid 2N \}$.
Since $f$ has even weight $2$, trivial character, and functional equation sign $\varepsilon = -1$,~\cite[Theorem~(ii)]{BFH90} produces a fundamental discriminant $D$ such that:
\begin{enumerate}[label=(\arabic*)]
  \item $\varepsilon D > 0$, hence $D < 0$;
  \item every prime $p \mid 2N$ splits in $K := \Q(\sqrt{D})$ (in particular $2$ splits in $K$, so $D \equiv 1 \pmod 8$, which forces $D$ to be negative, odd, squarefree, and $D \le -7$, hence $u = 1$); and
  \item the twisted central value $L(f \otimes \chi_D, 1)$ (given by analytic continuation of $\sum_{n \ge 1} a_n(f) \chi_D(n) n^{-s}$, where $\chi_D(n) = \bigl(\frac{D}{n}\bigr)$) is nonzero.
\end{enumerate}
For the trivial class group character $\chi = 1_{\Cl}$ of $K$, the Gross--Zagier $L$-series factors as $L(f, 1_{\Cl}, s) = L(f,s) L(f \otimes \chi_D, s)$~\cite[Chapter~V, p.~309]{GZ86}, so differentiating at $s=1$ and using $L(f,1) = 0$ gives
\begin{equation}\label{eq:trivial-deriv}
  L'(f, 1_{\Cl}, 1) = L'(f, 1) \cdot L(f \otimes \chi_D, 1).
\end{equation}

\begin{proposition}[Rational Heegner Point Representation]\label{prop:rational-heegner}
Let $f \in \mathcal{I}_2$ and let $D < 0$ be an auxiliary odd fundamental discriminant chosen as above so that every prime dividing $2N$ splits in $K = \Q(\sqrt{D})$ and $L(f \otimes \chi_D, 1) \neq 0$.
Let $c = [x] - [\infty] \in J(H)$ be a Heegner divisor of discriminant $D$, set $y := \sum_{a \in C} a(c) \in J(K)$, and define the $\Q$-rational point
\[
  P_f := y + \iota(y) \in J(\Q).
\]
Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $e_f(\iota(y)) = e_f(y)$ in $J(K) \otimes_{\Z} K_f$, and hence $e_f P_f = 2 e_f y$ in $J(K) \otimes_{\Z} K_f$;
  \item we have the exact identity (with $u = 1$ since $D \le -7$)
  \begin{equation}\label{eq:ordinary-height}
    L'(f, 1) \cdot L(f \otimes \chi_D, 1) = \frac{8\pi^2(f,f)}{u^2 \lvert D \rvert^{1/2}} \langle P_f, e_f P_f \rangle_\Theta^\abs;
  \end{equation}
  \item we have $\langle P_f, e_f P_f \rangle_\Theta^\abs > 0$ and $L'(f, 1) = \kappa_f \langle P_f, e_f P_f \rangle_\Theta^\abs$ for a constant $\kappa_f \in \Kpure^\times \subset \Fzero^\times$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} Under the complex moduli parametrization of Heegner points~\cite[Chapter~II, \S1, pp.~235--236]{GZ86}, write $x = ([\mathfrak{a}_0], \mathfrak{n})$ for a primitive ideal $\mathfrak{n} \subset \OO_K$ of norm $N$.
As $a$ ranges over $C = \Gal(H/K) \cong \Cl_K$, the Galois conjugates $a(x)$ run exactly once over $([\mathfrak{a}], \mathfrak{n})$ for $[\mathfrak{a}] \in \Cl_K$.
Complex conjugation $\iota$ acts on Heegner points by $\iota([\mathfrak{a}], \mathfrak{n}) = ([\overline{\mathfrak{a}}], \overline{\mathfrak{n}})$ and fixes the $\Q$-rational cusp $\infty$.
Meanwhile, the Fricke involution $w_N$ sends $([\mathfrak{a}], \mathfrak{n}) \mapsto ([\mathfrak{a}\mathfrak{n}^{-1}], \overline{\mathfrak{n}})$ and sends $\infty \mapsto 0$.
Since both $[\mathfrak{a}] \mapsto [\overline{\mathfrak{a}}]$ and $[\mathfrak{a}] \mapsto [\mathfrak{a}\mathfrak{n}^{-1}]$ are bijections on $\Cl_K$, summing over all $[\mathfrak{a}] \in \Cl_K$ gives
\[
  \iota(y) - w_N(y) = h\bigl([0] - [\infty]\bigr) \in J(\Q).
\]
By the Manin--Drinfeld theorem~\cite{Man72,Dri73}, the cuspidal divisor class $[0] - [\infty]$ is torsion in $J(\Q)$, so $\iota(y) = w_N(y)$ in $J(K) \otimes_{\Z} \Q$.

On $H^0(J, \Omega^1)_{\C} \cong S_2(\Gamma_0(N))$, the involution $w_N$ commutes with all $T_p$ ($p \nmid N$), hence commutes with $e_f$, and satisfies $(w_N)^*(\omega_f) = \omega_{w_N f} = +\omega_f$ by \eqref{eq:wn-plus}.
Thus $(e_f \circ (w_N)_*)^* = (w_N)^* \circ e_f^* = e_f^*$ on $H^0(J, \Omega^1)_{\C}$ (since both sides send $\omega_f \mapsto \omega_f$ and annihilate every other eigenform).
By faithfulness of the cotangent representation $\End^0_{\Q}(J) \otimes_{\Q} \C \hookrightarrow \End_{\C}(H^0(J, \Omega^1)_{\C})$, we obtain $e_f \circ (w_N)_* = e_f$ in $\End^0_{\Q}(J) \otimes_{\Q} K_f$.
Therefore, in $J(K) \otimes_{\Z} K_f$,
\[
  e_f(\iota(y)) = e_f(w_N(y)) = (e_f \circ (w_N)_*)(y) = e_f(y),
\]
whence $e_f P_f = e_f(y + \iota(y)) = 2 e_f y$.

\emph{(ii)} Since $y = c_{1_{\Cl}}$ and $e_f$ is a Rosati self-adjoint idempotent, part~(i) gives
\[
  \langle P_f, e_f P_f \rangle_\Theta^\abs = \langle e_f P_f, e_f P_f \rangle_\Theta^\abs = 4 \langle e_f y, e_f y \rangle_\Theta^\abs = 4 \langle e_f c_{1_{\Cl}}, e_f c_{1_{\Cl}} \rangle_\Theta^\abs.
\]
Combining this with \eqref{eq:gz-abs} (for $\chi = 1_{\Cl}$) and \eqref{eq:trivial-deriv} yields \eqref{eq:ordinary-height}.

\emph{(iii)} Since $L'(f, 1) \neq 0$ and $L(f \otimes \chi_D, 1) \neq 0$, equation \eqref{eq:ordinary-height} forces $\langle P_f, e_f P_f \rangle_\Theta^\abs \neq 0$, and positive definiteness of $\langle \cdot, \cdot \rangle_\Theta^\abs$ on $J(\Q) \otimes_{\Z} \R$ gives $\langle P_f, e_f P_f \rangle_\Theta^\abs = \hhat_\Theta^\abs(e_f P_f) > 0$.
Finally, $8\pi^2(f,f) \in \Kpure^\times$ and $L(f \otimes \chi_D, 1) \in \Kpure^\times$ (explicitly proved via closed modular symbols in \Cref{prop:eigenperiods} below, and classically due to Shimura~\cite{Shi76,Shi77}; cf.~\cite[Proposition~5.2]{Goe26NonPer}), so
\[
  \kappa_f := \frac{8\pi^2(f,f)}{u^2 \lvert D \rvert^{1/2} L(f \otimes \chi_D, 1)} \in \Kpure^\times \subset \Fzero^\times. \qedhere
\]
\end{proof}

\section{Class Group Characters, Galois Separation, and Joint Independence}\label{sec:classgroup}

In this section we lift Gross--Zagier class group derivatives $L'(f,\chi,1)$ ($\chi^2 \neq 1$) to rational points on the Weil restriction $T = \Res_{H/\Q} J_0(N)_H$, prove the irreducibility and pairwise separation of all associated two- and four-dimensional $\ell$-adic Galois representations across arbitrary levels, Galois conjugates, characters, and discriminants, explain why the deduplication conditions in \Cref{def:families} are sharp, and complete the proofs of \Cref{thm:main}, \Cref{cor:elliptic}, and \Cref{thm:goel}.

\subsection{Weil Restriction and Central Dihedral Idempotents}\label{subsec:weil-res}

Fix a triple $(f, D, \{\chi, \chi^{-1}\}) \in \mathcal{I}_3$ as in \Cref{def:families}, with $f \in S_2^{\new}(\Gamma_0(N))$, $J = J_0(N)$, $K = \Q(\sqrt{D})$, $H$ the Hilbert class field of $K$, and $C = \Gal(H/K)$ of order $h$.
Because $H$ is the maximal everywhere unramified abelian extension of $K$, the extension $H/\Q$ is Galois with group
\[
  G := \Gal(H/\Q) = C \rtimes \langle \iota \rangle, \qquad \lvert G \rvert = 2h,
\]
where complex conjugation $\iota$ acts on $C$ by inversion ($\iota a \iota^{-1} = a^{-1}$ for all $a \in C$), because for every fractional ideal $\mathfrak{a}$ of $K$ the product $\mathfrak{a}\overline{\mathfrak{a}} = (\Nm_{K/\Q}(\mathfrak{a}))$ is principal.

Consider the Weil restriction abelian variety
\[
  T := \Res_{H/\Q} J_H,
\]
defined over $\Q$.
For every $\Q$-algebra $R$, we have $T(R) = J(R \otimes_{\Q} H)$; in particular, $T(\Q) = J(H)$, so the Heegner divisor class $c = [x] - [\infty] \in J(H)$ defines a $\Q$-rational point $P \in T(\Q)$.
Under the fixed embedding $H \subset k \subset \C$, the canonical isomorphism $k \otimes_{\Q} H \xrightarrow{\sim} \prod_{\sigma \in G} k$, $\alpha \otimes \beta \mapsto (\alpha\,\sigma(\beta))_{\sigma \in G}$, induces an isomorphism of abelian varieties over $k$,
\begin{equation}\label{eq:T-split}
  T_k \xrightarrow{\;\sim\;} \prod_{\sigma \in G} J_k,
\end{equation}
under which the point $P \in T(\Q)$ has coordinates $(\sigma(c))_{\sigma \in G}$, and the following commuting actions hold:
\begin{itemize}
  \item \emph{Galois action.} For $\gamma \in G_{\Q}$ with restriction $\bar{\gamma} := \gamma|_H \in G$, the action on $x = (x_\sigma)_{\sigma \in G} \in T(k)$ is given by $(\gamma \cdot x)_\sigma = \gamma(x_{\bar{\gamma}^{-1}\sigma})$.
  \item \emph{$\Q$-automorphisms from $G$.} Each $g \in G = \Aut(H/\Q)$ acts on $R \otimes_{\Q} H$ via $\id_R \otimes g$, inducing a $\Q$-automorphism $[g] \in \Aut_{\Q}(T)$ satisfying $[g_1 g_2] = [g_1] \circ [g_2]$. In the coordinates \eqref{eq:T-split}, we have $([g](x))_\sigma = x_{\sigma g}$, and on $T(\Q) = J(H)$ we have $[g](c) = g(c)$.
\end{itemize}
Equip $T_k = \prod_{\sigma \in G} J_k$ with the product of the canonical principal polarizations $\lambda_J$ on each factor (associated to the symmetric line bundle $L_T := \sum_{\sigma \in G} \pr_\sigma^* \Theta$).
Because $G_{\Q}$ permutes the factors, this product polarization descends to a $\Q$-rational principal polarization $\lambda_T : T \xrightarrow{\sim} T^\vee$.
Since each $[g]$ simply permutes the factors via $\sigma \mapsto \sigma g$, it preserves $\lambda_T$, so its Rosati adjoint is
\[
  [g]^\dagger = [g]^{-1} = [g^{-1}].
\]
Moreover, $\End^0_{\Q}(J)$ acts diagonally on $T$ by functoriality of $\Res_{H/\Q}$, commuting with every $[g]$ and preserving the Rosati involution.

Now define, inside $\Q[G] \otimes_{\Q} \Ralg \subset \End^0_{\Q}(T) \otimes_{\Q} \Ralg$, the element
\begin{equation}\label{eq:p-chi}
  p_\chi := \frac{1}{h} \sum_{a \in C} \bigl(\chi(a) + \chi(a)^{-1}\bigr) [a], \qquad
  e := e_f p_\chi = p_\chi e_f.
\end{equation}
Because $\chi(a)$ is a root of unity, $\chi(a) + \chi(a)^{-1} = 2\operatorname{Re}(\chi(a)) \in \Ralg$, so $e \in \End^0_{\Q}(T) \otimes_{\Q} \Ralg$.
For the fixed embedding $\jmath : k \hookrightarrow \Qlbar$ (suppressing $\jmath$ from $\chi$ when viewing $\chi : C \to \Qlbar^\times$), define the induced two-dimensional representation
\[
  \sigma_{D,\chi} := \Ind_{G_K}^{G_{\Q}} \chi,
\]
which factors through $G = C \rtimes \langle \iota \rangle$ and is trivial on $G_H$.
Because $\chi^2 \neq 1$, we have $\chi \neq \chi^{-1} = \chi^\iota$, so $\sigma_{D,\chi}$ is irreducible by Mackey's criterion.

\begin{lemma}[Projected Height and Tate Module on $\Res_{H/\Q} J_H$]\label{lem:weil-res}
Let $(f, D, \{\chi, \chi^{-1}\}) \in \mathcal{I}_3$, and let $T = \Res_{H/\Q} J_H$, $P \in T(\Q)$, and $e = e_f p_\chi$ be as above.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $e$ is a Rosati self-adjoint idempotent in $\End^0_{\Q}(T) \otimes_{\Q} \Ralg$.
  \item The projected height pairing satisfies $\langle P, e P \rangle_{L_T}^\abs > 0$ (and hence $L'(f, \chi, 1) > 0$) and
  \begin{equation}\label{eq:gz-T}
    L'(f, \chi, 1) = \frac{8\pi^2(f,f)\,h}{u^2 \lvert D \rvert^{1/2}} \langle P, e P \rangle_{L_T}^\abs.
  \end{equation}
  \item For every prime $\ell$ and embedding $\jmath : k \hookrightarrow \Qlbar$, there is an isomorphism of $\Qlbar[G_{\Q}]$-modules
  \begin{equation}\label{eq:tate-T}
    e_\ell V_\ell(T)_{\Qlbar} \cong \bigl(\rho_{f,\jmath} \otimes_{\Qlbar} \sigma_{D,\chi}\bigr)^{\oplus 2}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} Write $\varepsilon_\chi := \frac{1}{h}\sum_{a \in C} \chi(a)^{-1}[a]$ and $\varepsilon_{\chi^{-1}} := \frac{1}{h}\sum_{a \in C} \chi(a)[a]$ inside $k[C]$.
Since $C$ is abelian and $\chi \neq \chi^{-1}$, $\varepsilon_\chi$ and $\varepsilon_{\chi^{-1}}$ are orthogonal idempotents, so $p_\chi = \varepsilon_\chi + \varepsilon_{\chi^{-1}}$ satisfies $p_\chi^2 = p_\chi$.
Using $[a]^\dagger = [a^{-1}]$ and replacing $a$ by $a^{-1}$ in the sum shows $p_\chi^\dagger = p_\chi$.
Because $e_f$ commutes with $p_\chi$ and satisfies $e_f^\dagger = e_f = e_f^2$, the product $e = e_f p_\chi$ is a Rosati self-adjoint idempotent.

\emph{(ii)} For any $x, y \in T(\Q) = J(H)$, functoriality and Galois invariance of the absolute canonical height give
\[
  \langle x, y \rangle_{L_T}^\abs = \sum_{\sigma \in G} \langle \sigma(x), \sigma(y) \rangle_\Theta^\abs = \lvert G \rvert \langle x, y \rangle_\Theta^\abs = 2h \langle x, y \rangle_\Theta^\abs.
\]
Under $T(\Q) \otimes_{\Z} k = J(H) \otimes_{\Z} k$, we have $p_\chi(c) = \frac{1}{h}\sum_{a \in C}(\chi(a) + \chi(a)^{-1}) a(c) = \frac{1}{h}(c_\chi + c_{\chi^{-1}})$, so
\[
  \langle P, e P \rangle_{L_T}^\abs = \langle e P, e P \rangle_{L_T}^\abs = \frac{2h}{h^2} \bigl\langle e_f(c_\chi + c_{\chi^{-1}}),\; e_f(c_\chi + c_{\chi^{-1}}) \bigr\rangle_\Theta^\abs.
\]
For every $a \in C$ and any characters $\psi_1, \psi_2$ of $C$, we have $a(c_{\psi_r}) = \psi_r(a) c_{\psi_r}$; since the height pairing on $J(H)$ is $C$-invariant,
\[
  \langle e_f c_{\psi_1}, e_f c_{\psi_2} \rangle_\Theta^\abs = \psi_1(a)\psi_2(a) \langle e_f c_{\psi_1}, e_f c_{\psi_2} \rangle_\Theta^\abs
\]
for all $a \in C$, which forces $\langle e_f c_{\psi_1}, e_f c_{\psi_2} \rangle_\Theta^\abs = 0$ whenever $\psi_1 \psi_2 \neq 1$.
Because $\chi^2 \neq 1$, both diagonal terms $\langle e_f c_\chi, e_f c_\chi \rangle_\Theta^\abs$ and $\langle e_f c_{\chi^{-1}}, e_f c_{\chi^{-1}} \rangle_\Theta^\abs$ vanish, while the two cross terms are equal by symmetry of the bilinear pairing.
Hence
\[
  \langle P, e P \rangle_{L_T}^\abs = \frac{4}{h} \langle e_f c_\chi, e_f c_{\chi^{-1}} \rangle_\Theta^\abs.
\]
Substituting this into \eqref{eq:gz-abs} immediately yields \eqref{eq:gz-T}.
Since $L'(f, \chi, 1) \neq 0$, equation \eqref{eq:gz-T} forces $e P \neq 0$ in $T(\Q) \otimes_{\Z} \R$, whence $\langle P, e P \rangle_{L_T}^\abs = \hhat_{L_T}^\abs(e P) > 0$ by positive definiteness of $\hhat_{L_T}^\abs$ (and consequently $L'(f, \chi, 1) > 0$).

\emph{(iii)} By \eqref{eq:T-split}, identifying a tuple $(v_\sigma)_{\sigma \in G} \in \bigoplus_{\sigma \in G} V_\ell(J)_{\Qlbar}$ with $\sum_{\sigma \in G} v_\sigma \otimes \sigma$ yields an isomorphism
\[
  V_\ell(T)_{\Qlbar} \cong V_\ell(J)_{\Qlbar} \otimes_{\Qlbar} \Qlbar[G]
\]
in which $\gamma \in G_{\Q}$ acts by $\gamma \cdot (v \otimes \sigma) = \gamma(v) \otimes (\bar{\gamma}\sigma)$ (the left regular representation of $G$ on $\Qlbar[G]$) and $[g] \in \Aut_{\Q}(T)$ acts on the right by $[g](v \otimes \sigma) = v \otimes (\sigma g^{-1})$.
Now notice that the character of the irreducible two-dimensional $G$-representation $\sigma_{D,\chi} = \Ind_C^G \chi$ is given by $\tr_{\sigma_{D,\chi}}(a) = \chi(a) + \chi(a)^{-1}$ for $a \in C$ and $\tr_{\sigma_{D,\chi}}(g) = 0$ for $g \in G \setminus C$.
Therefore, the central primitive idempotent of $\sigma_{D,\chi}$ in $Z(\Qlbar[G])$ is precisely
\[
  \frac{\dim \sigma_{D,\chi}}{\lvert G \rvert} \sum_{g \in G} \tr_{\sigma_{D,\chi}}(g^{-1})\,g = \frac{2}{2h} \sum_{a \in C} \bigl(\chi(a) + \chi(a)^{-1}\bigr) a,
\]
which agrees with the element acting on the right of $\Qlbar[G]$ under $p_\chi$ (since $a \mapsto a^{-1}$ leaves the sum invariant).
By Wedderburn's decomposition of the left regular representation of $G$, the image $p_\chi \Qlbar[G]$ is the $\sigma_{D,\chi}$-isotypic component of $\Qlbar[G]$, isomorphic as a left $\Qlbar[G]$-module to $\sigma_{D,\chi}^{\oplus \dim \sigma_{D,\chi}} = \sigma_{D,\chi}^{\oplus 2}$.
Applying $e = e_f p_\chi$ on the tensor product gives \eqref{eq:tate-T}.
\end{proof}

\subsection{Galois Separation Across Levels, Characters, and Discriminants}\label{subsec:galois-sep}

We now prove the core representation-theoretic separation theorem covering both families $\mathcal{I}_2$ and $\mathcal{I}_3$ simultaneously.
Notice that the proof handles CM newforms, forms with inner twists, Galois conjugates, and arbitrary bad reduction at primes dividing $N'$ completely uniformly.

\begin{theorem}[Irreducibility and Separation of Twisted Modular Representations]\label{thm:galois-sep}
Let $\mathcal{S}_2 \subset \mathcal{I}_2$ and $\mathcal{S}_3 \subset \mathcal{I}_3$ be arbitrary finite subsets.
Choose a prime $\ell$ not dividing $N$ or $D$ for any $f \in \mathcal{S}_2$ or $(f, D, \{\chi,\chi^{-1}\}) \in \mathcal{S}_3$, and fix a single field embedding $\jmath : k \hookrightarrow \Qlbar$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textup{(Irreducibility.)} For every $(f, D, \{\chi, \chi^{-1}\}) \in \mathcal{S}_3$, the restriction $\rho_{f,\jmath}|_{G_H}$ is irreducible, and the four-dimensional representation $\rho_{f,\jmath} \otimes_{\Qlbar} \sigma_{D,\chi}$ is irreducible as a $\Qlbar[G_{\Q}]$-module.
  \item \textup{(Fixed discriminant.)} If $(f, D, \{\chi, \chi^{-1}\}), (f', D, \{\chi', \chi'^{-1}\}) \in \mathcal{S}_3$ have the same discriminant $D$ and satisfy $\rho_{f,\jmath} \otimes \sigma_{D,\chi} \cong \rho_{f',\jmath} \otimes \sigma_{D,\chi'}$, then $f = f'$ and $\{\chi, \chi^{-1}\} = \{\chi', \chi'^{-1}\}$.
  \item \textup{(Distinct discriminants.)} If $(f, D, \{\chi, \chi^{-1}\}), (f', D', \{\chi', \chi'^{-1}\}) \in \mathcal{S}_3$ have $D \neq D'$, then $\rho_{f,\jmath} \otimes \sigma_{D,\chi} \not\cong \rho_{f',\jmath} \otimes \sigma_{D',\chi'}$.
  \item \textup{(Disjointness across families.)} All irreducible $\Qlbar[G_{\Q}]$-modules in the collection
  \[
    \bigl\{ \rho_{f,\jmath} : f \in \mathcal{S}_2 \bigr\} \;\cup\; \bigl\{ \rho_{f,\jmath} \otimes_{\Qlbar} \sigma_{D,\chi} : (f, D, \{\chi, \chi^{-1}\}) \in \mathcal{S}_3 \bigr\}
  \]
  are pairwise non-isomorphic.
\end{enumerate}
\end{theorem}

\begin{proof}
We first establish a general unramifiedness lemma that drives both~(i) and~(ii).

\begin{claim}[Minkowski Unramifiedness Lemma]\label{claim:minkowski}
Let $D < 0$ be a negative odd fundamental discriminant with Hilbert class field $H$, and let $f_1 \in S_2^{\new}(\Gamma_0(N_1))$ and $f_2 \in S_2^{\new}(\Gamma_0(N_2))$ be normalized newforms such that $\gcd(D, N_1 N_2 \ell) = 1$.
Then the conjugation action of $G_{\Q}$ on $\Hom_{\Qlbar[G_H]}(\rho_{f_1,\jmath}, \rho_{f_2,\jmath})$ is trivial; equivalently,
\[
  \Hom_{\Qlbar[G_H]}(\rho_{f_1,\jmath}, \rho_{f_2,\jmath}) = \Hom_{\Qlbar[G_{\Q}]}(\rho_{f_1,\jmath}, \rho_{f_2,\jmath}).
\]
\end{claim}

\begin{proof}[Proof of \Cref{claim:minkowski}]
Set $E := \Hom_{\Qlbar[G_H]}(\rho_{f_1,\jmath}, \rho_{f_2,\jmath})$.
The group $G_{\Q}$ acts on $E$ by $(g \cdot \phi)(v) := \rho_{f_2,\jmath}(g)\,\phi(\rho_{f_1,\jmath}(g)^{-1} v)$.
Since $G_H \trianglelefteq G_{\Q}$ acts trivially on $E$, this action factors through a finite quotient $\overline{G}$ of $G = \Gal(H/\Q)$, corresponding to a finite Galois subextension $L/\Q$ inside $H$.
We check the ramification of $L/\Q$ at every finite prime $p$:
\begin{itemize}
  \item If $p \nmid D$, then $K = \Q(\sqrt{D})$ is unramified at $p$, and since $H/K$ is everywhere unramified, $H/\Q$ (and hence $L/\Q$) is unramified at $p$.
  \item If $p \mid D$, then $\gcd(D, N_1 N_2 \ell) = 1$ implies $p \nmid N_1 N_2 \ell$. By \Cref{prop:rho-f}\textup{(i)}, both $\rho_{f_1,\jmath}$ and $\rho_{f_2,\jmath}$ are unramified at $p$, meaning that the inertia subgroup $I_p \subset G_{\Q}$ acts trivially on both $\rho_{f_1,\jmath}$ and $\rho_{f_2,\jmath}$. Hence $I_p$ acts trivially on $E$, so $I_p$ maps trivially into $\Gal(L/\Q)$, and $L/\Q$ is unramified at $p$ as well.
\end{itemize}
Therefore $L/\Q$ is a finite Galois extension of $\Q$ unramified at every finite prime.
By Minkowski's discriminant bound (the Hermite--Minkowski theorem), $L = \Q$, so $\overline{G} = \{1\}$ and $G_{\Q}$ acts trivially on $E$.
\end{proof}

\paragraph{Proof of~(i).}
Let $(f, D, \{\chi,\chi^{-1}\}) \in \mathcal{S}_3$.
By \Cref{prop:rho-f}\textup{(iv)}, $\rho_{f,\jmath}$ is irreducible as a $\Qlbar[G_{\Q}]$-module.
Because $G_H$ is a finite-index normal subgroup of $G_{\Q}$, Clifford's theorem implies that $\rho_{f,\jmath}|_{G_H}$ is semisimple (any irreducible $G_H$-submodule has finitely many $G_{\Q}$-conjugates, each irreducible, whose sum is a nonzero $G_{\Q}$-submodule and hence all of $\rho_{f,\jmath}$).
Applying \Cref{claim:minkowski} with $f_1 = f_2 = f$ gives
\[
  \End_{\Qlbar[G_H]}(\rho_{f,\jmath}) = \End_{\Qlbar[G_{\Q}]}(\rho_{f,\jmath}) = \Qlbar,
\]
so $\rho_{f,\jmath}|_{G_H}$ is irreducible.

Now let $U$ denote the two-dimensional underlying $\Qlbar$-vector space of $\sigma_{D,\chi}$, and let $M \subseteq \rho_{f,\jmath} \otimes_{\Qlbar} U$ be any $\Qlbar[G_{\Q}]$-submodule.
Because $\sigma_{D,\chi}|_{G_H}$ is trivial, $M$ is a $G_H$-submodule of the isotypic module $\rho_{f,\jmath}|_{G_H} \otimes_{\Qlbar} U$, where $\rho_{f,\jmath}|_{G_H}$ is irreducible with endomorphism ring $\Qlbar$.
Therefore $M = \rho_{f,\jmath} \otimes_{\Qlbar} U'$ for the unique subspace $U' := \Hom_{G_H}(\rho_{f,\jmath}, M) \subseteq U$.
For every $g \in G_{\Q}$, $G_{\Q}$-invariance of $M$ gives
\[
  \rho_{f,\jmath} \otimes_{\Qlbar} U' = M = g(M) = \rho_{f,\jmath}(g)(\rho_{f,\jmath}) \otimes_{\Qlbar} \sigma_{D,\chi}(g)(U') = \rho_{f,\jmath} \otimes_{\Qlbar} \sigma_{D,\chi}(g)(U'),
\]
which forces $\sigma_{D,\chi}(g)(U') = U'$ for all $g \in G_{\Q}$.
Since $\sigma_{D,\chi}$ is irreducible (as $\chi^2 \neq 1$), we conclude that $U' = 0$ or $U' = U$, so $M = 0$ or $M = \rho_{f,\jmath} \otimes_{\Qlbar} U$.
Hence $\rho_{f,\jmath} \otimes_{\Qlbar} \sigma_{D,\chi}$ is irreducible.

\paragraph{Proof of~(ii).}
Suppose $\rho_{f,\jmath} \otimes \sigma_{D,\chi} \cong \rho_{f',\jmath} \otimes \sigma_{D,\chi'}$ as $\Qlbar[G_{\Q}]$-modules.
Restricting to $G_H$ yields $(\rho_{f,\jmath}|_{G_H})^{\oplus 2} \cong (\rho_{f',\jmath}|_{G_H})^{\oplus 2}$.
Since both $\rho_{f,\jmath}|_{G_H}$ and $\rho_{f',\jmath}|_{G_H}$ are irreducible by~(i), the Krull--Schmidt theorem gives $\rho_{f,\jmath}|_{G_H} \cong \rho_{f',\jmath}|_{G_H}$, so $\Hom_{\Qlbar[G_H]}(\rho_{f,\jmath}, \rho_{f',\jmath}) \neq 0$.
By \Cref{claim:minkowski}, $\Hom_{\Qlbar[G_{\Q}]}(\rho_{f,\jmath}, \rho_{f',\jmath}) \neq 0$, whence $\rho_{f,\jmath} \cong \rho_{f',\jmath}$ as $\Qlbar[G_{\Q}]$-modules, and \Cref{prop:rho-f}\textup{(v)} yields $f = f'$.

Now set $\rho := \rho_{f,\jmath} = \rho_{f',\jmath}$, and apply the functor $\Hom_{\Qlbar[G_H]}(\rho, -)$ with its natural $G_{\Q}$-action $(g \cdot \psi)(v) = g(\psi(\rho(g)^{-1} v))$.
For any representation $W$ of $G_{\Q}$ trivial on $G_H$, the canonical map $W \to \Hom_{\Qlbar[G_H]}(\rho, \rho \otimes W)$ sending $w \mapsto (v \mapsto v \otimes w)$ is $G_{\Q}$-equivariant and is an isomorphism because $\End_{\Qlbar[G_H]}(\rho) = \Qlbar$.
Applying this to $\rho \otimes \sigma_{D,\chi} \cong \rho \otimes \sigma_{D,\chi'}$ yields $\sigma_{D,\chi} \cong \sigma_{D,\chi'}$ as $\Qlbar[G_{\Q}]$-modules.
Restricting to $G_K$ gives $\chi \oplus \chi^{-1} \cong \chi' \oplus \chi'^{-1}$, forcing $\chi' \in \{\chi, \chi^{-1}\}$.

\paragraph{Proof of~(iii).}
Assume $D \neq D'$ and suppose for contradiction that $\rho_{f,\jmath} \otimes \sigma_{D,\chi} \cong \rho_{f',\jmath} \otimes \sigma_{D',\chi'}$.
Because $D$ and $D'$ are distinct negative odd fundamental discriminants, they are distinct squarefree negative integers, so their sets of prime divisors are distinct.
Swapping $(f, D, \chi)$ and $(f', D', \chi')$ if necessary, there exists a prime $p$ such that $p \mid D$ and $p \nmid D'$.
Note that $p \neq \ell$ by our choice of $\ell$, and $p \nmid N$ because $\gcd(D, N) = 1$ (whereas we make no assumption on whether $p$ divides $N'$).

Because $p \mid D$, the prime $p$ ramifies in $K = \Q(\sqrt{D})$ with ramification index $2$, while $H/K$ is unramified at $p$.
Thus there exists an inertia element $g \in I_p \subset G_{\Q}$ whose image $\bar{g} \in G = \Gal(H/\Q)$ lies in $G \setminus C$ and has order $2$.
In the generalized dihedral group $G = C \rtimes \langle \iota \rangle$, every element of $G \setminus C$ has the form $a\iota$ ($a \in C$).
In the standard induced basis $\{e_1, e_\iota\}$ of $\sigma_{D,\chi} = \Ind_C^G \chi$, the reflection $a\iota$ acts by the matrix $\bigl(\begin{smallmatrix} 0 & \chi(a) \\ \chi(a)^{-1} & 0 \end{smallmatrix}\bigr)$, which has trace $0$ and determinant $-1$, hence eigenvalues $\{1, -1\}$.
Meanwhile, since $p \nmid N\ell$, \Cref{prop:rho-f}\textup{(i)} implies that $\rho_{f,\jmath}$ is unramified at $p$, so $\rho_{f,\jmath}(g) = I_2$.
Consequently, the eigenvalues of $(\rho_{f,\jmath} \otimes \sigma_{D,\chi})(g)$ (with multiplicity) are $\{1, 1, -1, -1\}$.

On the other side, since $p \nmid D'$ and $H'/K'$ is everywhere unramified, the extension $H'/\Q$ is unramified at $p$, so $\sigma_{D',\chi'}(g) = I_2$.
Let $\mu_1, \mu_2 \in \Qlbar^\times$ be the eigenvalues of $\rho_{f',\jmath}(g)$.
Then the eigenvalues of $(\rho_{f',\jmath} \otimes \sigma_{D',\chi'})(g) = \rho_{f',\jmath}(g) \otimes I_2$ are $\{\mu_1, \mu_1, \mu_2, \mu_2\}$.
Comparing multisets with $\{1, 1, -1, -1\}$ forces $\{\mu_1, \mu_2\} = \{1, -1\}$, and hence
\[
  \det\bigl(\rho_{f',\jmath}(g)\bigr) = \mu_1 \mu_2 = -1.
\]
However, by \Cref{prop:rho-f}\textup{(ii)}, we have $\det(\rho_{f',\jmath}(g)) = \chi_\ell(g) = 1$ because $p \neq \ell$ (even if $p \mid N'$), a contradiction.

\paragraph{Proof of~(iv).}
By \Cref{prop:rho-f}\textup{(iv)}--\textup{(v)}, the two-dimensional modules $\{ \rho_{f,\jmath} : f \in \mathcal{S}_2 \}$ are irreducible and pairwise non-isomorphic.
By parts~(i)--(iii), the four-dimensional modules $\{ \rho_{f,\jmath} \otimes \sigma_{D,\chi} : (f,D,\{\chi,\chi^{-1}\}) \in \mathcal{S}_3 \}$ are irreducible and pairwise non-isomorphic.
Since $2 \neq 4$, no representation in the first family can be isomorphic to one in the second.
\end{proof}

\subsection{Sharpness of the Deduplication Conditions}\label{subsec:dedup}

Before assembling the main theorems, we verify that both deduplication rules in \Cref{def:families} for $\Dthree$ (identifying $\{\chi, \chi^{-1}\}$ and requiring $\chi^2 \neq 1$) are necessary, as violating either creates genuine linear relations over $\Fzero$.

\begin{proposition}[Relations Under Inversion and Quadratic Characters]\label{prop:dedup}
Let $f \in S_2^{\new}(\Gamma_0(N))$ and let $D < 0$ be a negative odd fundamental discriminant in which every prime dividing $N$ splits.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every character $\chi$ of $\Cl_K$, we have $L(f, \chi^{-1}, s) = L(f, \chi, s)$ identically, hence $L'(f, \chi^{-1}, 1) = L'(f, \chi, 1)$.
  \item Suppose $\chi^2 = 1$. Then there exist two coprime odd fundamental discriminants $D_1, D_2$ with $D_1 D_2 = D$ such that, setting $\epsilon_j := \chi_{D_j}$ and letting $f_j := f \otimes \epsilon_j$ be the normalized weight-$2$ trivial-character twisted newforms~\cite[Theorem~3.2]{AL78} (cf.~\cite[\S11.1]{BestEtAl21}), we have the identity
  \begin{equation}\label{eq:genus-factor}
    L(f, \chi, s) = L(f_1, s) L(f_2, s).
  \end{equation}
  Consequently, whenever $L'(f, \chi, 1) \neq 0$, exactly one of $f_1, f_2$ lies in $\mathcal{I}_2$ (say $f_1$), the other satisfies $L(f_2, 1) \in \Kpure^\times \subset \Fzero^\times$, and $L'(f, \chi, 1) = L(f_2, 1)\, L'(f_1, 1) \in \Fzero^\times \cdot \Dtwo$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} In~\cite[Chapter~I, (5.2)--(5.4)]{GZ86}, the ideal-counting function $r_{\mathcal{A}}(n)$ satisfies $r_{\mathcal{A}^{-1}}(n) = r_{\mathcal{A}}(n)$ because $\mathfrak{a} \mapsto \overline{\mathfrak{a}}$ is a norm-preserving bijection between integral ideals in the class $\mathcal{A}$ and those in $\mathcal{A}^{-1} = [\overline{\mathcal{A}}]$.
Thus $L_{\mathcal{A}^{-1}}(f,s) = L_{\mathcal{A}}(f,s)$ and $L(f, \chi^{-1}, s) = L(f, \chi, s)$.

\emph{(ii)} Because $\chi^2 = 1$, $\chi$ is a genus character of $K = \Q(\sqrt{D})$: by classical genus theory for the odd squarefree discriminant $D$, $\chi$ corresponds to a factorization $D = D_1 D_2$ into two coprime odd fundamental discriminants (with $D_1 D_2 < 0$, allowing $D_1 = 1, D_2 = D$ when $\chi = 1$) such that $\Ind_{G_K}^{G_{\Q}} \chi \cong \epsilon_1 \oplus \epsilon_2$, where $\epsilon_j = \chi_{D_j}$.
Since $\epsilon_j^2 = 1$ and $\gcd(D_j, N) = 1$, each twisted newform $f_j = f \otimes \epsilon_j$ has weight $2$, trivial nebentypus, exact level $N D_j^2$ (with no conductor drop at any $p \mid D_j$, since $p \nmid N$ and $\cond(\epsilon_{j,p}) = p$), and Fourier coefficients $a_p(f_j) = \epsilon_j(p) a_p(f)$ for all $p \nmid D_j$ and $a_p(f_j) = 0$ for all $p \mid D_j$~\cite[Theorems~3.1--3.2]{AL78}.

Recall from~\cite[Chapter~I, (5.3)--(5.4)]{GZ86} that $L(f, \chi, s) = L^{(N)}(2s-1, \chi_D) \sum_{n \ge 1} a_n(f) r_\chi(n) n^{-s}$, where $r_\chi(n) := \sum_{\Nm(\mathfrak{a}) = n} \chi([\mathfrak{a}])$ and the first factor omits all primes dividing $N$ while $\chi_D(p) = 0$ for $p \mid D$, so $L^{(N)}(2s-1,\chi_D)$ contributes $1$ at every $p \mid ND$.
We compare the Euler factors of both sides of \eqref{eq:genus-factor} at every prime $p$:
\begin{itemize}
  \item For $p \nmid ND$, the isomorphism (for any prime $\ell \neq p$ and embedding $\jmath : k \hookrightarrow \Qlbar$) $\rho_{f,\jmath} \otimes \Ind_{G_K}^{G_{\Q}} \chi \cong (\rho_{f,\jmath} \otimes \epsilon_1) \oplus (\rho_{f,\jmath} \otimes \epsilon_2)$ directly identifies the degree-$4$ Euler factors at $p$.
  \item For $p \mid N$ (hence $p \nmid D$ and $p = \mathfrak{p}\overline{\mathfrak{p}}$ splits in $K$), we have $\epsilon_1(p) = \epsilon_2(p) = \chi([\mathfrak{p}]) \in \{\pm 1\}$ and $a_{p^m}(f) = a_p(f)^m$ with $a_p(f) \in \{0, \pm 1\}$. Because there are $m+1$ integral ideals of norm $p^m$ (each with $\chi$-value $\chi([\mathfrak{p}])^m$), the $p$-factor of $L(f, \chi, s)$ in~\cite[(5.3)--(5.4)]{GZ86} is
  \[
    \sum_{m \ge 0} (m+1)\bigl(a_p(f)\chi([\mathfrak{p}])\bigr)^m p^{-ms} = \bigl(1 - a_p(f)\chi([\mathfrak{p}]) p^{-s}\bigr)^{-2} = L_p(f_1, s) L_p(f_2, s).
  \]
  \item For $p \mid D$, say $p \mid D_1$ and $p \nmid D_2$ (and $p \nmid N$), we have $(p) = \mathfrak{p}^2$ in $\OO_K$, so the unique integral ideal of norm $p^m$ is $\mathfrak{p}^m$. Since the genus character $\chi$ cuts out the unramified extension $K(\sqrt{D_2})/K \subseteq H/K$ (quadratic for $D_2 \neq 1$, trivial for $D_2 = 1$) and $\mathfrak{p}$ has residue degree $1$ over $p$, we have $\chi([\mathfrak{p}]) = \chi_{D_2}(p) = \epsilon_2(p)$. Thus the $p$-factor of $L(f, \chi, s)$ is
  \[
    \sum_{m \ge 0} a_{p^m}(f) \epsilon_2(p)^m p^{-ms} = \bigl(1 - \epsilon_2(p) a_p(f) p^{-s} + p^{1-2s}\bigr)^{-1} = L_p(f_2, s) = L_p(f_1, s) L_p(f_2, s),
  \]
  since $p^2 \mid N D_1^2$ forces $a_p(f_1) = 0$ and $L_p(f_1, s) = 1$.
\end{itemize}
This proves \eqref{eq:genus-factor}.
(Even without checking exact equality at $p \mid ND$, every local factor on either side at $p \mid ND$ is finite, algebraic, and nonzero at $s=1$, since good Satake parameters satisfy $\lvert \alpha_p \rvert = \sqrt{p}$ and bad parameters lie in $\{0, \pm 1\}$.)
Finally, since $L(f, \chi, 1) = 0$ by~\cite[Chapter~I, Proposition~(5.5)]{GZ86}, if $L'(f, \chi, 1) \neq 0$, then by \eqref{eq:genus-factor} exactly one of $L(f_1, s), L(f_2, s)$ has a simple zero at $s=1$ and the other is nonzero at $s=1$.
Since both $f_1, f_2$ are weight-$2$ newforms with trivial character, the nonvanishing critical value lies in $\Kpure^\times \subset \Fzero^\times$ by Shimura's period theorem~\cite{Shi76,Shi77}, proving the final claim.
\end{proof}

\subsection{Proofs of \texorpdfstring{\Cref{thm:main}}{Theorem 1.2}, \texorpdfstring{\Cref{cor:elliptic}}{Corollary 1.3}, and \texorpdfstring{\Cref{thm:goel}}{Theorem 1.4}}\label{subsec:proof-main}

We now assemble the pieces to prove our first three main results.
(In \Cref{thm:main}\textup{(ii)}, the membership $\Dtwo \cup \Dthree \subset \Per$ is established unconditionally in \Cref{sec:volume} below; for \Cref{thm:main}\textup{(ii)} itself, membership in $\Frac(\Per) \subset \FKZ$ already follows immediately from \Cref{prop:projection}, \Cref{prop:rational-heegner}, and \Cref{lem:weil-res}.)

\thmmain*

\begin{proof}[Proof of \Cref{thm:main}]
To establish algebraic independence of an infinite indexed family, it suffices to prove algebraic independence of every finite subfamily.
Fix arbitrary finite subsets $\mathcal{S}_2 \subset \mathcal{I}_2$ and $\mathcal{S}_3 \subset \mathcal{I}_3$.

\emph{(i)} For each $f \in \mathcal{S}_2$, \Cref{prop:rational-heegner} provides an auxiliary negative odd fundamental discriminant $D_f$, a rational point $P_f \in J_0(N_f)(\Q)$, the Rosati self-adjoint idempotent $e_f \in \End^0_{\Q}(J_0(N_f)) \otimes_{\Q} \Ralg$, and a constant $\kappa_f \in \Kpure^\times \subset \Fzero^\times$ such that $Y_f := \langle P_f, e_f P_f \rangle_{\Theta}^\abs > 0$ and $L'(f, 1) = \kappa_f Y_f$.
(Note that the auxiliary fields $\Q(\sqrt{D_f})$ are chosen independently for each $f \in \mathcal{S}_2$ and need not be disjoint from one another or from the discriminants in $\mathcal{S}_3$.)

For each $\alpha = (f, D, \{\chi, \chi^{-1}\}) \in \mathcal{S}_3$, \Cref{lem:weil-res} provides the Weil restriction $T_\alpha = \Res_{H/\Q} J_0(N)_H$ with product polarization $\lambda_{T_\alpha}$, the rational point $P_\alpha \in T_\alpha(\Q)$, the Rosati self-adjoint idempotent $e_\alpha = e_f p_\chi \in \End^0_{\Q}(T_\alpha) \otimes_{\Q} \Ralg$, and the constant $\kappa_\alpha := 8\pi^2(f,f)\, h / (u^2 \lvert D \rvert^{1/2}) \in \Kpure^\times \subset \Fzero^\times$ such that $Y_\alpha := \langle P_\alpha, e_\alpha P_\alpha \rangle_{L_{T_\alpha}}^\abs > 0$ and $L'(f, \chi, 1) = \kappa_\alpha Y_\alpha$.

Choose a prime $\ell$ not dividing any level $N$ or discriminant $D$ occurring in $\mathcal{S}_2$ or $\mathcal{S}_3$, and fix a single embedding $\jmath : k \hookrightarrow \Qlbar$.
For $f \in \mathcal{S}_2$, the projected Tate module is $e_{f,\ell} V_\ell(J_0(N_f))_{\Qlbar} = \rho_{f,\jmath}$.
For $\alpha = (f, D, \{\chi, \chi^{-1}\}) \in \mathcal{S}_3$, \Cref{lem:weil-res}\textup{(iii)} gives $e_{\alpha,\ell} V_\ell(T_\alpha)_{\Qlbar} \cong (\rho_{f,\jmath} \otimes \sigma_{D,\chi})^{\oplus 2}$.
By \Cref{thm:galois-sep}\textup{(iv)}, all these projected Tate modules are semisimple and their irreducible $\Qlbar[G_{\Q}]$-constituents are pairwise disjoint across distinct indices in $\mathcal{S}_2 \sqcup \mathcal{S}_3$.
Applying \Cref{prop:projection}, the projected heights $\{ Y_f : f \in \mathcal{S}_2 \} \cup \{ Y_\alpha : \alpha \in \mathcal{S}_3 \}$ belong to $\Frac(\Per)$ and are algebraically independent over $\Fzero$.
Since scaling each variable by a nonzero element $\kappa_f, \kappa_\alpha \in \Fzero^\times$ preserves algebraic independence over $\Fzero$, the central derivatives $\{ L'(f,1) : f \in \mathcal{S}_2 \} \cup \{ L'(f,\chi,1) : \alpha \in \mathcal{S}_3 \}$ are algebraically independent over $\Fzero$.

\emph{(ii)} Denote the elements of our finite subfamily by $z_1, \dots, z_m$.
By \Cref{prop:cancel} and \Cref{prop:upper} below (neither of which depends on \Cref{thm:main}), applying \Cref{prop:upper} to $\lvert z_j \rvert > 0$ shows $\lvert z_j \rvert \in \Per$, and since $-1 \in \Per$, every $z_j = \pm \lvert z_j \rvert$ belongs to $\Per \subset \Frac(\Per) \subset \FKZ$.
(Note that membership in $\FKZ$ already follows directly from~(i), since $8\pi^2(f,f)$ and $L(f \otimes \chi_D, 1)$ are nonzero elements of $\Per$, so $\kappa_f, \kappa_\alpha \in \Frac(\Per)^\times \subset \FKZ^\times$.)
In particular, every $z_j$ is algebraic over $\FKZ(e^{z_1}, \dots, e^{z_m})$.
Suppose $\sum_{j=1}^m q_j z_j \in \LL$ for rational numbers $q_1, \dots, q_m \in \Q$.
Because $\LL \subset \Fzero$, this gives a linear relation $\sum_{j=1}^m q_j z_j - c = 0$ with $c \in \Fzero$; by part~(i), we must have $q_1 = \cdots = q_m = 0$.
Hence $\dim_{\Q}((\Q z_1 + \cdots + \Q z_m + \LL)/\LL) = m$.
Applying \Cref{thm:rel-schanuel} immediately gives
\[
  \trdeg_{\FKZ} \FKZ\bigl(e^{z_1}, \dots, e^{z_m}\bigr) = m,
\]
proving that $\{ \exp(z) : z \in \Dtwo \cup \Dthree \}$ is algebraically independent over $\FKZ$.
\end{proof}

\corelliptic*

\begin{proof}[Proof of \Cref{cor:elliptic}]
By the modularity theorem~\cite{Wil95,TW95,BCDT01}, to every elliptic curve $E/\Q$ of conductor $N$ there corresponds a normalized newform $f_E \in S_2^{\new}(\Gamma_0(N))$ with rational Fourier coefficients ($K_{f_E} = \Q$) satisfying $L(E, s) = L(f_E, s)$.
By Faltings's isogeny theorem~\cite[Satz~5]{Fal83}, two elliptic curves $E, E'/\Q$ satisfy $f_E = f_{E'}$ if and only if they are $\Q$-isogenous.
Hence choosing one representative $E$ per $\Q$-isogeny class with $\ord_{s=1} L(E,s) = 1$ yields a subset of distinct newforms $f_E \in \mathcal{I}_2$ with $L'(E,1) = L'(f_E, 1) \in \Dtwo$.
The conclusion follows directly from \Cref{thm:main}.
\end{proof}

\thmgoel*

\begin{proof}[Proof of \Cref{thm:goel}]
Write $B := \Kpure \cdot \KMT \subset \C$.
By~\cite[Theorem~1.1]{Goe26NonCrit}, the family $\mathcal{N} = \{ L(g, m) : g \in \mathcal{F},\; m \ge w(g) \}$ is algebraically independent over $B$.
Moreover, by~\cite[Propositions~2.1, 3.1, 4.1, and~4.3]{Goe26NonCrit}, each non-critical value $L(g, m) \in \mathcal{N}$ is a $B^\times$-multiple of a $k$-linear combination of comparison matrix entries of a rational geometric $1$-extension
\[
  0 \longrightarrow V_{[g]}(m) \longrightarrow E_{[g], m} \longrightarrow \Q(0) \longrightarrow 0
\]
over $\Q$, where $V_{[g]}$ is the pure Scholl--Deligne realization of weight $w(g) - 1$ attached to the Galois orbit $[g]$.
Because $V_{[g]}(m)$ is pure of weight $w(g) - 1 - 2m \le -w(g) - 1 < 0$, the mixed Hodge structure $E_{[g], m}$ has precisely two nonzero weight-graded pieces (in weights $0$ and $w(g) - 1 - 2m$), so its comparison matrix entries belong to class~(b) in the definition of $\Fzero$.
Since $B = \Kpure \cdot \KMT \subset \Fzero$ as well (by classes~(a) and~(c)), we obtain the inclusion of fields
\[
  B(\mathcal{N}) \subseteq \Fzero.
\]
By \Cref{thm:main}\textup{(i)}, the family $\Dtwo \cup \Dthree$ is algebraically independent over $\Fzero$, hence a fortiori algebraically independent over $B(\mathcal{N})$.
For any finite subfamilies $\mathcal{N}_0 \subset \mathcal{N}$ and $\mathcal{Z}_0 \subset \Dtwo \cup \Dthree$, the transcendence-degree tower formula gives
\[
  \trdeg_B B(\mathcal{N}_0, \mathcal{Z}_0) = \trdeg_B B(\mathcal{N}_0) + \trdeg_{B(\mathcal{N}_0)} B(\mathcal{N}_0, \mathcal{Z}_0) = \lvert \mathcal{N}_0 \rvert + \lvert \mathcal{Z}_0 \rvert,
\]
proving that $\mathcal{N} \sqcup \Dtwo \sqcup \Dthree$ is jointly algebraically independent over $B = \Kpure \cdot \KMT$.
\end{proof}

\section{Eigenperiods, Denominator Cancellation, and Exact Volume Dimension}\label{sec:volume}

In this section we prove \Cref{thm:vol} (and complete the membership $\Dtwo \cup \Dthree \subset \Per$ asserted in \Cref{thm:main}\textup{(ii)}).
The key challenge is to prevent the dimension of $J_0(N)$ or $T = \Res_{H/\Q} J_0(N)_H$ from inflating the volume dimension: we first refine the proportionality constants in \Cref{prop:rational-heegner} and \Cref{lem:weil-res} using the two eigenperiods $\Omega_{+,f}, \Omega_{-,f}$ (\Cref{subsec:eigenperiods}), next cancel the entire period-matrix denominator in one or two blocks (\Cref{subsec:cancellation}), then realize every real-algebraic polynomial as a compact semialgebraic volume via piecewise Nash arcs and Darboux grid averaging (\Cref{subsec:upper}), and finally match this bound from below via the Deligne cocharacter (\Cref{subsec:lower}).

\subsection{Eigenperiods, Petersson Norms, and Modular-Symbol Factorization}\label{subsec:eigenperiods}

Let $f \in S_2^{\new}(\Gamma_0(N))$ be a normalized newform of weight $2$ and trivial character, with totally real Hecke field $K_f \subset \Ralg$, Jacobian $J = J_0(N)$, differential $\omega_f = 2\pi i f(z)\,dz \in H^0(J_{K_f}, \Omega^1)$, and anemic Hecke idempotent $e_f \in \TT^{(N)}_{\Q} \otimes_{\Q} K_f$.
Because $e_f$ is a $K_f$-linear combination of $\Q$-rational correspondences, it commutes with topological complex conjugation $F_\infty$ on $H_1(J(\C), K_f)$ (induced on the upper half-plane by $z \mapsto -\bar{z}$, which sends $q = e^{2\pi i z} \mapsto \bar{q}$).
Since $a_n(f) \in K_f \subset \R$, we have $F_\infty^* \omega_f = \overline{\omega_f}$.

Over $\C$, the two-dimensional space $e_f H_1(J(\C), \C)$ decomposes into its one-dimensional $(-1,0)$ and $(0,-1)$ Hodge components, which are interchanged by $F_\infty$.
Hence the $+1$ and $-1$ eigenspaces of $F_\infty$ on $e_f H_1(J(\C), K_f)$ are each one-dimensional over $K_f$.
Fix nonzero basis vectors
\[
  a_+ \in e_f H_1(J(\C), K_f)^{F_\infty = +1}, \qquad
  a_- \in e_f H_1(J(\C), K_f)^{F_\infty = -1},
\]
and define the two eigenperiods
\begin{equation}\label{eq:eigenperiods}
  \Omega_{+,f} := \int_{a_+} \omega_f, \qquad
  \Omega_{-,f} := \int_{a_-} \omega_f.
\end{equation}
Each of $\Omega_{+,f}$ and $\Omega_{-,f}$ is well defined up to $K_f^\times$.

\begin{proposition}[Eigenperiod Identities for Petersson Norms and Quadratic Twists]\label{prop:eigenperiods}
Let $f \in S_2^{\new}(\Gamma_0(N))$ and let $a_\pm, \Omega_{\pm,f}$ be as above.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item We have $\Omega_{+,f} \in \R^\times$ and $\Omega_{-,f} \in i\R^\times$.
  \item There exists a nonzero algebraic number $c_0 \in K_f^\times$ such that
  \begin{equation}\label{eq:petersson-omega}
    8\pi^2(f, f) = \frac{2i}{c_0}\,\Omega_{+,f}\,\Omega_{-,f} \in (K_f \cdot i)^\times\, \Omega_{+,f}\,\Omega_{-,f}.
  \end{equation}
  \item Let $D < 0$ be any negative odd fundamental discriminant with $\gcd(D, N) = 1$, and let $\chi_D(n) = \bigl(\frac{D}{n}\bigr)$ with Gauss sum $\tau(\chi_D) := \sum_{a \bmod \lvert D \rvert} \chi_D(a) e^{2\pi i a / \lvert D \rvert} = i\sqrt{\lvert D \rvert}$. Then there exists $\beta \in K_f$ such that
  \begin{equation}\label{eq:twist-omega}
    -\tau(\chi_D)\, L(f \otimes \chi_D, 1) = \beta\,\Omega_{-,f}.
  \end{equation}
  In particular, whenever $L(f \otimes \chi_D, 1) \neq 0$, we have $\beta \in K_f^\times$ and $L(f \otimes \chi_D, 1) = -\frac{\beta}{i\sqrt{\lvert D \rvert}} \Omega_{-,f} \in k^\times \Omega_{-,f} \subset \Kpure^\times$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} Using $F_\infty^* \omega_f = \overline{\omega_f}$, we compute
\[
  \overline{\Omega_{+,f}} = \int_{a_+} \overline{\omega_f} = \int_{F_\infty(a_+)} \omega_f = +\Omega_{+,f}, \qquad
  \overline{\Omega_{-,f}} = \int_{a_-} \overline{\omega_f} = \int_{F_\infty(a_-)} \omega_f = -\Omega_{-,f},
\]
so $\Omega_{+,f} \in \R$ and $\Omega_{-,f} \in i\R$.
Moreover, $e_f H^1(J(\C), \C) = \C \omega_f \oplus \C \overline{\omega_f}$ is dual to $e_f H_1(J(\C), \C) = \C a_+ \oplus \C a_-$.
If $\Omega_{+,f} = 0$, then both $\omega_f$ and $\overline{\omega_f}$ would vanish on the nonzero vector $a_+$, a contradiction; similarly $\Omega_{-,f} \neq 0$.

\emph{(ii)} Since $e_f$ is Rosati self-adjoint, the alternating intersection pairing $\langle \cdot, \cdot \rangle_{\mathrm{int}}$ on the homology $H_1(X_0(N)(\C), K_f)$ restricts to a nondegenerate pairing on $e_f H_1(J(\C), K_f) = K_f a_+ \oplus K_f a_-$, so $\langle a_+, a_- \rangle_{\mathrm{int}} \in K_f^\times$.
Let $a_+^*, a_-^*$ be the dual basis of $e_f H^1(X_0(N)(\C), K_f)$.
By Poincar\'e duality, the pairing $I_0 := \int_{X_0(N)(\C)} a_+^* \cup a_-^*$ lies in $K_f^\times$, so we may set $c_0 := -I_0^{-1} \in K_f^\times$.
Expanding $\omega_f = \Omega_{+,f} a_+^* + \Omega_{-,f} a_-^*$ and $\overline{\omega_f} = \Omega_{+,f} a_+^* - \Omega_{-,f} a_-^*$ yields
\[
  \omega_f \wedge \overline{\omega_f} = -2\,\Omega_{+,f}\,\Omega_{-,f}\,(a_+^* \cup a_-^*).
\]
Integrating $i\,\omega_f \wedge \overline{\omega_f} = 8\pi^2 \lvert f(z) \rvert^2\,dx\,dy$ over $X_0(N)(\C)$ gives \eqref{eq:petersson-omega}.

\emph{(iii)} Set $q := \lvert D \rvert$.
Because $\chi_D$ is a primitive real Dirichlet character of conductor $q$, we have $\sum_{a \bmod q} \chi_D(a) e^{2\pi i n a / q} = \chi_D(n)\tau(\chi_D)$ for every integer $n \ge 1$ (including $\gcd(n,q) > 1$, where both sides vanish).
For $\operatorname{Re}(s) > 3/2$, integrating term by term along the vertical half-lines $z = a/q + iy$ ($y > 0$) gives
\begin{align*}
  \sum_{a \bmod q} \chi_D(a) \int_0^\infty f\!\left(\frac{a}{q} + iy\right) y^{s-1}\,dy
  &= (2\pi)^{-s} \Gamma(s) \sum_{n=1}^\infty a_n(f) \left(\sum_{a \bmod q} \chi_D(a) e^{2\pi i n a / q}\right) n^{-s} \\
  &= (2\pi)^{-s} \Gamma(s) \tau(\chi_D)\, L(f \otimes \chi_D, s).
\end{align*}
Because $f$ is a cusp form, $f(a/q + iy)$ decays exponentially both as $y \to \infty$ (at the cusp $\infty$) and as $y \to 0^+$ (at the cusp $a/q$), so the left-hand side converges absolutely for all $s \in \C$ and defines an entire function of $s$.
Evaluating at $s = 1$ and using $\omega_f = 2\pi i f(a/q + iy)\,d(a/q + iy) = -2\pi f(a/q + iy)\,dy$ gives
\begin{equation}\label{eq:mod-sym-int}
  \sum_{a \bmod q} \chi_D(a) \int_{a/q}^{i\infty} \omega_f = -\tau(\chi_D)\, L(f \otimes \chi_D, 1).
\end{equation}
We claim that the weighted modular symbol $\gamma_D := \sum_{a \bmod q} \chi_D(a)\,\{a/q, i\infty\}$ is already a \emph{closed} $1$-cycle on $X_0(N)(\C)$ lying in the $-1$ eigenspace of $F_\infty$.
Indeed, for every $a$ with $\chi_D(a) \neq 0$, we have $\gcd(a, q) = 1$, and since $\gcd(N, q) = 1$ we obtain $\gcd(q, aN) = 1$.
Hence there exist integers $b, c \in \Z$ with $bq - aNc = 1$, so the matrix $\bigl(\begin{smallmatrix} b & a \\ Nc & q \end{smallmatrix}\bigr) \in \Gamma_0(N)$ maps the cusp $0$ to $a/q$.
Thus all initial endpoints $a/q$ (for $\chi_D(a) \neq 0$) represent the \emph{same} cuspidal point $[0] \in X_0(N)(\C)$, and the boundary of $\gamma_D$ is
\[
  \partial \gamma_D = \left(\sum_{a \bmod q} \chi_D(a)\right)\bigl([\infty] - [0]\bigr) = 0,
\]
since $\chi_D$ is nontrivial.
Moreover, $F_\infty(z) = -\bar{z}$ maps $\{a/q, i\infty\}$ to $\{-a/q, i\infty\}$ (which equals $\{(q-a)/q, i\infty\}$ on $X_0(N)(\C)$ because $z \mapsto z+1$ lies in $\Gamma_0(N)$), so
\[
  F_\infty(\gamma_D) = \sum_{a \bmod q} \chi_D(a)\,\{-a/q, i\infty\} = \chi_D(-1)\,\gamma_D = -\gamma_D,
\]
as $D < 0$ implies $\chi_D(-1) = -1$.
Therefore $[\gamma_D] \in H_1(J(\C), \Q)^{F_\infty = -1}$.
Projecting by $e_f$, the class $(e_f)_*[\gamma_D]$ lies in $e_f H_1(J(\C), K_f)^{F_\infty = -1} = K_f a_-$, so $(e_f)_*[\gamma_D] = \beta a_-$ for some $\beta \in K_f$.
Since $e_f^* \omega_f = \omega_f$, pairing with \eqref{eq:mod-sym-int} yields
\[
  -\tau(\chi_D)\, L(f \otimes \chi_D, 1) = \int_{\gamma_D} e_f^* \omega_f = \int_{(e_f)_*[\gamma_D]} \omega_f = \beta\,\Omega_{-,f}. \qedhere
\]
\end{proof}

Combining \Cref{prop:eigenperiods} with \Cref{prop:rational-heegner}\textup{(ii)} produces a simultaneous cancellation of $\Omega_{-,f}$, $\sqrt{\lvert D \rvert}$, and $i$.

\begin{corollary}[Real-Period Normalization of $L'(f,1)$]\label{cor:omega-plus-cancel}
For every $f \in \mathcal{I}_2$, with $P_f \in J_0(N)(\Q)$ as in \Cref{prop:rational-heegner}, there exists a nonzero algebraic number $\alpha_f \in K_f^\times \subset \Ralg^\times$ such that
\begin{equation}\label{eq:Lf1-omega-plus}
  L'(f, 1) = \alpha_f\,\Omega_{+,f}\,\langle P_f, e_f P_f \rangle_\Theta^\abs.
\end{equation}
\end{corollary}

\begin{proof}
Substituting \eqref{eq:petersson-omega} and \eqref{eq:twist-omega} (with $\tau(\chi_D) = i\sqrt{\lvert D \rvert}$) into \eqref{eq:ordinary-height} gives
\[
  L'(f, 1)
  = \frac{\frac{2i}{c_0} \Omega_{+,f}\Omega_{-,f}}{u^2 \lvert D \rvert^{1/2} \left(-\frac{\beta}{i\sqrt{\lvert D \rvert}} \Omega_{-,f}\right)} \langle P_f, e_f P_f \rangle_\Theta^\abs
  = \frac{2}{u^2 c_0 \beta}\,\Omega_{+,f}\,\langle P_f, e_f P_f \rangle_\Theta^\abs.
\]
Here $\alpha_f := 2 / (u^2 c_0 \beta) \in K_f^\times \subset \Ralg^\times$, as claimed.
\end{proof}

\subsection{Single- and Double-Block Denominator Cancellation}\label{subsec:cancellation}

We say that a complex number is an \emph{algebraic $1$-form integral} if it is either of the form $\int_\gamma \eta$ for a regular closed $1$-form $\eta$ on a smooth algebraic variety $X/k$ integrated along a piecewise smooth path $\gamma$ on $X(\C)$ with endpoints in $X(k)$ (including closed loops), or of the form $\log p = \int_1^p dz/z$ for a prime $p$.
(Notice that $\log p$ is itself a $1$-form integral on $\Gm$ between rational endpoints.)

\begin{proposition}[Eigenblock Denominator Cancellation]\label{prop:cancel}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
  \item For every $f \in \mathcal{I}_2$, the real number $L'(f,1)$ is a finite $k$-linear combination of products of at most $2$ algebraic $1$-form integrals.
  \item For every $f \in S_2^{\new}(\Gamma_0(N))$, every negative odd fundamental discriminant $D$ in which all primes dividing $N$ split, and every character $\chi$ of $\Cl_K$ (allowing $\chi^2 = 1$), the real number $L'(f,\chi,1)$ is a finite $k$-linear combination of products of at most $3$ algebraic $1$-form integrals.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} Let $J = J_0(N)$ of dimension $g$, and let $P_f \in J(\Q)$ be the point of \Cref{prop:rational-heegner}.
Write $e_f = \sum_j c_j u_j$ with $c_j \in K_f \subset \Ralg$ and $u_j \in \End_{\Q}(J)$ (clearing a common rational denominator of $e_f$ into the $c_j$).
Apply \Cref{prop:real-height} on $J/\Q$ with fixed first point $P = P_f$ (hence a single fixed semiabelian extension $G_{P_f}$, invariant $1$-form $\theta_{P_f}$, and row vector $q_{P_f}$) and second points $Q_j := u_j(P_f) \in J(\Q)$.
Fix a single $F_\infty$-invariant relative $1$-chain $\delta$ from $0$ to $P_f$ on $J(\C)$.
Since each $u_j$ is defined over $\Q$, the pushforward $(u_j)_*\delta$ is an $F_\infty$-invariant relative $1$-chain from $0$ to $Q_j$ on $J(\C)$ (a closed $F_\infty$-invariant loop if $Q_j = 0$), and its period column satisfies
\[
  u_{Q_j} = \int_{(u_j)_*\delta} \omega = (u_j)_{\Lie} \cdot u_{P_f},
\]
where $(u_j)_{\Lie}$ denotes the induced linear map on $\Lie(J)$ in the basis dual to $\omega$.
Taking the $K_f$-linear combination of \eqref{eq:real-height} weighted by $c_j$ yields
\begin{equation}\label{eq:proj-real-J}
  -2 \langle P_f, e_f P_f \rangle_\Theta^\abs = M - q_{P_f} \Omega^{-1} u,
\end{equation}
where $M := \sum_j c_j \bigl(m_{P_f, Q_j} + \sum_{p < \infty} \lambda_{P_f, p}(s_{Q_j})\bigr)$ is a $k$-linear combination of algebraic $1$-form integrals and $u := (e_f)_{\Lie} u_{P_f} \in \im\bigl((e_f)_{\Lie} : \Lie(J)_{\C} \to \Lie(J)_{\C}\bigr)$.

We now perform a $K_f$-linear change of basis on both $H^0(J_{K_f}, \Omega^1)$ and $H_1(J(\C), K_f)^{F_\infty = +1}$ adapted to the direct-sum decompositions $e_f(\cdot) \oplus (1 - e_f)(\cdot)$, taking $\omega_f$ as the first basis differential and $a_+$ as the first homology basis vector.
Because $e_f$ acts compatibly on Betti homology and algebraic differentials ($\int_{e_f a} \omega = \int_a e_f^* \omega$), the transformed period matrix $\Omega' = U \Omega V$ ($U, V \in \GL_g(K_f)$) is block-diagonal:
\[
  \Omega' = \begin{pmatrix} \Omega_{+,f} & 0 \\ 0 & \Omega_{\mathrm{rest}} \end{pmatrix}.
\]
Because $u$ lies in the one-dimensional subspace $e_f \Lie(J)_{\C}$, its transformed column vector $u' = U u$ has first entry $u_1' = \int_\delta \omega_f$ and all remaining entries equal to $0$.
Writing $q_1' := \int_{\widetilde{a}_+} \theta_{P_f}$ for the first entry of $q_{P_f}' = q_{P_f} V$, invariance of the contraction under basis change gives $q_{P_f} \Omega^{-1} u = q_1' \Omega_{+,f}^{-1} u_1'$.
Multiplying \eqref{eq:proj-real-J} by $\Omega_{+,f}$ yields
\[
  -2\,\Omega_{+,f}\,\langle P_f, e_f P_f \rangle_\Theta^\abs = \Omega_{+,f}\, M - q_1'\, u_1'.
\]
Every factor $\Omega_{+,f}$, $M$, $q_1'$, and $u_1'$ is a $k$-linear combination of algebraic $1$-form integrals, so by \Cref{cor:omega-plus-cancel}, $L'(f,1)$ is a $k$-linear combination of products of at most $2$ algebraic $1$-form integrals.

\emph{(ii)} Let $T = \Res_{H/\Q} J_H$ with $G = \Gal(H/\Q) = C \rtimes \langle \iota \rangle$ of order $2h$, and let $P \in T(\Q)$ correspond to $c = [x] - [\infty] \in J(H)$ as in \Cref{subsec:weil-res}.
Define the Rosati self-adjoint idempotent $p_\chi \in \Q[G] \otimes_{\Q} \Ralg$ by \eqref{eq:p-chi} when $\chi^2 \neq 1$, and by the single-character idempotent
\[
  p_\chi := \frac{1}{h} \sum_{a \in C} \chi(a)[a] \qquad (\text{when } \chi^2 = 1).
\]
In the latter case $\chi(a) = \chi(a)^{-1} \in \{\pm 1\}$, so $p_\chi$ is still a Rosati self-adjoint idempotent in $\Q[G] \subset \End^0_{\Q}(T)$, and $p_\chi(c) = \frac{1}{h} c_\chi$ gives $\langle P, e_f p_\chi P \rangle_{L_T}^\abs = \frac{2h}{h^2} \langle e_f c_\chi, e_f c_\chi \rangle_\Theta^\abs = \frac{2}{h} \langle e_f c_\chi, e_f c_{\chi^{-1}} \rangle_\Theta^\abs$, whence \eqref{eq:gz-abs} gives
\begin{equation}\label{eq:gz-T-quad}
  L'(f, \chi, 1) = \frac{16\pi^2(f,f)\,h}{u^2 \lvert D \rvert^{1/2}} \langle P, e_f p_\chi P \rangle_{L_T}^\abs \qquad (\chi^2 = 1).
\end{equation}
Thus in both cases ($\chi^2 \neq 1$ and $\chi^2 = 1$), writing $e := e_f p_\chi$ and using \Cref{prop:eigenperiods}\textup{(ii)}, we have
\begin{equation}\label{eq:Lchi-omega-prod}
  L'(f, \chi, 1) \in k^\times\, \Omega_{+,f}\,\Omega_{-,f}\, \langle P, e P \rangle_{L_T}^\abs.
\end{equation}

Applying \Cref{prop:real-height} on $T/\Q$ with fixed first point $P$ and writing $e = \sum_j c_j v_j$ ($c_j \in \Ralg$, $v_j \in \End_{\Q}(T)$) exactly as in part~(i) yields
\begin{equation}\label{eq:proj-real-T}
  -2 \langle P, e P \rangle_{L_T}^\abs = M_T - q_T \Omega_T^{-1} u_T,
\end{equation}
where $M_T$ is a $k$-linear combination of algebraic $1$-form integrals and $u_T = e_{\Lie} u_P \in e_f \Lie(T)_{\C}$ (since $e = e_f p_\chi$ commutes with $e_f$).

We now diagonalize the $e_f$-block of $\Omega_T$ via $k$-linear changes of basis.
Under the splitting \eqref{eq:T-split}, we have $T(\C) = \prod_{\sigma \in G} J(\C)$, and from the Galois action $(\gamma \cdot x)_\sigma = \gamma(x_{\bar{\gamma}^{-1}\sigma})$ evaluated at $\gamma = \iota$ ($\iota^{-1} = \iota$), topological complex conjugation $F_\infty^T$ acts on $T(\C)$ by $(F_\infty^T(x))_\sigma = F_\infty^J(x_{\iota\sigma})$.
Hence on $H_1(T(\C), \Q) \cong H_1(J(\C), \Q) \otimes_{\Q} \Q[G]$ we have
\[
  F_\infty^T = F_\infty^J \otimes L_\iota,
\]
where $L_\iota(\sigma) = \iota\sigma$ is a fixed-point-free involution on $G$.
Consequently, $\Q[G]$ decomposes into the $+1$ and $-1$ eigenspaces of $L_\iota$,
\[
  \Q[G] = W_+ \oplus W_-, \qquad \dim_{\Q} W_+ = \dim_{\Q} W_- = h,
\]
and the $F_\infty^T$-invariant homology decomposes as
\[
  H_1(T(\C), \Q)^{F_\infty^T = +1} = \Bigl(H_1(J(\C), \Q)^{F_\infty^J = +1} \otimes_{\Q} W_+\Bigr) \;\oplus\; \Bigl(H_1(J(\C), \Q)^{F_\infty^J = -1} \otimes_{\Q} W_-\Bigr).
\]
Restricting to the $e_f$-summand (which acts on the first tensor factor and commutes with $F_\infty^J$) yields
\[
  e_f H_1(T(\C), K_f)^{F_\infty^T = +1} = \bigl(K_f a_+ \otimes_{\Q} W_+\bigr) \;\oplus\; \bigl(K_f a_- \otimes_{\Q} W_-\bigr).
\]
On the de Rham side, the splitting \eqref{eq:T-split} directly identifies
\[
  H^0(T_k, \Omega^1) \xrightarrow{\;\sim\;} H^0(J_k, \Omega^1) \otimes_{\Q} \Q[G]^\vee
\]
compatibly with integration: $\int_{\gamma \otimes w} (\omega \otimes \varphi) = (\int_\gamma \omega)\,\varphi(w)$.
Choose $\Q$-bases $\{w_1^+, \dots, w_h^+\}$ of $W_+$ and $\{w_1^-, \dots, w_h^-\}$ of $W_-$, with dual bases $\{(w_r^+)^\vee\}$ of $W_+^\vee$ and $\{(w_r^-)^\vee\}$ of $W_-^\vee$ under $\Q[G]^\vee = W_+^\vee \oplus W_-^\vee$.
Now change basis over $K_f$ on $H_1(T(\C), K_f)^{F_\infty^T = +1}$ and over $k$ on $H^0(T_k, \Omega^1)$ (adapted to $e_f(\cdot) \oplus (1-e_f)(\cdot)$), using the basis
\[
  \{ a_+ \otimes w_r^+ \}_{r=1}^h \;\cup\; \{ a_- \otimes w_r^- \}_{r=1}^h
  \qquad\text{and}\qquad
  \{ \omega_f \otimes (w_r^+)^\vee \}_{r=1}^h \;\cup\; \{ \omega_f \otimes (w_r^-)^\vee \}_{r=1}^h
\]
on the $e_f$-summands.
(Notice that the real-place formula \eqref{eq:proj-real-T} was already established in $\Q$-rational bases; changing to $k$-bases by $(q_T, \Omega_T, u_T) \mapsto (q_T V, U \Omega_T V, U u_T)$ with $U \in \GL_{2gh}(k)$ and $V \in \GL_{2gh}(K_f)$ is purely algebraic and leaves $q_T \Omega_T^{-1} u_T$ unchanged without requiring the new differentials to be defined over $\R$.)
In these adapted bases, the period matrix $\Omega_T'$ is block-diagonal between the $e_f$- and $(1-e_f)$-summands, and its $e_f$-block is
\[
  \begin{pmatrix}
    \Omega_{+,f}\, I_h & 0 \\
    0 & \Omega_{-,f}\, I_h
  \end{pmatrix}.
\]
Because $u_T \in e_f \Lie(T)_{\C}$, all coordinates of $u_T' = U u_T$ outside the $e_f$-block vanish; write $u_+, u_- \in \C^h$ for its $W_+^\vee$- and $W_-^\vee$-blocks, and $q_+, q_- \in \C^{1 \times h}$ for the corresponding blocks of $q_T' = q_T V$.
Then
\[
  q_T \Omega_T^{-1} u_T = \Omega_{+,f}^{-1}\, (q_+ u_+) + \Omega_{-,f}^{-1}\, (q_- u_-).
\]
Multiplying \eqref{eq:proj-real-T} by $\Omega_{+,f}\Omega_{-,f}$ clears all denominators simultaneously:
\begin{equation}\label{eq:double-cancel}
  -2\,\Omega_{+,f}\,\Omega_{-,f}\,\langle P, e P \rangle_{L_T}^\abs
  = \Omega_{+,f}\,\Omega_{-,f}\, M_T - \Omega_{-,f}\,(q_+ u_+) - \Omega_{+,f}\,(q_- u_-).
\end{equation}
Every entry of $q_\pm, u_\pm, M_T$ and both $\Omega_{+,f}, \Omega_{-,f}$ are $k$-linear combinations of algebraic $1$-form integrals.
By \eqref{eq:Lchi-omega-prod} and \eqref{eq:double-cancel}, $L'(f,\chi,1)$ is a finite $k$-linear combination of products of at most $3$ algebraic $1$-form integrals.
\end{proof}

\subsection{Compact Semialgebraic Realization (Upper Bound)}\label{subsec:upper}

We now show unconditionally that any positive real number expressible as a $k$-linear combination of products of at most $d$ algebraic $1$-form integrals is the volume of a compact semialgebraic subset of $\R^{d+1}$ defined over $\Ralg$.
The argument combines piecewise Nash-arc replacement (cf.~\cite[\S7]{Gei26}) with uniform Darboux grid averaging (cf.~\cite[\S5]{HJ26Heights}).

\begin{proposition}[Compact Semialgebraic Volume Upper Bound]\label{prop:upper}
Let $d \ge 0$ be an integer, and let $z \in \R_{>0}$ be a positive real number that can be written as a finite $k$-linear combination of products of at most $d$ algebraic $1$-form integrals.
Then $z \in \Per$, and there exists a compact semialgebraic subset $S \subset \R^{d+1}$ defined over $\Ralg$ with $\vol_{d+1}(S) = z$.
In particular, $\vdeg(z) \le d + 1$.
\end{proposition}

\begin{proof}
When $d = 0$, $z \in \Ralg \cap \R_{>0}$, and the compact interval $S = [0, z] \subset \R^1$ has $\vol_1(S) = z$.
Assume $d \ge 1$.

\paragraph{Step 1: One-variable semialgebraic integrals via piecewise Nash arcs.}
Consider any algebraic $1$-form integral $\int_\gamma \eta$, where $X/k$ is a smooth algebraic variety of complex dimension $n$, $\eta \in H^0(X_k, \Omega^1)$ is a closed regular $1$-form, and $\gamma : [0,1] \to X(\C)$ is a piecewise smooth path with $\gamma(0), \gamma(1) \in X(k)$.
Viewing $X$ via Weil restriction from $k = \Ralg(i)$ to $\Ralg$ as a smooth real algebraic variety of dimension $2n$ defined over $\Ralg$ (whose $\R$-points are $X(\C)$), cover the compact image $\gamma([0,1])$ by finitely many affine Zariski-open charts $U_\alpha \subset X$ defined over $k$, each equipped with an \'etale morphism $z^{(\alpha)} : U_\alpha \to \mathbb{A}^n_k$.
Taking real and imaginary parts gives real-algebraic \'etale coordinates $\varphi_\alpha : U_\alpha(\C) \to \R^{2n}$.
By compactness of $\gamma([0,1])$, we may subdivide $0 = t_0 < t_1 < \cdots < t_N = 1$ and choose small open Euclidean balls $B_r \subset \R^{2n}$ (with $\Ralg$-centers and rational radii, whose closures lie inside $\varphi_{\alpha_r}(U_{\alpha_r}(\C))$) together with open neighborhoods $V_r \subset U_{\alpha_r}(\C)$ such that $\gamma([t_{r-1}, t_r]) \subset V_r$ and $\varphi_{\alpha_r}|_{V_r} : V_r \xrightarrow{\sim} B_r$ is a Nash diffeomorphism with inverse $\psi_r : B_r \xrightarrow{\sim} V_r$ for each $1 \le r \le N$.
Because $\varphi_{\alpha_r}$ is locally injective (\'etale) and maps $V_r$ homeomorphically onto $B_r$, the set $V_r$ is both open and closed in the $\Ralg$-semialgebraic preimage $\varphi_{\alpha_r}^{-1}(B_r)$, hence is a connected component of $\varphi_{\alpha_r}^{-1}(B_r)$ and therefore semialgebraic over $\Ralg$ by~\cite[Theorem~2.4.5]{BCR98}; thus $\psi_r$ is an $\Ralg$-semialgebraic Nash map.

For each $1 \le r \le N - 1$, pick a $k$-rational point $p_r \in X(k)$ inside the connected component of $V_r \cap V_{r+1}$ containing $\gamma(t_r)$ (which is nonempty and open, hence meets the dense set $X(k)$), and choose a piecewise smooth path $\sigma_r$ inside $V_r \cap V_{r+1}$ from $\gamma(t_r)$ to $p_r$.
Set $p_0 := \gamma(0)$ and $p_N := \gamma(1)$, with constant paths $\sigma_0, \sigma_N$ at $p_0, p_N$.
On each ball $B_r$, connect $\varphi_{\alpha_r}(p_{r-1})$ to $\varphi_{\alpha_r}(p_r)$ by the straight line segment $\ell_r : [0,1] \to B_r$, and lift via $\psi_r$ to the Nash arc $\tilde{\gamma}_r := \psi_r \circ \ell_r : [0,1] \to V_r$.
Because $B_r$ is convex (hence contractible), $\tilde{\gamma}_r$ is homotopic relative to its endpoints $\{p_{r-1}, p_r\}$ inside $V_r$ to the concatenated path $\sigma_{r-1}^{-1} * \gamma|_{[t_{r-1}, t_r]} * \sigma_r$.
Concatenating over $r = 1, \dots, N$ cancels every interior pair $\sigma_r * \sigma_r^{-1}$, proving that $\tilde{\gamma}_1 * \cdots * \tilde{\gamma}_N$ is homotopic relative to $\{\gamma(0), \gamma(1)\}$ to $\gamma$ inside $X(\C)$.
Since $\eta$ is closed,
\[
  \int_\gamma \eta = \sum_{r=1}^N \int_{\tilde{\gamma}_r} \eta = \sum_{r=1}^N \int_0^1 \bigl(\phi_{r,1}(t) + i\,\phi_{r,2}(t)\bigr)\,dt,
\]
where each $\phi_{r,1}, \phi_{r,2} : [0,1] \to \R$ is a continuous (hence bounded) semialgebraic function defined over $\Ralg$.
For $\log p$, we directly have $\log p = \int_0^1 \frac{p-1}{1 + (p-1)t}\,dt$.

\paragraph{Step 2: Product, real part, and uniform Darboux grid averaging.}
Any product of $r \le d$ algebraic $1$-form integrals is padded to $d$ variables by multiplying by $\int_0^1 1\,dt$ a total of $d - r$ times.
Expanding the finite $k$-linear combination, separating real and imaginary parts, and taking the real part (since $z \in \R$) expresses $z$ as a single integral
\[
  z = \int_{[0,1]^d} F(x_1, \dots, x_d)\,dx_1 \cdots dx_d,
\]
where $F : [0,1]^d \to \R$ is a bounded semialgebraic function defined over $\Ralg$.
By semialgebraic cell decomposition~\cite[Chapter~2]{BCR98}, the set of discontinuities of $F$ is contained in a semialgebraic subset of $[0,1]^d$ of dimension at most $d - 1$, which has $d$-dimensional Lebesgue measure zero; hence $F$ is Riemann integrable on $[0,1]^d$.

For every integer $m \ge 1$, define the grid-averaged semialgebraic function $F_m : [0,1]^d \to \R$ by
\[
  F_m(u) := m^{-d} \sum_{a \in \{0, 1, \dots, m-1\}^d} F\!\left(\frac{a + u}{m}\right), \qquad u \in [0,1]^d.
\]
By change of variables on the $m^d$ subcubes $\frac{a + [0,1]^d}{m}$, we have $\int_{[0,1]^d} F_m(u)\,du = \int_{[0,1]^d} F(x)\,dx = z$.
Moreover, for every $u \in [0,1]^d$, $F_m(u)$ is a Riemann sum of $F$ on the uniform $m$-grid $\mathcal{P}_m$, hence is bounded below by the lower Darboux sum $L(F, \mathcal{P}_m)$.
Since $F$ is Riemann integrable, $L(F, \mathcal{P}_m) \to z > 0$ as $m \to \infty$.
Choose $m$ sufficiently large that $L(F, \mathcal{P}_m) > 0$; then $F_m(u) > 0$ for every $u \in [0,1]^d$.
Therefore the closed subgraph
\[
  S := \overline{\bigl\{ (u, v) \in [0,1]^d \times \R : 0 \le v \le F_m(u) \bigr\}} \subset \R^{d+1}
\]
is a compact semialgebraic subset of $\R^{d+1}$ defined over $\Ralg$ (taking the closure adds only a boundary of dimension at most $d$, hence of $(d+1)$-dimensional measure zero), and satisfies $\vol_{d+1}(S) = \int_{[0,1]^d} F_m(u)\,du = z$.
In particular, $z \in \Per$ and $\vdeg(z) \le d + 1$.
\end{proof}

\subsection{Deligne Cocharacter Scaling (Lower Bound) and Proof of \texorpdfstring{\Cref{thm:vol}}{Theorem 1.5}}\label{subsec:lower}

We now prove the matching lower bound using \Cref{thm:goel-orbit} and \Cref{prop:vol-slice}.

\begin{proposition}[Deligne Cocharacter Scaling Lower Bound]\label{prop:lower}
Let $(x_1, \dots, x_r)$ be a finite tuple of elements of $\Dtwo$, let $(y_1, \dots, y_s)$ be a finite tuple of nonzero Gross--Zagier derivatives $L'(f_j, \chi_j, 1)$ satisfying the hypotheses of \Cref{thm:vol}\textup{(ii)} (allowing $\chi_j^2 = 1$), and let $P \in \Ralg[X_1, \dots, X_r, Y_1, \dots, Y_s]$ be a polynomial of weighted degree $d := \deg_{(2,3)} P \ge 0$.
Write $P_{\mathrm{top}}$ for the weighted-homogeneous part of $P$ of weighted degree $d$.
If $P_{\mathrm{top}}(x_1, \dots, x_r, y_1, \dots, y_s) \neq 0$ and $P(x_1, \dots, x_r, y_1, \dots, y_s) \neq 0$, then
\[
  \vdeg\bigl(\lvert P(x_1, \dots, x_r, y_1, \dots, y_s) \rvert\bigr) \ge d + 1.
\]
\end{proposition}

\begin{proof}
Suppose $\lvert P(x_1,\dots,x_r, y_1,\dots,y_s) \rvert = \vol_m(S)$ for some integer $m \ge 1$ and some finite-volume semialgebraic set $S \subset \R^m$ defined over $\Ralg$.
By \Cref{prop:vol-slice}, there exist finitely many smooth quasi-projective varieties $U_\nu/k$ of dimension $\dim U_\nu \le m - 1$ with empty or simple normal crossings divisors $D_\nu \subset U_\nu$ over $k$ such that $\vol_m(S)$ is a $k$-linear combination of period pairings $\langle \gamma, c^{-1}(\eta) \rangle$ (entries of $c^{-1}$) of $H^{j_\nu}(U_\nu, D_\nu; \Q)$.

Form a single finite disjoint-union algebraic pair $(X, Y)$ over $k$ combining:
\begin{itemize}
  \item all pairs $(U_\nu, D_\nu)$ realizing $\vol_m(S)$;
  \item for each $x_i = L'(f_i, 1)$, the Jacobian $J_i = J_0(N_i)$, the semiabelian extension $G_{P_{f_i}}$ and pointed pairs $(J_i, \{0, Q_{i,a}\})$, $(G_{P_{f_i}}, \{1, s_{i,a}\})$, and Kummer pairs $(\Gm, \{1, p\})$ realizing $\Omega_{+,f_i}$ and $\langle P_{f_i}, e_{f_i} P_{f_i} \rangle_\Theta^\abs$ via \Cref{prop:real-height} and \Cref{cor:omega-plus-cancel};
  \item for each $y_j = L'(f_j, \chi_j, 1)$, the Weil restriction $T_j = \Res_{H_j/\Q} J_0(N_j)_{H_j}$, its corresponding semiabelian extension, pointed pairs, and Kummer pairs realizing $\Omega_{+,f_j}$, $\Omega_{-,f_j}$, and $\langle P_j, e_j P_j \rangle_{L_{T_j}}^\abs$ via \Cref{prop:real-height} and \eqref{eq:Lchi-omega-prod}.
\end{itemize}
Let $M := \MT(H^*(X, Y; \Q) \oplus \Q(1))$ be the joint Mumford--Tate group, and let $c$ be the Betti-to-de Rham comparison isomorphism of $H^*(X, Y; \Q) \oplus \Q(1)$.

For any mixed Hodge structure $V$ in the Tannakian category generated by $H^*(X,Y;\Q) \oplus \Q(1)$, let $V_{\C} = \bigoplus_{p,q \in \Z} I^{p,q}(V)$ denote Deligne's canonical bigrading~\cite[Lemma-Definition~3.4]{PS08}.
Because the Deligne splitting is strictly compatible with morphisms, tensor products, duals, and subquotients in $\MHS$, for every $t \in \C^\times$ the family of automorphisms $g(t)$ acting on $I^{p,q}(V)$ as multiplication by $t^{-p}$ defines a tensor automorphism of the Betti fiber functor over $\C$, hence an algebraic cocharacter
\[
  g : \Gm(\C) \longrightarrow M(\C).
\]
Replacing $c$ by $c \cdot g(t)$ replaces $c^{-1}$ by $g(t)^{-1} c^{-1}$, so any comparison pairing $\int_\gamma \eta = \langle \gamma, c^{-1}(\eta) \rangle$ (with $\gamma \in H_{j,B}$ and $\eta \in H^j_{\dR}$) becomes $\langle \gamma, g(t)^{-1} c^{-1}(\eta) \rangle$: on each $I^{p,q}$ piece of \emph{cohomology} $H^j$, $g(t)^{-1}$ acts as multiplication by $t^{+p}$ (equivalently, the contragredient action on \emph{homology} $H_j$ scales $I^{p', q'}$ by $t^{-p'} = t^{+p}$).

We now compute the $t$-dependence on both sides of the equality $\pm P(x, y) = \vol_m(S)$ along the orbit $c \cdot g(t)$:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Volume side.} For each smooth quasi-projective pair $(U_\nu, D_\nu)$ with $\dim U_\nu \le m - 1$, by Deligne's mixed Hodge theory~\cite{Del74}, the logarithmic de Rham complex on a smooth compactification of $U_\nu$ (and of every smooth stratum of the SNC divisor $D_\nu$) is concentrated in degrees $[0, \dim U_\nu] \subseteq [0, m-1]$. By the Mayer--Vietoris spectral sequence for $D_\nu$, the relative cohomology long exact sequence, and strictness of morphisms in $\MHS$, every nonzero $I^{p,q}$ piece of $H^{j_\nu}(U_\nu, D_\nu)$ satisfies $0 \le p \le m - 1$. Therefore, under $c \mapsto c \cdot g(t)$, every period pairing $\langle \gamma, c^{-1}(\eta) \rangle$ of $H^{j_\nu}(U_\nu, D_\nu)$ scales as a polynomial in $t$ of degree at most $m - 1$. Consequently, the expression representing $\vol_m(S)$ transforms into a polynomial $Q(t) \in \C[t]$ with $\deg Q \le m - 1$.
  \item \emph{Modular-derivative side.} Consider any abelian variety $A/\Q$ and rational points $R, S' \in A(\Q)$ occurring in our finite system (with lift $s_{S'} \in G_R(\Q)$). Because the invariant $1$-form $\theta_R$ on $G_R$ restricts to $dz/z$ on $\Gm$, it has at most logarithmic poles along the zero and infinity sections of the $\mathbb{P}^1$-bundle compactification $\overline{G_R}$, so $[\theta_R] \in F^1 H^1_{\dR}(G_R)$ (and $(\theta_R, 0) \in F^1 H^1_{\dR}(G_R, \{1, s_{S'}\})$). Thus every differential form appearing in $\Omega_{\pm, f}$, $\Omega$, $u_{S'}$, $q_R$, $m_{R,S'}$, and $\log p = \int_1^p dz/z$ lies in the $F^1$-step of the Hodge filtration on a cohomology group $H^1$ whose only Hodge indices $(p,q)$ satisfy $p \in \{0, 1\}$ (specifically: $(1,0), (0,1)$ on $H^1(A)$; $(1,1), (1,0), (0,1)$ on $H^1(G_R)$; $(0,0), (1,0), (0,1)$ on $H^1(A, \{0,S'\})$ (or $(1,0),(0,1)$ when $S'=0$); $(0,0), (1,0), (0,1), (1,1)$ on $H^1(G_R, \{1,s_{S'}\})$ (or $(1,1),(1,0),(0,1)$ when $s_{S'}=1$); and $(0,0), (1,1)$ on $H^1(\Gm, \{1,p\})$).
  Because $F^1 H^1_{\C} = \bigoplus_{p \ge 1} I^{p,q}$, the image $c^{-1}(\eta)$ of every such $1$-form lies entirely in the $p = 1$ summand $\bigoplus_q I^{1,q}$.
  Hence $g(t)^{-1}$ multiplies every such $1$-form integral by the \emph{exact} factor $t^1 = t$:
  \begin{align*}
    \Omega_{\pm, f}(t) &= t\,\Omega_{\pm, f}, &
    \Omega(t) &= t\,\Omega, &
    q_R(t) &= t\,q_R, \\
    u_{S'}(t) &= t\,u_{S'}, &
    m_{R,S'}(t) &= t\,m_{R,S'}, &
    (\log p)(t) &= t\,\log p.
  \end{align*}
  Substituting into \eqref{eq:real-height} gives
  \[
    -2\langle R, S' \rangle_L(t) = t\,m_{R,S'} + t\sum_{p<\infty} \lambda_{R,p}(s_{S'}) - (t q_R)(t\Omega)^{-1}(t u_{S'}) = t \cdot \bigl(-2\langle R, S' \rangle_L\bigr),
  \]
  so every canonical height scales by $t$.
  By \eqref{eq:Lf1-omega-plus} and \eqref{eq:Lchi-omega-prod}, it follows immediately that
  \[
    x_i(t) = t^2 x_i \quad (1 \le i \le r), \qquad
    y_j(t) = t^3 y_j \quad (1 \le j \le s).
  \]
\end{enumerate}

Clearing the finitely many nonzero denominators in the rational expression $\pm P(x, y) - \vol_m(S) = 0$ (namely powers of $\det \Omega$ for each abelian variety involved, which transform as $t^g \det \Omega \neq 0$ for all $t \in \C^\times$) produces a polynomial identity over $k$ in the entries of $c$ and $c^{-1}$ (equivalently in $c$ and $(\det c)^{-1}$).
By \Cref{thm:goel-orbit}, this polynomial identity persists on the entire orbit $c \cdot M(\C)$, and in particular at $c \cdot g(t)$ for every $t \in \C^\times$.
Dividing back by the nonzero transformed denominators yields the identity of functions of $t \in \C^\times$,
\[
  \pm P\bigl(t^2 x_1, \dots, t^2 x_r,\; t^3 y_1, \dots, t^3 y_s\bigr) = Q(t).
\]
The coefficient of $t^d$ on the left-hand side is $\pm P_{\mathrm{top}}(x_1, \dots, x_r, y_1, \dots, y_s)$, which is nonzero by hypothesis.
Therefore the left-hand side is a polynomial in $t$ of exact degree $d$.
Comparing degrees with $Q(t)$ forces $d \le \deg Q \le m - 1$, hence $m \ge d + 1$.
\end{proof}

\thmvol*

\begin{proof}[Proof of \Cref{thm:vol}]
Let $(x_1,\dots,x_r)$ be distinct elements of $\Dtwo$, $(y_1,\dots,y_s)$ distinct elements of $\Dthree$, and $P \in \Ralg[X_1,\dots,X_r, Y_1,\dots,Y_s]$ a nonzero polynomial of weighted degree $d := \deg_{(2,3)} P \ge 0$.
Because $P$ and its top weighted-homogeneous part $P_{\mathrm{top}}$ are nonzero polynomials over $\Ralg \subset \Fzero$, \Cref{thm:main}\textup{(i)} guarantees that both $P(x_1,\dots,x_r,y_1,\dots,y_s) \neq 0$ and $P_{\mathrm{top}}(x_1,\dots,x_r,y_1,\dots,y_s) \neq 0$.

By \Cref{prop:cancel}, each $x_i$ is a $k$-linear combination of products of at most $2$ algebraic $1$-form integrals, and each $y_j$ is a $k$-linear combination of products of at most $3$ algebraic $1$-form integrals.
Expanding $\pm P(x_1,\dots,x_r,y_1,\dots,y_s)$ (choosing the sign so the value is positive) therefore expresses $\lvert P(x_1,\dots,x_r,y_1,\dots,y_s) \rvert$ as a finite $k$-linear combination of products of at most $d$ algebraic $1$-form integrals.
By \Cref{prop:upper}, $\lvert P(x_1,\dots,x_r,y_1,\dots,y_s) \rvert \in \Per$ is realized as the volume of a compact semialgebraic subset of $\R^{d+1}$ defined over $\Ralg$, so (since $-1 \in \Per$) we have $P(x_1,\dots,x_r,y_1,\dots,y_s) \in \Per$ and $\vdeg(\lvert P(x_1,\dots,x_r,y_1,\dots,y_s) \rvert) \le d + 1$.
Conversely, \Cref{prop:lower} gives $\vdeg(\lvert P(x_1,\dots,x_r,y_1,\dots,y_s) \rvert) \ge d + 1$, proving equality.

For~(i), take $P(X_1) = X_1$ ($d = 2$); for~(ii), even when $\chi^2 = 1$, take $P(Y_1) = Y_1$ ($d = 3$), since both \Cref{prop:cancel}\textup{(ii)} and \Cref{prop:lower} apply directly to any single nonzero Gross--Zagier derivative $L'(f,\chi,1)$ regardless of whether $\chi^2 = 1$ (and require only $L'(f,\chi,1) \neq 0$, not joint independence).
\end{proof}

\begin{remark}[Volume-dimension jump for quadratic characters]\label{rem:quad-jump}
\Cref{thm:vol}\textup{(ii)} explains structurally why multiplying an ordinary central derivative $L'(f,1)$ (volume degree $3$) by the nonvanishing critical value $L(f \otimes \chi_D, 1) \in k^\times \Omega_{-,f}$ (volume degree $2$) to form $L'(f, 1_{\Cl}, 1) = L'(f,1) L(f \otimes \chi_D, 1)$ increases the exact semialgebraic volume dimension by $1$, from $3$ to $4$: the $g(t)$-weight adds $2 + 1 = 3$, while \Cref{prop:cancel}\textup{(ii)} supplies a compact $4$-dimensional realization.
\end{remark}

\section{Normalized Central Derivatives, Petersson Norms, and Powers of \texorpdfstring{$\pi$}{pi}}\label{sec:normalized}

In this section we prove \Cref{thm:norm} by interfacing our projected Heegner height formulas with the period-ring and minimal $\pi$-power classification of canonical heights (\Cref{thm:pi-companion}) from our companion paper~\cite{HJ26Heights}, and we illustrate our main theorems on explicit non-CM and CM curves.

\subsection{Hodge Support of Projected Heegner Heights and Proof of \texorpdfstring{\Cref{thm:norm}}{Theorem 1.6}}\label{subsec:hodge-support}

Let $f \in S_2^{\new}(\Gamma_0(N))$ be a normalized newform of weight $2$ and trivial character, and let $A_f$ be the $\Q$-simple modular abelian variety of dimension $d_f := [K_f : \Q]$ attached to the Galois orbit $[f]$ as a quotient (equivalently, up to $\Q$-isogeny, a direct factor) of $J_0(N)$~\cite{Shi71} (cf.~\cite[\S14.1--14.3]{RS11}).
Recall that $f$ is said to have \emph{complex multiplication} (CM) if there exists an imaginary quadratic field $F$ with quadratic character $\chi_F$ such that $f \otimes \chi_F = f$ (equivalently, $a_p(f) = 0$ for all primes $p \nmid N$ inert in $F$).

We need two structural lemmas connecting our projected Heegner heights to $A_f$ and its CM property.

\begin{lemma}[Hodge Support of Projected Heegner Heights]\label{lem:hodge-support}
Let $T/\Q$ be either $J_0(N)$ with $e := e_f$ and $P := P_f \in J_0(N)(\Q)$ (for $f \in \mathcal{I}_2$, setting $H := \Q$), or $T = \Res_{H/\Q} J_0(N)_H$ with $e := e_f p_\chi$ and $P \in T(\Q)$ corresponding to the Heegner divisor $[x] - [\infty] \in J_0(N)(H)$ (for any $(f, D, \chi)$ with $L'(f,\chi,1) \neq 0$, allowing $\chi^2 = 1$).
Let $\lambda_T$ be the canonical (product) principal polarization on $T$, let $B := (\overline{\Z P}^{\Zar})^\circ \subseteq T$ with inclusion $j : B \hookrightarrow T$, let $\lambda_B := j^\vee \lambda_T j$, and set
\[
  \varphi_e := \lambda_B^{-1} j^\vee \lambda_T e j \in \End^0_{\Q}(B) \otimes_{\Q} \Ralg.
\]
Let $V := H_1(B(\C), \Q)$, $V_{\C} = W \oplus \overline{W}$, and $\mathfrak{n} := \Lie(\MT(V))_{\C} \cap \Hom(\overline{W}, W)$ as in \Cref{thm:pi-companion}.
Then
\[
  \varphi_e E = 0 \text{ for all } E \in \mathfrak{n} \quad\Longleftrightarrow\quad A_f \text{ is of CM type.}
\]
\end{lemma}

\begin{proof}
Because $Y := \langle P, e P \rangle_{L_T}^\abs > 0$, Step~1 of \Cref{prop:projection} shows that $\varphi_e \neq 0$.
Choose $M \ge 1$ so that $b := M P \in B(\Q)$ generates a Zariski-dense subgroup of $B$, and let $L_1, \dots, L_s \in \Pic^{\sym}(B)_{\Q}$ be symmetric rational line bundle classes forming a $\Q$-basis of $\NS(B)_{\Q}$, with $f_i := \lambda_B^{-1} \phi_{L_i} \in \End^0_{\Q}(B)$ spanning the Rosati-symmetric subspace of $\End^0_{\Q}(B)$.
Because $e^\dagger = e$, the endomorphism $\varphi_e$ is Rosati-symmetric with respect to $\lambda_B$, so $\varphi_e = \sum_{i=1}^s c_i f_i = f_c$ for a unique nonzero vector $c \in \Ralg^s$.

\paragraph{Step 1: Reduction to a nonzero $\Q$-abelian subvariety $B_0 \subseteq B$.}
Because every $\sigma(\varphi_e)$ ($\sigma \in \Gal(k/\Q)$) lies in $\End^0_{\Q}(B) \otimes_{\Q} k$, it commutes with $\MT(V)_{\C}$ and hence with every $E \in \mathfrak{n}$.
Applying \Cref{thm:pi-companion}\textup{(ii)} to $(B, \lambda_B, b, L_1, \dots, L_s)$, the subspace $\mathscr{L} = \{v \in k^s : f_v E = 0 \text{ for all } E \in \mathfrak{n}\}$ is $\Gal(k/\Q)$-stable.
Hence $\varphi_e E = 0$ for all $E \in \mathfrak{n}$ holds if and only if $\sigma(\varphi_e) E = E\,\sigma(\varphi_e) = 0$ for all $\sigma \in \Gal(k/\Q)$ and $E \in \mathfrak{n}$, which is equivalent to $E|_{V_{0,\C}} = 0$ for all $E \in \mathfrak{n}$, where $V_0 \subseteq V$ is the $\Q$-subspace determined by
\[
  V_0 \otimes_{\Q} k = \sum_{\sigma \in \Gal(k/\Q)} \im\bigl(\sigma(\varphi_e) : V_k \to V_k\bigr).
\]
To realize $V_0$ as the homology of a $\Q$-abelian subvariety $B_0 \subseteq B$, expand $\varphi_e = \sum_{r=1}^t a_r h_r$ with $\Q$-linearly independent scalars $a_1, \dots, a_t \in \Ralg$ and endomorphisms $h_1, \dots, h_t \in \End^0_{\Q}(B)$.
By linear independence of $a_1, \dots, a_t$ over $\Q$, the vectors $\{(\sigma(a_1), \dots, \sigma(a_t)) : \sigma \in \Gal(k/\Q)\}$ span $k^t$, so $V_0 \otimes_{\Q} k = \sum_{r=1}^t \im(h_r)_k$ and therefore $V_0 = \sum_{r=1}^t h_r(V)$.
Choosing an integer $N_0 \ge 1$ such that $N_0 h_r \in \End_{\Q}(B)$ for every $r$, the sum $B_0 := \sum_{r=1}^t (N_0 h_r)(B) \subseteq B$ is a nonzero $\Q$-abelian subvariety satisfying $H_1(B_0(\C), \Q) = V_0$.

Since the image of $\MT(V)$ in $\GL(V_0)$ equals $\MT(V_0)$, the condition $E|_{V_{0,\C}} = 0$ for all $E \in \mathfrak{n}$ holds if and only if $\Lie(\MT(V_0))_{\C}$ has trivial $(-1,1)$-part (and hence, by complex conjugation, trivial $(1,-1)$-part as well).
Because a connected reductive $\Q$-group whose complex Lie algebra is purely of Hodge type $(0,0)$ centralizes the Hodge cocharacter and is therefore a torus (by minimality of the Mumford--Tate group), we conclude that
\[
  \varphi_e E = 0 \text{ for all } E \in \mathfrak{n} \quad\Longleftrightarrow\quad B_0 \text{ is of CM type.}
\]

\paragraph{Step 2: Equivalence of CM type for $B_0$ and $A_f$.}
Set $T_f := A_f$ when $T = J_0(N)$ ($H = \Q$) and $T_f := \Res_{H/\Q}((A_f)_H)$ when $T = \Res_{H/\Q} J_0(N)_H$.
Applying $\Res_{H/\Q}$ to a $\Q$-isogeny decomposition $J_0(N) \sim_{\Q} A_f \times J_{\mathrm{rest}}$ produces a $\Q$-isogeny $T \sim_{\Q} T_f \times T_{\mathrm{rest}}$ together with a $\Q$-homomorphism $\pi_f : T \to T_f$ vanishing on $T_{\mathrm{rest}}$ and acting by a positive integer on $T_f$.
Every Galois conjugate $\sigma(e)$ ($\sigma \in \Gal(k/\Q)$) is given by $e_{f^\sigma}$ (or $e_{f^\sigma} p_{\chi^\sigma}$), which vanishes on $H_1(T_{\mathrm{rest}}(\C), \C)$ and factors through $T_f$.

Let $\psi_T$ and $\psi_B$ be the alternating polarization pairings on $H_1(T(\C), \Q)$ and $V$ induced by $\lambda_T$ and $\lambda_B$, and let $K_0 := \ker((\pi_f \circ j)_* : V \to H_1(T_f(\C), \Q))$.
For every $v \in K_0$ and $\sigma \in \Gal(k/\Q)$, we have $j_* v \in H_1(T_{\mathrm{rest}}(\C), \Q)$, hence $\sigma(e) j_* v = 0$, so
\[
  \psi_B(\sigma(\varphi_e) v, w) = \psi_T(\sigma(e) j_* v, j_* w) = 0 \qquad \text{for all } w \in V_{\C},
\]
forcing $\sigma(\varphi_e) v = 0$.
Because $\sigma(\varphi_e)$ is $\psi_B$-self-adjoint, we have $\psi_B(\sigma(\varphi_e) w, v) = \psi_B(w, \sigma(\varphi_e) v) = 0$ for all $w \in V_{\C}$, so $K_0$ is $\psi_B$-orthogonal to $\sum_\sigma \im(\sigma(\varphi_e)) = V_{0,\C}$.
Since $\psi_B|_{V_0}$ is a polarization (hence nondegenerate), $V_0 \cap K_0 = 0$.
Thus the $\Q$-homomorphism $\pi_f|_{B_0} : B_0 \to T_f$ has finite kernel and is nonzero (as $B_0 \neq 0$).

We now check both implications:
\begin{itemize}
  \item If $A_f$ is of CM type, then $(T_f)_{\C} \cong (A_f)_{\C}^m$ (with $m = 1$ or $m = \lvert G \rvert$) is of CM type; since $\pi_f|_{B_0}$ identifies $B_{0,\C}$ up to isogeny with an abelian subvariety of $(T_f)_{\C}$, $B_0$ is also of CM type.
  \item Conversely, suppose $B_0$ is of CM type. By the adjunction property of Weil restriction (which is the identity when $H = \Q$),
  \[
    0 \neq \Hom^0_{\Q}(B_0, T_f) = \Hom^0_{\Q}\bigl(B_0, \Res_{H/\Q}((A_f)_H)\bigr) \cong \Hom^0_H\bigl((B_0)_H, (A_f)_H\bigr),
  \]
  yielding a nonzero $H$-homomorphism $\varphi : (B_0)_H \to (A_f)_H$.
  Its image $C_0 := \varphi((B_0)_H) \subseteq (A_f)_H$ is a nonzero abelian subvariety defined over $H$ and is of CM type (being a quotient of the CM-type variety $(B_0)_H$).
  For every $\sigma \in \Gal(H/\Q)$, the conjugate $\sigma(C_0) \subseteq (A_f)_H$ satisfies $\End^0_k(\sigma(C_0)) \cong \End^0_k(C_0)$, hence is also of CM type.
  The sum $\sum_{\sigma \in \Gal(H/\Q)} \sigma(C_0) \subseteq (A_f)_H$ is a nonzero $\Gal(H/\Q)$-stable abelian subvariety, so it descends to a nonzero $\Q$-abelian subvariety of $A_f$.
  Because $A_f$ is $\Q$-simple, we must have $\sum_{\sigma \in \Gal(H/\Q)} \sigma(C_0) = A_f$.
  Therefore $A_f$ is a quotient of the CM-type product $\prod_{\sigma \in \Gal(H/\Q)} \sigma(C_0)$, so $A_f$ is of CM type. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[CM Criterion for $A_f$]\label{lem:Af-CM}
For any normalized newform $f \in S_2^{\new}(\Gamma_0(N))$, the modular abelian variety $A_f$ is of CM type if and only if $f$ has complex multiplication.
\end{lemma}

\begin{proof}
Fix a prime $\ell$ and an embedding $\jmath : k \hookrightarrow \Qlbar$, so that $V_\ell(A_f)_{\Qlbar} \cong \bigoplus_{\sigma : K_f \hookrightarrow k} \rho_{f^\sigma, \jmath}$.
Write $d_f := \dim A_f = [K_f : \Q]$.

\paragraph{Sufficiency.}
Suppose $f$ has CM by an imaginary quadratic field $F$, so $f \otimes \chi_F = f$.
Then for every $\sigma : K_f \hookrightarrow k$, comparing Frobenius traces gives $a_p(f^\sigma) = \chi_F(p) a_p(f^\sigma)$ for all $p \nmid N\ell$, hence $\rho_{f^\sigma, \jmath} \otimes \chi_F \cong \rho_{f^\sigma, \jmath}$.
By Frobenius reciprocity and the irreducibility of $\rho_{f^\sigma, \jmath}$ (\Cref{prop:rho-f}\textup{(iv)}),
\begin{align*}
  \dim_{\Qlbar} \End_{\Qlbar[G_F]}(\rho_{f^\sigma, \jmath})
  &= \dim_{\Qlbar} \Hom_{\Qlbar[G_{\Q}]}\bigl(\rho_{f^\sigma, \jmath},\; \rho_{f^\sigma, \jmath} \otimes \Ind_{G_F}^{G_{\Q}}(\Qlbar)\bigr) \\
  &= \dim_{\Qlbar} \Hom_{\Qlbar[G_{\Q}]}\bigl(\rho_{f^\sigma, \jmath},\; \rho_{f^\sigma, \jmath} \oplus (\rho_{f^\sigma, \jmath} \otimes \chi_F)\bigr) = 2.
\end{align*}
Since $\rho_{f^\sigma, \jmath}|_{G_F}$ is semisimple (Clifford's theorem), its two-dimensional endomorphism algebra over $\Qlbar$ is isomorphic to $\Qlbar \times \Qlbar$.
Consider the centralizer $E := Z_{\End^0_F(A_f)}(K_f) \subset \End^0_F(A_f)$.
By Faltings's endomorphism theorem~\cite[Satz~4]{Fal83} applied over $F$,
\begin{equation}\label{eq:centralizer-E}
  E \otimes_{\Q} \Qlbar \cong \prod_{\sigma : K_f \hookrightarrow k} \End_{\Qlbar[G_F]}(\rho_{f^\sigma, \jmath}) \cong \prod_{\sigma : K_f \hookrightarrow k} (\Qlbar \times \Qlbar).
\end{equation}
Thus $E \subseteq \End^0_F(A_f)$ is a commutative semisimple $\Q$-algebra of dimension $2 d_f = 2\dim A_f$, so $A_f$ is of CM type.

\paragraph{Necessity.}
Conversely, suppose $A_f$ is of CM type.
Then $\End^0_k(A_f)$ contains a commutative semisimple $\Q$-subalgebra $L$ of dimension $2 d_f$; choose a finite Galois extension $L_0/\Q$ over which all elements of $L$ are defined, so $L \subseteq \End^0_{L_0}(A_f)$.
Over $\Qlbar$, $L \otimes_{\Q} \Qlbar \cong \Qlbar^{2 d_f}$ acts faithfully on the $2 d_f$-dimensional space $V_\ell(A_f)_{\Qlbar}$, so every coordinate idempotent acts with multiplicity $1$, and the centralizer $\End_{L \otimes \Qlbar}(V_\ell(A_f)_{\Qlbar})$ equals $L \otimes_{\Q} \Qlbar$ (which is commutative).
Because the Galois action of $G_{L_0}$ commutes with $\End^0_{L_0}(A_f) \supseteq L$, the image of $G_{L_0}$ on $V_\ell(A_f)_{\Qlbar}$---and hence on $\rho_{f,\jmath}$---is abelian.

By Clifford's theorem, $\rho_{f,\jmath}|_{G_{L_0}}$ is semisimple and abelian, so $\rho_{f,\jmath}|_{G_{L_0}} \cong \psi_1 \oplus \psi_2$ for two characters $\psi_1, \psi_2 : G_{L_0} \to \Qlbar^\times$.
These two characters are distinct: if $\psi_1 = \psi_2$, then $\det(\rho_{f,\jmath}|_{G_{L_0}}) = \chi_\ell|_{G_{L_0}} = \psi_1^2$, so for every prime $p \nmid N\ell$ splitting completely in $L_0$, $\rho_{f,\jmath}(\Frob_p) = \pm \sqrt{p}\, I_2$, giving $a_p(f) = \pm 2\sqrt{p} \in K_f$.
However, by the Chebotarev density theorem infinitely many primes $p \nmid N\ell$ split completely in $L_0$, whereas the finite extension $K_f/\Q$ contains $\sqrt{p}$ for only finitely many primes $p$, a contradiction.

Because $\psi_1 \neq \psi_2$, the group $G_{\Q}$ permutes the two distinct one-dimensional eigenspaces of $G_{L_0}$ in $\rho_{f,\jmath}$.
Since $\rho_{f,\jmath}$ is irreducible over $G_{\Q}$, the stabilizer of the $\psi_1$-line is an index-$2$ subgroup $G_F \subset G_{\Q}$ cutting out a quadratic field $F/\Q$, so $\rho_{f,\jmath} \cong \Ind_{G_F}^{G_{\Q}} \psi$ for a character $\psi$ of $G_F$, and hence $\rho_{f,\jmath} \otimes \chi_F \cong \rho_{f,\jmath}$.

It remains to show that $F$ is imaginary quadratic.
Suppose for contradiction that $F \subset \R$ is real quadratic.
Comparing Frobenius traces in $\rho_{f,\jmath} \otimes \chi_F \cong \rho_{f,\jmath}$ gives $a_p(f) = \chi_F(p) a_p(f)$ for all $p \nmid N\ell$, hence $a_p(f^\sigma) = \chi_F(p) a_p(f^\sigma)$ and $\rho_{f^\sigma,\jmath} \otimes \chi_F \cong \rho_{f^\sigma,\jmath}$ for every $\sigma : K_f \hookrightarrow k$.
By the exact same Frobenius-reciprocity and Faltings calculation as in \eqref{eq:centralizer-E}, the centralizer $E := Z_{\End^0_F(A_f)}(K_f) \subseteq \End^0_F(A_f)$ is a commutative semisimple $\Q$-algebra of dimension $2 d_f$.
Because $F \subset \R$, we have $E \subseteq \End^0_{\R}(A_f)$, so every element of $E$ commutes with both the complex structure $J$ and topological complex conjugation $F_\infty$ on $H_1(A_f(\C), \R)$.
Since $J \circ F_\infty = -F_\infty \circ J$, multiplication by $J$ maps the $d_f$-dimensional real subspace $H_1(A_f(\C), \R)^{F_\infty = +1}$ isomorphically onto $H_1(A_f(\C), \R)^{F_\infty = -1}$.
Consequently, any $u \in E$ vanishing on $H_1(A_f(\C), \Q)^{F_\infty = +1}$ vanishes on all of $H_1(A_f(\C), \R)$, so $u = 0$.
Thus $E$ acts faithfully on the $d_f$-dimensional $\Q$-vector space $H_1(A_f(\C), \Q)^{F_\infty = +1}$, yielding an algebra embedding $E \hookrightarrow M_{d_f}(\Q)$ and hence $E \otimes_{\Q} \C \hookrightarrow M_{d_f}(\C)$.
Because $E \otimes_{\Q} \C$ is a commutative semisimple (hence simultaneously diagonalizable) subalgebra of $M_{d_f}(\C)$, we must have $\dim_{\Q} E = \dim_{\C}(E \otimes_{\Q} \C) \le d_f$, contradicting $\dim_{\Q} E = 2 d_f$.

Therefore $F$ is imaginary quadratic.
Since $a_p(f) = \chi_F(p) a_p(f)$ for all $p \nmid N\ell$ (and varying $\ell$ covers every $p \nmid N$), we have $a_p(f) = 0$ for all $p \nmid N$ inert in $F$, so $f \otimes \chi_F = f$ has CM.
\end{proof}

We now assemble \Cref{thm:norm}.

\thmnorm*

\begin{proof}[Proof of \Cref{thm:norm}]
\emph{(i)} Let $L'(f,1) \in \Dtwo$.
By \Cref{cor:omega-plus-cancel}, we have
\[
  \frac{L'(f,1)}{\Omega_{+,f}} = \alpha_f\,\langle P_f, e_f P_f \rangle_\Theta^\abs, \qquad \alpha_f \in K_f^\times \subset \Ralg^\times.
\]
Using the notation of \Cref{lem:hodge-support} with $T = J_0(N)$, $P = P_f$, $e = e_f$, and $B = (\overline{\Z P_f}^{\Zar})^\circ$, choose $M \ge 1$ such that $b := M P_f \in B(\Q)$ generates a Zariski-dense subgroup of $B$, and let $E_1, \dots, E_s \in \Pic^{\sym}(B)_{\Q}$ be a $\Q$-basis of $\NS(B)_{\Q}$, with $y_r := \hhat_{E_r}(b)$.
Then $L'(f,1)/\Omega_{+,f} = c \cdot y$ for a nonzero real-algebraic vector $c \in \Ralg^s$ whose associated endomorphism is $f_c = \frac{\alpha_f}{M^2} \varphi_{e_f} = \frac{\alpha_f}{M^2} \lambda_B^{-1} j^\vee \lambda_J e_f j$.
Note that $c \cdot y \neq 0$ and $c \cdot y \notin k$ (by \Cref{thm:heights-companion}, as $y_1, \dots, y_s$ are algebraically independent over $k$).

By \Cref{thm:pi-companion}\textup{(i)}, $\Per \cap \acl_{\C}(k(y_1,\dots,y_s)) = k$, so $L'(f,1)/\Omega_{+,f} = c \cdot y \notin \Per$.
By \Cref{thm:pi-companion}\textup{(ii)}, $c \cdot y \in \Perstar$ if and only if $c \in \mathscr{L}$ (since $y_1, \dots, y_s$ are algebraically independent over $k$, a linear form $c \cdot y$ lies in $k[v \cdot y : v \in \mathscr{L}]$ if and only if $c \in \mathscr{L}$).
By \Cref{lem:hodge-support} and \Cref{lem:Af-CM}, we have
\[
  c \in \mathscr{L} \iff \varphi_{e_f} E = 0 \text{ for all } E \in \mathfrak{n} \iff A_f \text{ is of CM type} \iff f \text{ has CM.}
\]
When $f$ has CM, $c \in \mathscr{L} \cap \Ralg^s$ with $c \cdot y \neq 0$, so \Cref{thm:pi-companion}\textup{(iii)} directly yields $\pi^n L'(f,1)/\Omega_{+,f} \in \Per \iff n \ge 1$, and $\vdeg(\pi^n \lvert L'(f,1)/\Omega_{+,f} \rvert) = n + 2$ for every $n \ge 1$.

\emph{(ii)} Let $(f, D, \chi)$ satisfy the hypotheses of \Cref{thm:vol}\textup{(ii)} with $L'(f,\chi,1) \neq 0$ (allowing $\chi^2 = 1$).
By \eqref{eq:gz-T} (when $\chi^2 \neq 1$) or \eqref{eq:gz-T-quad} (when $\chi^2 = 1$), we have
\[
  \frac{L'(f, \chi, 1)}{8\pi^2(f, f)} = \gamma\,\langle P, e_f p_\chi P \rangle_{L_T}^\abs,
\]
where $\gamma \in \bigl\{\frac{h}{u^2 \lvert D \rvert^{1/2}}, \frac{2h}{u^2 \lvert D \rvert^{1/2}}\bigr\} \subset \Ralg \cap \R_{>0}$ is a positive real algebraic number.
Applying the exact same argument on $T = \Res_{H/\Q} J_0(N)_H$ via \Cref{lem:hodge-support}, \Cref{lem:Af-CM}, and \Cref{thm:pi-companion}\textup{(i)--(iii)} gives:
\begin{itemize}
  \item $L'(f,\chi,1)/(8\pi^2(f,f)) \notin \Per$;
  \item $L'(f,\chi,1)/(8\pi^2(f,f)) \in \Perstar \iff f$ has CM;
  \item when $f$ has CM, $\pi^n L'(f,\chi,1)/(8\pi^2(f,f)) \in \Per \iff n \ge 1$, with exact volume degree $\vdeg\bigl(\pi^n L'(f,\chi,1)/(8\pi^2(f,f))\bigr) = n + 2$ for every $n \ge 1$.
\end{itemize}
Finally, write
\[
  \frac{L'(f,\chi,1)}{(f,f)} = 8\pi^2 \cdot \frac{L'(f,\chi,1)}{8\pi^2(f,f)}.
\]
Because $8\pi^2 \in (\Perstar)^\times$, we have $L'(f,\chi,1)/(f,f) \in \Perstar \iff L'(f,\chi,1)/(8\pi^2(f,f)) \in \Perstar \iff f$ has CM.
When $f$ has CM, taking $n = 2 \ge 1$ in the preceding assertion shows that $L'(f,\chi,1)/(f,f) \in \Per$ with exact volume degree $2 + 2 = 4$ (scaling by the positive rational $8$ preserves $\vdeg$).
\end{proof}

\subsection{Explicit Illustrations}\label{subsec:examples}

We close this section with concrete, self-contained illustrations of \Cref{thm:main}, \Cref{cor:elliptic}, \Cref{thm:vol}, and \Cref{thm:norm}.

\begin{example}[Two non-CM elliptic curves of prime conductor]\label{ex:37-43}
Consider the two minimal Weierstrass elliptic curves over $\Q$ (Cremona labels \texttt{37a1} and \texttt{43a1}):
\[
  E_{37} : y^2 + y = x^3 - x, \qquad E_{43} : y^2 + y = x^3 + x^2.
\]
We give a self-contained verification that both curves have analytic rank one, extending the check for $E_{37}$ in~\cite[\S16]{Gei26}.
Direct calculation of Tate's invariants yields
\[
  E_{37} : c_4 = 48,\; c_6 = -216,\; \Delta = 37; \qquad
  E_{43} : c_4 = 16,\; c_6 = -280,\; \Delta = -43.
\]
Since $\Delta$ is prime in both cases and does not divide $c_4$, the conductors are $N(E_{37}) = 37$ and $N(E_{43}) = 43$; in particular, the distinct conductors $37 \neq 43$ imply that $E_{37}$ and $E_{43}$ are not $\Q$-isogenous, and the non-integral $j$-invariants ($48^3/37$ and $-16^3/43$) show that neither curve has CM.
Completing the square $(2y+1)^2 = 4x^3 - 4x + 1$ modulo $37$ gives a unique node at $x_0 \equiv 5 \pmod{37}$ with tangent-slope discriminant $12 x_0 \equiv 23 \pmod{37}$, a quadratic nonresidue modulo $37$ (since $23^{18} \equiv -1 \pmod{37}$); similarly $(2y+1)^2 = 4x^3 + 4x^2 + 1$ modulo $43$ has a unique node at $x_0 \equiv 28 \pmod{43}$ with tangent-slope discriminant $12 x_0 + 4 \equiv -4 \pmod{43}$, a quadratic nonresidue modulo $43$ (since $43 \equiv 3 \pmod 4$).
Hence both curves have nonsplit multiplicative reduction at their unique bad prime, which forces $a_N = -1$, Fricke eigenvalue $\lambda_N = +1$, and global root number $\varepsilon = -1$.

For either curve of prime conductor $N \in \{37, 43\}$, counting points over $\mathbb{F}_2$ gives $a_2 = -2$, and the folded Mellin integral with $t_0 := 2\pi/\sqrt{N}$ and $B(q) := \sum_{n \ge 1} a_n q^n / n$ gives $\Lambda'(1) = \frac{2}{t_0} \int_1^\infty B(e^{-t_0 x}) \frac{dx}{x}$.
Using the Hecke--Hasse bound $\lvert a_n \rvert \le d(n)\sqrt{n} \le 2n$, for every $0 < q \le e^{-t_0}$ we have
\[
  \frac{B(q)}{q} \ge 1 - q - \frac{2 q^2}{1 - q}.
\]
For $N = 37$, $e^{-t_0} < 0.356 < 3/8$, giving $B(q)/q > 7/40 > 0$; for $N = 43$, $e^{-t_0} < 0.3836$, giving $B(q)/q > 0.138 > 0$.
Hence $L'(E_{37}, 1) > 0$ and $L'(E_{43}, 1) > 0$, so both curves have analytic rank one.

By \Cref{cor:elliptic}, \Cref{thm:vol}, and \Cref{thm:norm}:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item the central derivatives $L'(E_{37}, 1)$ and $L'(E_{43}, 1)$ are algebraically independent over $\Fzero$, and their exponentials $\exp(L'(E_{37},1))$, $\exp(L'(E_{43},1))$ are algebraically independent over $\FKZ$;
  \item for every nonzero $P \in \Ralg[X_1, X_2]$, we have $\vdeg(\lvert P(L'(E_{37},1), L'(E_{43},1)) \rvert) = 1 + 2\deg P$;
  \item because both curves are non-CM, neither $L'(E_{37},1)/\Omega_{E_{37}}$ nor $L'(E_{43},1)/\Omega_{E_{43}}$ belongs to $\Perstar = \Per[1/(2\pi i)]$.
\end{enumerate}
\end{example}

\begin{example}[Non-$\Q$-isogenous CM quadratic twists]\label{ex:cm-twists}
Consider two non-$\Q$-isogenous quadratic twists of a fixed CM elliptic curve over $\Q$---for example, $E_5 : y^2 = x^3 - 25x$ and $E_6 : y^2 = x^3 - 36x$, which are quadratic twists of $E_1 : y^2 = x^3 - x$ (CM by $\Q(i)$).
These two curves are non-$\Q$-isogenous: $E_5$ has bad additive reduction at $p = 5$ ($a_5(E_5) = 0$) whereas $E_6$ has good reduction at $p = 5$ ($a_5(E_6) = -2$), and at the good prime $p = 41$ direct point counting yields $a_{41}(E_5) = 10$ whereas $a_{41}(E_6) = -10$ (reflecting $\bigl(\frac{5}{41}\bigr) = +1$ and $\bigl(\frac{6}{41}\bigr) = -1$).
Although $E_5$ and $E_6$ are isomorphic over $\Qbar$ and their real periods satisfy $\Omega_{E_6}/\Omega_{E_5} \in \Qbar^\times$, whenever any finite family of non-$\Q$-isogenous CM quadratic twists has analytic rank one (as is the case for $E_5$ and $E_6$, which carry the infinite-order points $(-4,6)$ and $(-3,9)$, though we do not reprove their analytic rank here), \Cref{cor:elliptic} shows that their central derivatives $L'(E_d, 1)$ are jointly algebraically independent over $\Fzero$.
In stark contrast to \Cref{ex:37-43}\textup{(c)}, \Cref{thm:norm}\textup{(i)} gives $L'(E_d, 1)/\Omega_{E_d} \notin \Per$ yet $\pi\, L'(E_d, 1)/\Omega_{E_d} \in \Per$ with exact volume degree $3$ for every analytic-rank-one CM curve $E_d/\Q$.
\end{example}

\section{Concluding Remarks, Boundaries, and Open Problems}\label{sec:concluding}

Our results establish a global algebraic independence and semialgebraic volume-dimension theory for central first derivatives of weight-two trivial-character modular $L$-functions and their deduplicated Gross--Zagier class group $L$-series.
We emphasize the precise boundaries of the present method and formulate three natural open problems.

\paragraph{Boundaries of the present work.}
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Higher analytic rank and the Birch--Swinnerton-Dyer conjecture.}
  Our proof relies on the Gross--Zagier height formula~\cite{GZ86} to identify $L'(f,1)$ and $L'(f,\chi,1)$ with projected canonical heights on $J_0(N)$ and $\Res_{H/\Q} J_0(N)_H$.
  For analytic rank $r \ge 2$, the identification of the analytic leading coefficient $L^{(r)}(f,1)/r!$ with the arithmetic product $\Omega_f \operatorname{Reg}(A_f/\Q)$ remains open in general.
  Thus, while our companion paper~\cite{HJ26Heights} gives algebraic independence and exact volume dimensions for arbitrary-rank N\'eron--Tate regulators $\Omega_A \det Y$, the present paper does \emph{not} prove the Birch--Swinnerton-Dyer leading-term formula in analytic rank $\ge 2$, nor does it give unconditional independence or volume bounds for higher-order central derivatives $L^{(r)}(f,1)$ ($r \ge 2$).
  \item \emph{Non-vanishing at $s=1$.}
  For ordinary newforms $f \in S_2^{\new}(\Gamma_0(N))$ with $L(f,1) \neq 0$, the first derivative $L'(f,1)$ is governed by the logarithmic derivative of the functional equation (involving $\log N$, $\gamma$, and $\log(2\pi)$ multiplied by the pure period $L(f,1)$) rather than a canonical height, and cannot be adjoined to $\Dtwo$.
  \item \emph{Weight, nebentypus, and discriminants.}
  We have restricted to weight $2$, trivial nebentypus, and negative odd fundamental discriminants $D$ satisfying the classical Heegner splitting hypothesis for $N$.
  Extending to general even weights, nontrivial nebentypus, or even/non-squarefree discriminants requires more general Gross--Zagier height formulas and an analysis of local inertia at $2$.
\end{enumerate}

\begin{openproblem}[Higher-weight central derivatives]\label{prob:higher-weight}
For even weights $w = 2m \ge 4$ and normalized newforms $f \in S_{2m}^{\new}(\Gamma_0(N))$ with simple central zero at $s = m$, Zhang's higher-weight Gross--Zagier formula~\cite{Zha97} expresses $L'(f, m)$ in terms of Beilinson--Bloch height pairings of Heegner cycles on Kuga--Sato varieties.
Extend the height-relations and Galois-separation framework to establish joint algebraic independence and exact semialgebraic volume dimensions for higher-weight central derivatives $L'(f, m)$ and their class group twists.
\end{openproblem}

\begin{openproblem}[Shimura curves, totally real fields, and general characters]\label{prob:yzz}
Using the generalized Gross--Zagier formula of Yuan, Zhang, and Zhang~\cite{YZZ13} on Shimura curves over totally real fields, determine the exact deduplication conditions and prove joint algebraic independence for central derivatives $L'(f, \chi, 1/2)$ attached to Hilbert modular newforms of parallel weight $2$, general finite-order ring class characters $\chi$ (beyond odd fundamental discriminants and the classical Heegner hypothesis), and nontrivial central characters.
\end{openproblem}

\begin{openproblem}[Direct period realization of higher-order central derivatives]\label{prob:higher-order}
For an elliptic curve $E/\Q$ of analytic rank $r \ge 2$, determine without assuming the Birch--Swinnerton-Dyer conjecture whether $L^{(r)}(E, 1)/r!$ is an effective Kontsevich--Zagier period, and if so, whether its semialgebraic volume degree equals $r + 2$ (cf.~\cite[\S18]{Gei26}).
\end{openproblem}

\section*{Acknowledgments and Verification Disclosure}

\paragraph{Verification and AI-assistance disclosure.}
AI-assisted mathematical reasoning tools (including independent fresh-context LLM referees) were used during proof auditing, literature verification, manuscript drafting, and separate section-by-section and full-manuscript reviews under human mathematical supervision and responsibility.
All cited results from classical literature and December~2026 preprints---including OpenAI~\cite{OAI26EZP,OAI26Mono,OAI26Schanuel}, Goel~\cite{Goe26Prob1,Goe26NonPer,Goe26NonCrit}, Long and Le Blanc~\cite{LL26Schanuel,LL26OneMotives}, Geiger~\cite{Gei26}, Tanaka~\cite{Tan26}, \texttt{twinheterodox}~\cite{Twi26}, and our companion paper~\cite{HJ26Heights}---were checked against their primary texts for exact hypotheses, versions, and theorem numbers without independently reproving the external arithmetic tensor geometry preprints.
This preprint has not undergone external journal peer review or formal verification.

\bibliographystyle{alpha}
\bibliography{refs}

\newcommand{\etalchar}[1]{$^{#1}$}
\begin{thebibliography}{{Ope}26b}

\bibitem[AL70]{AL70}
A.~O.~L. Atkin and J.~Lehner.
\newblock Hecke operators on {$\Gamma_0(m)$}.
\newblock {\em Mathematische Annalen}, 185:134--160, 1970.

\bibitem[AL78]{AL78}
A.~O.~L. Atkin and Wen-Ch'ing~Winnie Li.
\newblock Twists of newforms and pseudo-eigenvalues of {$W$}-operators.
\newblock {\em Inventiones Mathematicae}, 48(3):221--243, 1978.

\bibitem[BBB{\etalchar{+}}21]{BestEtAl21}
Alex~J. Best, Jonathan Bober, Andrew~R. Booker, Edgar Costa, John Cremona,
  Maarten Derickx, Min Lee, David Lowry-Duda, David Roe, Andrew~V. Sutherland,
  and John Voight.
\newblock Computing classical modular forms.
\newblock In {\em Arithmetic Geometry, Number Theory, and Computation}, Simons
  Symposia, pages 131--213. Springer, 2021.
\newblock arXiv:2002.04717.

\bibitem[BCDT01]{BCDT01}
Christophe Breuil, Brian Conrad, Fred Diamond, and Richard Taylor.
\newblock On the modularity of elliptic curves over {$\mathbb{Q}$}: wild
  {$3$}-adic exercises.
\newblock {\em Journal of the American Mathematical Society}, 14(4):843--939,
  2001.

\bibitem[BCR98]{BCR98}
Jacek Bochnak, Michel Coste, and Marie-Fran\c{c}oise Roy.
\newblock {\em Real Algebraic Geometry}, volume~36 of {\em Ergebnisse der
  Mathematik und ihrer Grenzgebiete (3)}.
\newblock Springer, 1998.

\bibitem[Ber17]{Ber17}
Daniel Bertrand.
\newblock Transcendence problems related to heights.
\newblock Lecture slides, Fields Institute, 2017.
\newblock Recording Bertrand's 1994 orthogonality conjecture and real-place
  height problem;
  \url{https://webusers.imj-prg.fr/~daniel.bertrand/Recherche/rpdf/DB_Fieldspost.pdf}.

\bibitem[BFH90]{BFH90}
Daniel Bump, Solomon Friedberg, and Jeffrey Hoffstein.
\newblock Nonvanishing theorems for {$L$}-functions of modular forms and their
  derivatives.
\newblock {\em Inventiones Mathematicae}, 102(3):543--618, 1990.

\bibitem[Del74]{Del74}
Pierre Deligne.
\newblock Th\'eorie de {Hodge}. {III}.
\newblock {\em Publications Math\'ematiques de l'IH\'ES}, 44:5--77, 1974.

\bibitem[Dri73]{Dri73}
V.~G. Drinfeld.
\newblock Two theorems on modular curves.
\newblock {\em Functional Analysis and Its Applications}, 7(2):155--156, 1973.

\bibitem[Fal83]{Fal83}
Gerd Faltings.
\newblock Endlichkeitss\"atze f\"ur abelsche {Variet\"aten} \"uber
  {Zahlk\"orpern}.
\newblock {\em Inventiones Mathematicae}, 73(3):349--366, 1983.

\bibitem[Gei26]{Gei26}
Lukas Geiger.
\newblock The real period in elliptic regulators: Effective periods and the
  dimension of a volume.
\newblock Preprint 0.1, Zenodo, December 2026.
\newblock 15 December 2026; \url{https://doi.org/10.5281/zenodo.25254738}.

\bibitem[Goe26a]{Goe26NonCrit}
Dave Goel.
\newblock All non-critical modular {$L$}-values are algebraically independent
  over pure geometric and mixed {Tate} periods.
\newblock Preprint, Hexagon Math, December 2026.
\newblock 13 December 2026; \texttt{hexagon:2612.01963v1}.

\bibitem[Goe26b]{Goe26Prob1}
Dave Goel.
\newblock {Kontsevich} and {Zagier}'s (2001) {Problem~1} solved: All algebraic
  relations among periods are decidable.
\newblock Preprint, Hexagon Math, December 2026.
\newblock 13 December 2026; \texttt{hexagon:2612.01785v1}.

\bibitem[Goe26c]{Goe26NonPer}
Dave Goel.
\newblock Non-periods.
\newblock Preprint, Hexagon Math, December 2026.
\newblock 13 December 2026; \texttt{hexagon:2612.01765v2}.

\bibitem[GZ86]{GZ86}
Benedict~H. Gross and Don~B. Zagier.
\newblock Heegner points and derivatives of {$L$}-series.
\newblock {\em Inventiones Mathematicae}, 84(2):225--320, 1986.

\bibitem[HJ26]{HJ26Heights}
Kun He and Wenjie Jian.
\newblock Algebraic relations among canonical heights on abelian varieties.
\newblock Companion preprint, December 2026.
\newblock \url{https://github.com/yyxxddjj/math-preprints}.

\bibitem[KZ01]{KZ01}
Maxim Kontsevich and Don Zagier.
\newblock Periods.
\newblock In {\em Mathematics Unlimited---2001 and Beyond}, pages 771--808.
  Springer, 2001.

\bibitem[Li75]{Li75}
Wen-Ch'ing~Winnie Li.
\newblock Newforms and functional equations.
\newblock {\em Mathematische Annalen}, 212:285--315, 1975.

\bibitem[LLB26a]{LL26OneMotives}
Christopher~D. Long and Antoine-Auguste Le~Blanc.
\newblock The {Grothendieck}--{Andr\'e} period conjecture for arbitrary
  {$1$}-motives.
\newblock Preprint, Hexagon Math, December 2026.
\newblock \texttt{hexagon:2612.01652v1}.

\bibitem[LLB26b]{LL26Schanuel}
Christopher~D. Long and Antoine-Auguste Le~Blanc.
\newblock A relative {Schanuel} theorem over fields of periods.
\newblock Preprint, Hexagon Math, December 2026.
\newblock \texttt{hexagon:2612.01535v1}.

\bibitem[Man72]{Man72}
Ju.~I. Manin.
\newblock Parabolic points and zeta-functions of modular curves.
\newblock {\em Mathematics of the USSR-Izvestiya}, 6(1):19--64, 1972.

\bibitem[Mil08]{Mil08}
J.~S. Milne.
\newblock Abelian varieties.
\newblock Course notes, version 2.00, 2008.
\newblock \url{https://www.jmilne.org/math/CourseNotes/AV.html}.

\bibitem[{Ope}26a]{OAI26EZP}
{OpenAI}.
\newblock Effective {Zilber}--{Pink} for mixed {Shimura} varieties.
\newblock Preprint, \texttt{openai/math}, December 2026.
\newblock 11 December 2026, commit
  \texttt{25d68c071b4859f800ddbe07a3d51f37830104d2}.

\bibitem[{Ope}26b]{OAI26Mono}
{OpenAI}.
\newblock Monodromy and algebraic relations among periods.
\newblock Preprint, \texttt{openai/math}, December 2026.
\newblock 11 December 2026, commit
  \texttt{25d68c071b4859f800ddbe07a3d51f37830104d2}.

\bibitem[{Ope}26c]{OAI26Schanuel}
{OpenAI}.
\newblock Schanuel's conjecture.
\newblock Preprint, \texttt{openai/math}, December 2026.
\newblock 11 December 2026, commit
  \texttt{25d68c071b4859f800ddbe07a3d51f37830104d2}.

\bibitem[PS08]{PS08}
Chris A.~M. Peters and Joseph H.~M. Steenbrink.
\newblock {\em Mixed Hodge Structures}, volume~52 of {\em Ergebnisse der
  Mathematik und ihrer Grenzgebiete (3)}.
\newblock Springer, 2008.

\bibitem[RS11]{RS11}
Kenneth~A. Ribet and William~A. Stein.
\newblock Lectures on modular forms and {Hecke} operators.
\newblock Online book manuscript, 2011.
\newblock \url{https://www.wstein.org/books/ribet-stein/}.

\bibitem[Shi71]{Shi71}
Goro Shimura.
\newblock {\em Introduction to the Arithmetic Theory of Automorphic Functions},
  volume~11 of {\em Publications of the Mathematical Society of Japan}.
\newblock Princeton University Press, 1971.

\bibitem[Shi76]{Shi76}
Goro Shimura.
\newblock The special values of the zeta functions associated with cusp forms.
\newblock {\em Communications on Pure and Applied Mathematics}, 29(6):783--804,
  1976.

\bibitem[Shi77]{Shi77}
Goro Shimura.
\newblock On the periods of modular forms.
\newblock {\em Mathematische Annalen}, 229(3):211--221, 1977.

\bibitem[Tan26]{Tan26}
Toru Tanaka.
\newblock Transcendence of the arbitrary-rank {Birch}--{Swinnerton-Dyer}
  regulator and {N\'eron}--{Tate} height for elliptic curves with
  multiplicative reduction over {$\mathbb{Q}$}.
\newblock Preprint, Hexagon Math, December 2026.
\newblock \texttt{hexagon:2612.04798v1}.

\bibitem[TW95]{TW95}
Richard Taylor and Andrew Wiles.
\newblock Ring-theoretic properties of certain {Hecke} algebras.
\newblock {\em Annals of Mathematics}, 141(3):553--572, 1995.

\bibitem[{twi}26]{Twi26}
{twinheterodox}.
\newblock The dimension of periods and semialgebraic volumes.
\newblock Preprint, Hexagon Math, December 2026.
\newblock 13 December 2026; \texttt{hexagon:2612.01747v1}.

\bibitem[Wal85]{Wal85}
Jean-Loup Waldspurger.
\newblock Sur les valeurs de certaines fonctions {$L$} automorphes en leur
  centre de sym\'etrie.
\newblock {\em Compositio Mathematica}, 54(2):173--242, 1985.

\bibitem[Wan11]{Wan11}
J.~G. Wan.
\newblock Degrees of periods.
\newblock Preprint, 2011.
\newblock arXiv:1102.2273v3.

\bibitem[Wil95]{Wil95}
Andrew Wiles.
\newblock Modular elliptic curves and {Fermat}'s {Last} {Theorem}.
\newblock {\em Annals of Mathematics}, 141(3):443--551, 1995.

\bibitem[YZZ13]{YZZ13}
Xinyi Yuan, Shou-Wu Zhang, and Wei Zhang.
\newblock {\em The Gross--Zagier Formula on Shimura Curves}, volume 184 of {\em
  Annals of Mathematics Studies}.
\newblock Princeton University Press, 2013.

\bibitem[Zha97]{Zha97}
Shou-Wu Zhang.
\newblock Heights of {Heegner} cycles and derivatives of {$L$}-series.
\newblock {\em Inventiones Mathematicae}, 130(1):99--152, 1997.

\end{thebibliography}

\end{document}